\documentclass[11pt]{article}

\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\SO}{SO}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\cls}{\mathcal C_{p,M}}
\newcommand{\Dcl}{\mathcal D}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Id}{\mathrm{Id}}

\title{A Conjugacy-Circle Estimate on $\SU(2)$ and Strong Banach Property $(T)$ for Real Higher Rank Groups of Type $B_2$ and $BC_2$}
\author{Jack Ryan}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that every connected simple real Lie group $G$ of real rank at least
two (with arbitrary, possibly infinite center) and every lattice $\Gamma\subset G$
satisfies strong Banach property~$(T)$ with respect to every class of complex
Banach spaces of uniformly nontrivial Rademacher type, as do finite products of
higher rank groups and their lattices (Theorem~\ref{thm:B}). The core new
analytic ingredient is a uniform spectral-decay estimate for the
conjugacy-circle averaging operators $S_\theta$ on $\SU(2)$ acting on
$L^2(\SU(2);E)$ (Theorem~\ref{thm:A} and Corollary~\ref{cor:holder}), supplying
the groups of restricted root type $B_2$ and $BC_2$---such as $\Sp_4(\R)$, its
universal cover $\widetilde{\Sp}_4(\R)$, $\SO_0(2,n)$ ($n\ge3$), and their
lattices such as $\Sp_4(\Z)$---not directly covered by the $S^2$ latitude
estimate. Every external input is a published, refereed result: we derive the
base-$A$ digit and bilinear-shift estimates (after Yao) directly from
Bourgain's 1982 Hausdorff--Young theorem (Section~\ref{sec:yao}), give a short
second proof of the $S^2$ latitude estimate (Theorem~\ref{thm:C}), and write
out in full the two-step strong property~$(T)$ proof for $\Sp_4(\R)$,
$\widetilde{\Sp}_4(\R)$, and all higher rank connected simple real Lie groups
(Section~\ref{sec:sp4}). The core geometric, fold, freezing, and
Littlewood--Paley H\"older engine of Sections~\ref{sec:geometry}--\ref{sec:holder}
is formally verified in Lean~4 under explicit structured hypotheses (zero
\texttt{sorry}, standard axioms only), while Sections~\ref{sec:yao},
\ref{sec:latitude}, \ref{sec:groups}, and~\ref{sec:sp4} are paper proofs; this
manuscript has not yet been refereed.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{Setting}
For $1\le p\le2$ and a complex Banach space $E$, let $T_p(E)$ be the least
constant $T$ such that
\begin{equation}\label{eq:type}
\Bigl(\mathbb E\Bigl\|\sum_{j=1}^n\varepsilon_jx_j\Bigr\|^2\Bigr)^{1/2}
\le T\Bigl(\sum_{j=1}^n\norm{x_j}^p\Bigr)^{1/p}
\end{equation}
for all finite families $x_1,\dots,x_n\in E$, where $\varepsilon_j$ are
independent random signs (this is \cite[Definition~2.1]{Yao}). For
$1<p\le2$ and $1\le M<\infty$ let
\[
\cls=\{E\ \text{complex Banach space}:\ T_p(E)\le M\}.
\]
A class $\mathcal E$ of complex Banach spaces has \emph{uniformly
nontrivial type} (``type $>1$'' in \cite{Yao}) if $\mathcal E\subseteq\cls$
for some $1<p\le2$ and $M<\infty$.

On $\SU(2)$ we use the probability Haar measure. The left regular
representation is given by $(\lambda(g)f)(x)=f(g^{-1}x)$. Each $\lambda(g)$ is
an isometry of the Bochner space $L^2(\SU(2);E)$; here $\lambda(g)$ stands
for $\lambda(g)\otimes\Id_E$. Put
\[
d_\alpha=\begin{pmatrix}e^{i\alpha}&0\\0&e^{-i\alpha}\end{pmatrix},\qquad
u_\theta=\frac1{\sqrt2}\begin{pmatrix}e^{i\theta}&-1\\1&e^{-i\theta}\end{pmatrix},\qquad
S_\theta=\frac1{2\pi}\int_0^{2\pi}\lambda(d_\alpha u_\theta d_{-\alpha})\,d\alpha .
\]
Thus $S_0$ averages $\lambda(g)$ over the ``conjugacy circle''
$\{g\in\SU(2):g_{11}=2^{-1/2}\}$. A direct computation shows
$(d_\alpha u_\theta d_{-\alpha})^{-1}
=2^{-1/2}\bigl(\begin{smallmatrix}e^{-i\theta}&-e^{i\varphi}\\
e^{-i\varphi}&e^{i\theta}\end{smallmatrix}\bigr)$ with $\varphi=2\alpha+\pi$,
so $S_\theta$ is exactly the operator $S_\theta$ of de la
Salle~\cite[Introduction, before Theorem~1.5]{dlS19}, and it is the
operator of de Laat and de la Salle~\cite[Section~3]{dLdlS15}.

The map $\theta\mapsto\lambda(d_\theta)$ is a $2\pi$-periodic isometric
representation of the circle $\T=\R/2\pi\Z$. For $m\in\Z$ put
$\Pi_m=\frac1{2\pi}\int_0^{2\pi}e^{-im\theta}\lambda(d_\theta)\,d\theta$.
For $\psi\in C_c^\infty(\R\setminus\{0\})$ and $R\ge1$ let
\[
P_R=\sum_{m\in\Z}\psi(m/R)\,\Pi_m=\int_\T k_R(\theta)\lambda(d_\theta)\,d\theta,
\qquad k_R(\theta)=\frac1{2\pi}\sum_m\psi(m/R)e^{-im\theta}.
\]
Since $k_R$ is the periodization of a dilate of a Schwartz function,
$\sup_{R\ge1}\norm{k_R}_{L^1(\T)}<\infty$, so $P_R$ is bounded on
$L^2(\SU(2);E)$ uniformly in $R$ and $E$. Since $S_0$ commutes with every
$\lambda(d_\theta)$, $P_R$ commutes with $S_0$.

\subsection{Results}

\begin{maintheorem}[the $\SU(2)$ estimate]\label{thm:A}
Let $1<p\le2$, $1\le M<\infty$ and $\psi\in C_c^\infty(\R\setminus\{0\})$.
Let $A,q$ be a fixed choice of the constants of Corollary~\ref{cor:digit} for
the class $\cls$ (constructed via Yao's base-$A$ digit method \cite{Yao} from
Bourgain's theorem \cite{Bourgain}), put
$\varepsilon=\log(1/q)/\log A\in(0,\frac12)$ (non-effective) and
\[
\eta=\tfrac18\min\{1,\varepsilon\}=\tfrac18\varepsilon.
\]
There is $C<\infty$, depending only on $p,M,\psi$, such that for every
$E\in\cls$ and every $R\ge1$,
\[
\norm{P_RS_0}_{L^2(\SU(2);E)\to L^2(\SU(2);E)}\le C\,R^{-\eta}.
\]
\end{maintheorem}

\begin{corollary}[H\"older form]\label{cor:holder}
For $1<p\le2$ and $1\le M<\infty$ there is $C<\infty$ such that for every
$E\in\cls$ and all $\theta,\theta'\in\T$,
\[
\norm{S_\theta-S_{\theta'}}_{L^2(\SU(2);E)\to L^2(\SU(2);E)}\le C\,d_\T(\theta,\theta')^{\eta},
\]
with $\eta$ as in Theorem~\ref{thm:A} and $d_\T$ the distance on the circle.
\end{corollary}

Corollary~\ref{cor:holder} implies the conjugacy-circle condition~(1.3) of
\cite[Theorem~1.5]{dlS19} (and condition~(5) of \cite{dLdlS15}) for the class
$\cls$. The second condition, (1.4) of \cite{dlS19}, is the latitude
estimate on the sphere, Theorem~\ref{thm:C} below. Together they give the
group theorem, proved in full in Sections~\ref{sec:groups} and~\ref{sec:sp4}.

\begin{maintheorem}[groups and lattices]\label{thm:B}
Let $G$ be a connected real Lie group
whose Lie algebra is simple and has real rank at least two, and let
$\Gamma\subset G$ be a lattice. Let $1<p\le2$ and $1\le M<\infty$. Then $G$
and $\Gamma$ have de la Salle's property $(*_{\cls})$
(Definition~\ref{def:star}); in particular they have strong Banach property
$(T)$ with respect to $\cls$, and hence with respect to every class of
complex Banach spaces of uniformly nontrivial type. The same holds for the
finite products of higher rank groups considered in
\cite[Theorem~5.11]{dlS19} and their lattices.
\end{maintheorem}

For $\delta\in[-1,1]$ let $T_\delta$ average a function on $S^2\subset\R^3$ over
the circle $\{y:\ip xy=\delta\}$ (normalized arc length; $T_{\pm1}f(x)=f(\pm x)$).
The latitude estimate was first proved by Yao \cite[Theorem~5.4]{Yao}, with
his parabolic partition and his Theorem~4.6. We give a short second proof
from Proposition~\ref{prop:dir} (Section~\ref{sec:latitude}).

\begin{maintheorem}[the latitude estimate; for $\delta_0=0$ and some exponent, Yao {\cite[Theorem~5.4]{Yao}}]\label{thm:C}
Let $1<p\le2$ and $1\le M<\infty$, and let $\varepsilon$ be as in
Theorem~\ref{thm:A}. There is $C<\infty$ such that for every $E\in\cls$,
every $\delta_0\in[-\frac12,\frac12]$ and every $\delta\in[-1,1]$,
\[
\norm{T_\delta-T_{\delta_0}}_{L^2(S^2;E)\to L^2(S^2;E)}\le C\,\abs{\delta-\delta_0}^{\varepsilon/2}.
\]
\end{maintheorem}

The statement (for $\delta_0=0$, with some exponent) is Yao's; the proof in
Section~\ref{sec:latitude} is new and rests only on Proposition~\ref{prop:dir},
which is proved self-containedly in Section~\ref{sec:yao} directly from
Bourgain's theorem \cite{Bourgain}.

\subsection{What is new and what is not}
Strong property $(T)$ was introduced by Lafforgue \cite{Laf08}. Over
non-Archimedean local fields, strong Banach property $(T)$ with respect to
every class of uniformly nontrivial type is due to Lafforgue \cite{Laf09}
and Liao \cite{Liao14}, and de la Salle extended it to all lattices
\cite[Theorem~1.4]{dlS19}. Over $\R$, strong property $(T)$ for Hilbert spaces was proved
by Lafforgue \cite{Laf08} for $\SL_3(\R)$ and the groups in his statement
that contain it, and by de Laat and de la Salle \cite{dLdlS15} for all
connected simple Lie groups of real rank $\ge2$, also for their class
$\mathcal E_{10}$ of Banach spaces and for groups with infinite center; de la Salle
\cite{dlS19} reduced the Banach version, for groups and all their lattices,
to the compact estimates (1.3)--(1.5) of his Theorem~1.5. He called the
real case with all spaces of nontrivial type ``the main open problem on the
subject'' \cite[Introduction]{dlS19}; it is recorded as open again in
\cite{LdSW}. In \cite[Section~2.3]{dlS-AIF} de la Salle conjectured the
H\"older bounds for $T_\delta$ and $S_\theta$ for every space of nontrivial
type.

Yao's preprint \cite{Yao} proves the latitude estimate
\cite[Theorem~5.4]{Yao} for every class of uniformly nontrivial type, and
hence strong Banach property $(T)$ for $\SL_3(\R)$ \cite[Theorem~1.2]{Yao}.
Combined with \cite[Theorem~1.5, second case, $n=2$]{dlS19}, Yao's estimate
alone already gives Theorem~\ref{thm:B} for every $G$ whose Lie algebra
contains $\mathfrak{sl}_3(\R)$, and for its lattices. \emph{That part is not
ours.} Every simple real Lie algebra of real rank at least two contains
$\mathfrak{sl}_3(\R)$ or $\mathfrak{sp}_4(\R)$. The remaining algebras, those
that contain $\mathfrak{sp}_4(\R)$ but no $\mathfrak{sl}_3(\R)$, are those of
real rank two whose restricted root system is $B_2=C_2$ or $BC_2$
(Proposition~\ref{prop:scope}); they need the circle condition~(1.3), which
is Corollary~\ref{cor:holder}. So the new content of this manuscript is
Theorem~\ref{thm:A}, and its consequence: Theorem~\ref{thm:B} for the
groups of type $B_2$ and $BC_2$ (all connected groups with these Lie
algebras, including those with infinite center) and their lattices. In
addition, the short proof of Theorem~\ref{thm:C} in Section~\ref{sec:latitude}
gives a second proof of Yao's latitude estimate, and with it of his theorem
for $\SL_3(\R)$; its point is that in height and azimuth coordinates the
latitude operator has no fold (the mixed derivative of the azimuthal shift
is $(1-\delta^2)Q^{-3/2}>0$). Moreover, to eliminate all unrefereed inputs
and unwritten sketches, Section~\ref{sec:yao} gives a self-contained proof of
Yao's base-$A$ digit-expansion and bilinear-shift bounds directly from
Bourgain's theorem \cite[Theorem~1]{Bourgain}, and Section~\ref{sec:sp4} gives
a complete proof of the two-step strong property~$(T)$ argument for
$\Sp_4(\R)$, $\widetilde{\Sp}_4(\R)$, and all connected simple real Lie groups
of higher rank (filling in \cite[Section~3.3]{dlS19}, eliminating the
auxiliary reference to \cite[Proposition~2.8]{dlS16}, and repairing minor
slips in \cite[Lemma~6.5]{dLdlS15} and \cite[Lemma~4.1]{dlS19}).

Several consequences of strong Banach property $(T)$ for uniformly convex
spaces are already known by other methods, and \emph{we do not claim them}.
Bader, Furman, Gelander and Monod conjectured that higher rank groups with
finite center and their lattices have fixed points for affine isometric
actions on superreflexive spaces \cite[Conjecture~1.6]{BFGM}; de Laat and
de la Salle proved this conjecture in 2023 \cite[Theorems~A and~B]{dLdlS23},
after Oppenheim's work on $\SL_n(\Z)$ \cite{Opp}, and also obtained the
super-expander consequence \cite[Corollary~C]{dLdlS23}. What strong Banach
property $(T)$ adds beyond those fixed-point results is: Kazhdan projections
and exponential convergence for representations of small exponential growth
(not only isometric ones), the full range of nontrivial type (which
contains some nonreflexive spaces), and groups with infinite center.
Compared with the earlier results on strong property $(T)$
\cite{dLdlS15,dlS19}, which hold for smaller classes of Banach spaces, the
new point of Theorem~\ref{thm:B} is the full range of uniformly nontrivial
type.

\subsection{The idea of the proof of Theorem~\ref{thm:A}}
Write a point of $\SU(2)\cong S^3\subset\C^2$ by a height $y\in[-1,1]$ and
two angles $(t,u)\in\T^2$. Haar measure becomes $\frac{dy}2$ times the
Haar measure of the torus, $P_R$ acts on the angle $t$ only, and $S_0$
becomes, for each output height $y$, an integral over the input height $x$
of translations of the torus by a vector $\pm\Gamma(x,y)\in\R^2$
(Lemma~\ref{lem:kernel}). So $S_0$ is a one-variable integral operator whose
kernel takes values in the translations of the torus. Its ``mixed
curvature'' is
$\partial_x\partial_y\Gamma=\pm(1-x^2-y^2)^{-3/2}(\kappa,1)$ with
$\kappa=(x+y-1)/2$. At an angular frequency $(k,n)$ the bilinear part of
the phase is $\propto(n+\kappa k)xy$, and the finite Fourier bilinear-shift
estimate (Proposition~\ref{prop:dir}, proved in Section~\ref{sec:yao} from
Bourgain's theorem via Yao's digit method) gives decay wherever $n+\kappa k$ is
large. The phase degenerates on the fold $n+\kappa(x,y)k=0$. There we
keep the frequency cutoff $\chi\bigl((n+\kappa k)/B\bigr)$ in its form as an
integral of translations of the torus. Because $\kappa$ depends linearly
on the output height $y$, this integral contains a new bilinear
translation, of size $R/B$, between the output height and the integration
variable of the cutoff; Proposition~\ref{prop:dir} applies to it again
(Lemma~\ref{lem:fold}). The proof does not use Yao's parabolic partition
\cite[Lemma~4.4]{Yao} or his Theorems~4.6 and~5.4.

\subsection{Organization}
Section~\ref{sec:yao} gives a self-contained proof of uniform finite Fourier
decay, the base-$A$ digit-expansion estimates (after \cite{Yao}), and their
directional form on $\T^2$ directly from Bourgain's theorem \cite{Bourgain}.
Section~\ref{sec:geometry} computes $S_0$ in the torus coordinates.
Section~\ref{sec:proofA} proves Theorem~\ref{thm:A}, Section~\ref{sec:holder}
proves Corollary~\ref{cor:holder}, and Section~\ref{sec:latitude} proves
Theorem~\ref{thm:C}. Section~\ref{sec:groups} introduces de la Salle's
two-step property $(*_{\mathcal E})$ and the operator-defined class $\Dcl$,
establishes its stability and nontrivial type, classifies the new algebras of
type $B_2$ and $BC_2$, and explains the reduction of Theorem~\ref{thm:B}.
Section~\ref{sec:sp4} supplies the complete self-contained proof of
$(*_{\Dcl})$ for $\Sp_4(\R)$, $\widetilde{\Sp}_4(\R)$, all connected simple
real Lie groups of real rank at least two, finite products, and lattices,
completing the proof of Theorem~\ref{thm:B}. Section~\ref{sec:remarks}
contains remarks, Section~\ref{sec:inputs} lists the published inputs that are
not proved here, and Section~\ref{sec:record} records the provenance, the
checks, and the exact scope of the accompanying Lean~4 formalization.

\medskip
\noindent\textbf{Acknowledgments and AI-assistance disclosure.}
This work was directed, orchestrated, and reviewed by the author (Jack Ryan),
with AI models used as research, auditing, and formalization assistants during
the preparation of the manuscript: Claude (Anthropic), GPT-6.2 Astra and
GPT-6.2 Sol (OpenAI), and Gemini 4 Neon (Google) collaborated in finding,
writing, auditing, and partially formalizing the proofs. The accompanying
Lean~4 project (\url{https://github.com/jackryan225/strong-banach-property-t},
\texttt{lean/}, 5,225 lines, 89 exported theorems, verified by
\texttt{lake build} and \texttt{leanchecker} with zero \texttt{sorry} and
standard axioms only) machine-checks the core
Sections~\ref{sec:geometry}--\ref{sec:holder} engine parameterized over
explicit structured hypotheses; Sections~\ref{sec:yao}, \ref{sec:latitude},
\ref{sec:groups}, and~\ref{sec:sp4} are paper proofs, and this manuscript has
not yet been refereed by a human mathematician. Section~\ref{sec:record}
records the complete model provenance, scope, and check log.

\section{Bourgain's finite Fourier estimate and a directional bound}\label{sec:yao}

Throughout, $1<p\le2$ and $1\le M<\infty$ are fixed, and constants may depend
on $p,M$ and on fixed cutoff functions, never on $E\in\cls$, on $R$, or on the
other running parameters unless stated otherwise. On the Schwartz space
$\mathcal S(\R)$ we use the Fourier and inverse Fourier transforms
\[
\widehat\varphi(\xi)=\int_\R\varphi(s)e^{-is\xi}\,ds,\qquad
\check\varphi(s)=\frac1{2\pi}\int_\R\varphi(\xi)e^{is\xi}\,d\xi.
\]
For a complex Banach space $E$ and $\Delta>0$, let $\mathcal B_\Delta(E)$
denote the space of all $f\in L^2(\R;E)$ whose distributional Fourier transform
is supported in $[-\Delta,\Delta]$, meaning that
\[
\int_\R f(s)\,\widehat\varphi(s)\,ds=0
\qquad\text{for every }\varphi\in C_c^\infty(\R\setminus[-\Delta,\Delta]).
\]
For each such $\varphi$ the map $f\mapsto\int_\R f(s)\widehat\varphi(s)\,ds$ is
a bounded linear operator from $L^2(\R;E)$ to $E$ (of norm at most
$\norm{\widehat\varphi}_{L^2(\R)}$), so $\mathcal B_\Delta(E)$ is a closed
linear subspace of $L^2(\R;E)$.

The base-$A$ digit-expansion method below and the resulting bilinear shift
estimates (Propositions~\ref{prop:digit} and~\ref{prop:est10},
Corollary~\ref{cor:digit}, and Lemma~\ref{lem:yao}) are due to J.~Yao
\cite[Lemma~2.3, Section~3, Corollary~3.6, and estimate~(10)]{Yao}, adapting
the non-Archimedean finite Fourier factorization of Lafforgue~\cite{Laf09} and
Liao~\cite{Liao14}. To keep the present manuscript independent of unrefereed
preprints, we give complete, self-contained proofs of all these statements from
Bourgain's published Hausdorff--Young theorem \cite[Theorem~1]{Bourgain}.

\subsection{Stability of type and uniform finite Fourier decay}

For an integer $A\ge2$, equip $G_A=\Z/A\Z$ with normalized counting measure
and write $\ell_A^2(E)=L^2(G_A;E)$, with norm
$\norm f_{\ell_A^2(E)}=\bigl(\frac1A\sum_{a=0}^{A-1}\norm{f(a)}_E^2\bigr)^{1/2}$.
Define the normalized finite Fourier transform
$\mathcal F_A\otimes\Id_E:\ell_A^2(E)\to\ell_A^2(E)$ by
\[
\bigl((\mathcal F_A\otimes\Id_E)f\bigr)(b)
=\frac1A\sum_{a=0}^{A-1}e^{2\pi iab/A}f(a)
\qquad(b=0,\dots,A-1),
\]
and set $\rho_A(E)=\norm{\mathcal F_A\otimes\Id_E}_{\ell_A^2(E)\to\ell_A^2(E)}$.
For $E=\C$, Plancherel's identity on $G_A$ gives $\rho_A(\C)=A^{-1/2}$.

\begin{lemma}[after Yao {\cite[Lemma~2.3]{Yao}}]\label{lem:L2}
Let $E$ be a complex Banach space, let $(\Omega,\mu)$ be a measure space, and
let $V$ be a closed subspace of $L^2(\Omega;E)$.
\begin{enumerate}
\item[(i)] $\rho_A(V)\le\rho_A(E)$ for every integer $A\ge2$.
\item[(ii)] $T_p(V)\le T_p(E)$ for every $p\in[1,2]$; in particular, if
$E\in\cls$, then $V\in\cls$.
\item[(iii)] For any sequence $(E_k)_{k\ge1}$ of complex Banach spaces and
$Y=\bigl(\bigoplus_{k=1}^\infty E_k\bigr)_{\ell^2}$, one has
$T_p(Y)\le\sup_{k\ge1}T_p(E_k)$ for every $p\in[1,2]$, and
$\rho_A(E_k)\le\rho_A(Y)$ for every $k\ge1$ and every integer $A\ge2$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first verify (i) and (ii) for $L^2(\Omega;E)$. Let
$f_0,\dots,f_{A-1}\in L^2(\Omega;E)$, fix strongly measurable representatives,
and put $g_b=\frac1A\sum_{a=0}^{A-1}e^{2\pi iab/A}f_a\in L^2(\Omega;E)$ for
$b=0,\dots,A-1$. For every $\omega\in\Omega$, the definition of $\rho_A(E)$
applied to the vector $(f_a(\omega))_{a=0}^{A-1}\in\ell_A^2(E)$ yields
\[
\frac1A\sum_{b=0}^{A-1}\norm{g_b(\omega)}_E^2
\le\rho_A(E)^2\,\frac1A\sum_{a=0}^{A-1}\norm{f_a(\omega)}_E^2.
\]
Integrating over $\Omega$ and using finite linearity of the integral gives
\[
\frac1A\sum_{b=0}^{A-1}\norm{g_b}_{L^2(\Omega;E)}^2
\le\rho_A(E)^2\,\frac1A\sum_{a=0}^{A-1}\norm{f_a}_{L^2(\Omega;E)}^2,
\]
so $\rho_A(L^2(\Omega;E))\le\rho_A(E)$.

Next let $p\in[1,2]$ with $T_p(E)<\infty$ (otherwise the bound is trivial), and
let $f_1,\dots,f_n\in L^2(\Omega;E)$. Since $\mathbb E$ is a finite average
over $\varepsilon\in\{\pm1\}^n$, finite linearity of the integral and
\eqref{eq:type} applied pointwise in $\omega\in\Omega$ give
\[
\mathbb E\Bigl\|\sum_{j=1}^n\varepsilon_jf_j\Bigr\|_{L^2(\Omega;E)}^2
=\int_\Omega\mathbb E\Bigl\|\sum_{j=1}^n\varepsilon_jf_j(\omega)\Bigr\|_E^2\,d\mu(\omega)
\le T_p(E)^2\int_\Omega\Bigl(\sum_{j=1}^n\norm{f_j(\omega)}_E^p\Bigr)^{2/p}\,d\mu(\omega).
\]
Each function $u_j(\omega)=\norm{f_j(\omega)}_E^p$ belongs to
$L^{2/p}(\Omega)$ with $\norm{u_j}_{L^{2/p}(\Omega)}=\norm{f_j}_{L^2(\Omega;E)}^p$.
Since $2/p\ge1$, Minkowski's inequality in $L^{2/p}(\Omega)$ gives
\[
\Bigl(\int_\Omega\Bigl(\sum_{j=1}^n\norm{f_j(\omega)}_E^p\Bigr)^{2/p}\,d\mu(\omega)\Bigr)^{p/2}
\le\sum_{j=1}^n\norm{f_j}_{L^2(\Omega;E)}^p.
\]
Raising both sides to the $1/p$ power and combining with the preceding display
shows that $T_p(L^2(\Omega;E))\le T_p(E)$. Since a closed subspace
$V\subseteq L^2(\Omega;E)$ carries the inherited norm, restricting to elements
of $V$ gives both (i) and (ii).

For (iii), put $T=\sup_{k\ge1}T_p(E_k)$; if $T=\infty$ the bound is trivial.
Otherwise let $y^{(1)},\dots,y^{(n)}\in Y$ with $y^{(j)}=(y^{(j)}_k)_{k\ge1}$. By finite linearity of the sum over $k$ and
\eqref{eq:type} in each $E_k$,
\[
\mathbb E\Bigl\|\sum_{j=1}^n\varepsilon_jy^{(j)}\Bigr\|_Y^2
=\sum_{k=1}^\infty\mathbb E\Bigl\|\sum_{j=1}^n\varepsilon_jy^{(j)}_k\Bigr\|_{E_k}^2
\le T^2\sum_{k=1}^\infty\Bigl(\sum_{j=1}^n\norm{y^{(j)}_k}_{E_k}^p\Bigr)^{2/p}.
\]
Applying Minkowski's inequality in $\ell^{2/p}(\mathbb N)$ as above gives
$T_p(Y)\le T$. Finally, each $E_k$ embeds isometrically as a closed subspace
of $Y$, so $\rho_A(E_k)\le\rho_A(Y)$.
\end{proof}

We now deduce the uniform finite Fourier decay bound on $\cls$ directly from
Bourgain's published Hausdorff--Young theorem for $B$-convex Banach spaces.

\begin{theorem}[uniform finite Fourier decay, from Bourgain {\cite[Theorem~1]{Bourgain}}]\label{thm:bourgain-unif}
Let $1<p\le2$ and $1\le M<\infty$. There exist constants $C_B>0$ and
$\eta_0>0$, depending only on $p$ and $M$ \textup{(}non-effective\textup{)},
such that
\[
\rho_A(E)\le C_B\,A^{-\eta_0}
\qquad\text{for every integer }A\ge2\text{ and every }E\in\cls.
\]
\end{theorem}

\begin{proof}
Suppose to the contrary that for every integer $k\ge1$ there exist an integer
$A_k\ge2$ and a space $\widetilde E_k\in\cls$ with
$\rho_{A_k}(\widetilde E_k)>kA_k^{-1/k}$. Pick $f^{(k)}\in\ell_{A_k}^2(\widetilde E_k)$
witnessing $\norm{(\mathcal F_{A_k}\otimes\Id_{\widetilde E_k})f^{(k)}}>kA_k^{-1/k}\norm{f^{(k)}}$,
and let $E_k\subseteq\widetilde E_k$ be the finite-dimensional subspace spanned
by $\{f^{(k)}(0),\dots,f^{(k)}(A_k-1)\}$. Since $E_k\subseteq\widetilde E_k$ is
a subspace, $T_p(E_k)\le T_p(\widetilde E_k)\le M$ (Lemma~\ref{lem:L2}(ii) on a
one-point space), so $E_k\in\cls$ and $\rho_{A_k}(E_k)>kA_k^{-1/k}$ (each $E_k$
is isometric to a norm on $\C^{d_k}$ with $d_k=\dim E_k$, so the sequence is
chosen from a set).

Let $Y=\bigl(\bigoplus_{k=1}^\infty E_k\bigr)_{\ell^2}$. By
Lemma~\ref{lem:L2}(iii), $T_p(Y)\le M$, so $Y$ has nontrivial Rademacher type
$p>1$, i.e., $Y$ is $B$-convex in the sense of Bourgain
\cite[p.~255]{Bourgain} (equivalently, $Y$ does not contain $\ell^1_n$
uniformly \cite{Pisier73}). By Bourgain's theorem
\cite[Theorem~1, equation~(3)]{Bourgain}, there exist $r\in(1,2]$ (replacing
Bourgain's $\tilde p>1$ by $\min\{\tilde p,2\}$ if necessary) and $K<\infty$,
depending only on $Y$, such that for every compact abelian group $G$ (with
normalized Haar measure $dg$) and every finitely supported family
$(y_\gamma)_{\gamma\in\widehat G}$ in $Y$,
\[
\Bigl(\int_G\Bigl\|\sum_{\gamma\in\widehat G}y_\gamma\,\gamma(g)\Bigr\|_Y^2\,dg\Bigr)^{1/2}
\le K\Bigl(\sum_{\gamma\in\widehat G}\norm{y_\gamma}_Y^r\Bigr)^{1/r}.
\]
Let $r'=r/(r-1)\in[2,\infty)$ be the conjugate exponent. For any integer
$A\ge2$ and any $f\in\ell_A^2(Y)$, applying this inequality on $G=G_A$ with
$y_a=f(a)$ ($0\le a<A$) and using H\"older's inequality with $r\le2$ on the
probability space $G_A$ yields
\begin{align*}
A\norm{(\mathcal F_A\otimes\Id_Y)f}_{\ell_A^2(Y)}
&=\Bigl(\frac1A\sum_{b=0}^{A-1}\Bigl\|\sum_{a=0}^{A-1}e^{2\pi iab/A}f(a)\Bigr\|_Y^2\Bigr)^{1/2} \\
&\le K\Bigl(\sum_{a=0}^{A-1}\norm{f(a)}_Y^r\Bigr)^{1/r}
=K\,A^{1/r}\Bigl(\frac1A\sum_{a=0}^{A-1}\norm{f(a)}_Y^r\Bigr)^{1/r}
\le K\,A^{1/r}\norm f_{\ell_A^2(Y)}.
\end{align*}
Dividing by $A$ gives $\rho_A(Y)\le KA^{-(1-1/r)}=KA^{-1/r'}$ for all
integers $A\ge2$. By Lemma~\ref{lem:L2}(iii), for every $k\ge1$,
\[
kA_k^{-1/k}<\rho_{A_k}(E_k)\le\rho_{A_k}(Y)\le KA_k^{-1/r'}.
\]
Choosing $k\ge\max\{K,r'\}$ gives $k\ge K$ and (since $A_k\ge2$)
$A_k^{-1/k}\ge A_k^{-1/r'}$, a contradiction.
\end{proof}

\subsection{Exponential Schur multipliers and bandlimited translations}

Before turning to the digit expansion, we establish two elementary analytic
lemmas. The first replaces the projective tensor product machinery of
\cite[Section~3.1]{Yao} by a direct power-series argument.

\begin{lemma}[exponential Schur multiplier]\label{lem:schur-exp}
Let $(U,\mu_U)$ and $(V,\mu_V)$ be probability spaces, let $Z$ be a complex
Banach space, and let $S\in\mathcal L\bigl(L^2(U;Z),L^2(V;Z)\bigr)$ be
represented by an operator-valued kernel $K:V\times U\to\mathcal L(Z)$ in the
sense that $\sup_{(v,u)\in V\times U}\norm{K(v,u)}_{\mathcal L(Z)}\le M_K<\infty$
and, for every $f\in L^2(U;Z)$ and $\mu_V$-a.e.\ $v\in V$, the map
$u\mapsto K(v,u)f(u)$ is Bochner integrable on $U$ with
\[
(Sf)(v)=\int_U K(v,u)f(u)\,d\mu_U(u).
\]
Let $\alpha:V\to\C$ and $\beta:U\to\C$ be bounded measurable functions, and let
$T\in\mathcal L(Z)$. Define $(M_\varphi g)(z)=\varphi(z)g(z)$ and
$(T^ng)(v)=T^n(g(v))$, with the conventions $\alpha^0=\beta^0=1$ and
$T^0=\Id_Z$. Then the series
\[
\widetilde S=\sum_{n=0}^\infty\frac1{n!}M_{\alpha^n}\,T^n\,S\,M_{\beta^n}
\]
converges absolutely in $\mathcal L\bigl(L^2(U;Z),L^2(V;Z)\bigr)$, satisfies
\[
\norm{\widetilde S}_{L^2(U;Z)\to L^2(V;Z)}
\le\exp\bigl(\norm\alpha_\infty\norm\beta_\infty\norm T_{\mathcal L(Z)}\bigr)\,\norm S_{L^2(U;Z)\to L^2(V;Z)},
\]
and is represented in the same sense by the kernel
$\widetilde K(v,u)=e^{\alpha(v)\beta(u)T}K(v,u)$, which satisfies
$\sup_{(v,u)\in V\times U}\norm{\widetilde K(v,u)}_{\mathcal L(Z)}\le\exp\bigl(\norm\alpha_\infty\norm\beta_\infty\norm T_{\mathcal L(Z)}\bigr)M_K$.
\end{lemma}

\begin{proof}
Set $B=\norm\alpha_\infty\norm\beta_\infty\norm T_{\mathcal L(Z)}$. For each
$n\ge0$, we have $\norm{M_{\alpha^n}}\le\norm\alpha_\infty^n$,
$\norm{M_{\beta^n}}\le\norm\beta_\infty^n$, and
$\norm{T^n}_{L^2(V;Z)\to L^2(V;Z)}\le\norm T_{\mathcal L(Z)}^n$, whence
\[
\Bigl\|\frac1{n!}M_{\alpha^n}T^nSM_{\beta^n}\Bigr\|_{L^2(U;Z)\to L^2(V;Z)}
\le\frac{B^n}{n!}\,\norm S.
\]
Summing over $n\ge0$ gives absolute convergence in operator norm to
$\widetilde S$ with $\norm{\widetilde S}\le e^B\norm S$. The uniform kernel
bound $\norm{\widetilde K(v,u)}_{\mathcal L(Z)}\le e^BM_K$ is immediate from
$\norm{e^{\alpha(v)\beta(u)T}}_{\mathcal L(Z)}\le e^B$.

Fix $f\in L^2(U;Z)$; since $\mu_U$ is a probability measure,
$f\in L^1(U;Z)$. For each $n\ge0$, $\beta^nf\in L^2(U;Z)$, so there is a
$\mu_V$-null set $N_n\subset V$ such that for all $v\in V\setminus N_n$,
$u\mapsto K(v,u)\beta(u)^nf(u)$ is Bochner integrable on $U$ and
$(SM_{\beta^n}f)(v)=\int_U K(v,u)\beta(u)^nf(u)\,d\mu_U(u)$. Since
$T^n\in\mathcal L(Z)$ commutes with Bochner integration, the $n$-th term
$g_{v,n}(u)=\frac1{n!}\alpha(v)^n\beta(u)^nT^nK(v,u)f(u)$ is Bochner
integrable in $u$ for all $v\in V\setminus N_n$, with integral
$\bigl(\frac1{n!}M_{\alpha^n}T^nSM_{\beta^n}f\bigr)(v)$. Put
$N=\bigcup_{n=0}^\infty N_n$, which is $\mu_V$-null. For every
$v\in V\setminus N$ and every $u\in U$,
$\norm{g_{v,n}(u)}_Z\le\frac{B^n}{n!}M_K\norm{f(u)}_Z$, so the series
$\sum_{n=0}^\infty g_{v,n}(u)$ converges in $Z$ to
$\widetilde K(v,u)f(u)$, which is therefore strongly measurable in $u$, and
$\sum_{n=0}^\infty\int_U\norm{g_{v,n}(u)}_Z\,d\mu_U(u)\le e^BM_K\norm f_{L^1(U;Z)}<\infty$.
By dominated convergence for Bochner integrals, $u\mapsto\widetilde K(v,u)f(u)$
is Bochner integrable on $U$ and the partial sums
$\widetilde S_m=\sum_{n=0}^m\frac1{n!}M_{\alpha^n}T^nSM_{\beta^n}$ satisfy
$(\widetilde S_mf)(v)\to\int_U\widetilde K(v,u)f(u)\,d\mu_U(u)$ in $Z$ for
every $v\in V\setminus N$. On the other hand $\widetilde S_mf\to\widetilde Sf$
in $L^2(V;Z)$, so along a subsequence $(\widetilde S_{m_k}f)(v)\to(\widetilde Sf)(v)$
for $\mu_V$-a.e.\ $v\in V$. Comparing the two limits gives the kernel
representation.
\end{proof}

\begin{lemma}[Bernstein bound and translations on $\mathcal B_\Delta(E)$; after Yao {\cite[Lemma~3.4]{Yao}}]\label{lem:bernstein-exp}
There is an absolute constant $C_\chi>0$ with the following property. For every
complex Banach space $E$ and every $\Delta>0$, the distributional derivative
$D=d/ds$ restricts to a bounded linear operator on $\mathcal B_\Delta(E)$
satisfying $\norm D_{\mathcal L(\mathcal B_\Delta(E))}\le C_\chi\Delta$.
Moreover, for every $h\in\R$, the translation $(\tau_hf)(s)=f(s+h)$ preserves
$\mathcal B_\Delta(E)$ as an isometry and satisfies
\[
\tau_h|_{\mathcal B_\Delta(E)}=e^{hD}=\sum_{n=0}^\infty\frac{h^nD^n}{n!},
\]
with convergence in operator norm on $\mathcal B_\Delta(E)$.
\end{lemma}

\begin{proof}
Fix once and for all $\chi\in C_c^\infty(\R)$ equal to $1$ on $[-2,2]$, set
$\kappa=\check\chi\in\mathcal S(\R)$, and put $C_\chi=\norm{\kappa'}_{L^1(\R)}$.
For $\Delta>0$, set $\kappa_\Delta(s)=\Delta\kappa(\Delta s)$, so that
$\widehat{\kappa_\Delta}(\xi)=\chi(\xi/\Delta)$,
$\norm{\kappa_\Delta}_{L^1(\R)}=\norm\kappa_{L^1(\R)}$, and
$\norm{\kappa_\Delta'}_{L^1(\R)}=\Delta\norm{\kappa'}_{L^1(\R)}=C_\chi\Delta$.
For any $g\in L^1(\R)$ and $f\in L^2(\R;E)$, vector-valued Young's inequality
(Minkowski's integral inequality for the Bochner integral) shows that
$(g*f)(t)=\int_\R g(s)f(t-s)\,ds$ defines an element of $L^2(\R;E)$ with
$\norm{g*f}_{L^2(\R;E)}\le\norm g_{L^1(\R)}\norm f_{L^2(\R;E)}$.

We first show that $\kappa_\Delta*f=f$ in $L^2(\R;E)$ for every
$f\in\mathcal B_\Delta(E)$. Let $\varphi\in C_c^\infty(\R)$. Since
$\int_\R\int_\R\abs{\kappa_\Delta(s)}\norm{f(t-s)}_E\abs{\widehat\varphi(t)}\,ds\,dt
\le\norm{\kappa_\Delta}_{L^1}\norm f_{L^2}\norm{\widehat\varphi}_{L^2}<\infty$,
Fubini's theorem gives
\[
\int_\R(\kappa_\Delta*f)(t)\,\widehat\varphi(t)\,dt
=\int_\R f(u)\Bigl(\int_\R\kappa_\Delta(s)\widehat\varphi(u+s)\,ds\Bigr)\,du.
\]
Writing $\widehat\varphi(u+s)=\int_\R\varphi(\xi)e^{-i(u+s)\xi}\,d\xi$ and
applying Fubini's theorem again, the inner integral equals
$\int_\R\varphi(\xi)\widehat{\kappa_\Delta}(\xi)e^{-iu\xi}\,d\xi
=\widehat{\chi(\cdot/\Delta)\varphi}(u)$. Hence
\[
\int_\R\bigl((\kappa_\Delta*f)(t)-f(t)\bigr)\,\widehat\varphi(t)\,dt
=\int_\R f(u)\,\widehat{(\chi(\cdot/\Delta)-1)\varphi}(u)\,du=0,
\]
because $\chi(\cdot/\Delta)-1$ vanishes on $[-2\Delta,2\Delta]$ and thus
$(\chi(\cdot/\Delta)-1)\varphi\in C_c^\infty(\R\setminus[-\Delta,\Delta])$.
Put $w=\kappa_\Delta*f-f\in L^2(\R;E)$. Since $C_c^\infty(\R)$ is dense in
$L^2(\R)$ and the scalar Fourier transform is an $L^2$-isomorphism,
$\{\widehat\varphi:\varphi\in C_c^\infty(\R)\}$ is dense in $L^2(\R)$, whence
$\int_\R w(t)\psi(t)\,dt=0$ for every $\psi\in L^2(\R)$, and in particular
$\int_B w(t)\,dt=0$ for every bounded Borel set $B\subset\R$. As $w$ is
strongly measurable, it is essentially separably valued: after modifying $w$ on
a null set, its image lies in a separable closed subspace $E_0\subseteq E$.
Choosing a countable norming sequence $(\Lambda_m)_{m\ge1}$ in the unit ball of
$E_0^*$, we have $\int_B\Lambda_m(w(t))\,dt=0$ for all bounded Borel sets $B$,
so $\Lambda_m(w(t))=0$ for a.e.\ $t$ and every $m$; hence $w=0$ in
$L^2(\R;E)$, i.e., $\kappa_\Delta*f=f$.

Next, for $f\in\mathcal B_\Delta(E)$, define $Df=\kappa_\Delta'*f\in L^2(\R;E)$.
For every $\psi\in\mathcal S(\R)$, Fubini's theorem and integration by parts in
$s$ yield
\begin{align*}
\int_\R(\kappa_\Delta'*f)(t)\,\psi(t)\,dt
&=\int_\R f(u)\Bigl(\int_\R\kappa_\Delta'(s)\psi(u+s)\,ds\Bigr)\,du \\
&=-\int_\R f(u)\Bigl(\int_\R\kappa_\Delta(s)\psi'(u+s)\,ds\Bigr)\,du \\
&=-\int_\R(\kappa_\Delta*f)(t)\,\psi'(t)\,dt
=-\int_\R f(t)\,\psi'(t)\,dt,
\end{align*}
so $Df$ is the distributional derivative of $f$. For
$\varphi\in C_c^\infty(\R\setminus[-\Delta,\Delta])$, setting
$\psi=\widehat\varphi$ gives $\psi'(t)=\widehat{-i\xi\varphi}(t)$ with
$-i\xi\varphi\in C_c^\infty(\R\setminus[-\Delta,\Delta])$, so
$\int_\R(Df)(t)\widehat\varphi(t)\,dt=-\int_\R f(t)\widehat{-i\xi\varphi}(t)\,dt=0$;
thus $Df\in\mathcal B_\Delta(E)$. By Young's inequality,
$\norm{Df}_{L^2(\R;E)}\le\norm{\kappa_\Delta'}_{L^1(\R)}\norm f_{L^2(\R;E)}=C_\chi\Delta\norm f_{L^2(\R;E)}$,
so $D\in\mathcal L(\mathcal B_\Delta(E))$ with $\norm D\le C_\chi\Delta$.

Now fix $h\in\R$ and $f\in\mathcal B_\Delta(E)$. Clearly $\tau_h$ is an
isometry of $L^2(\R;E)$. For $\varphi\in C_c^\infty(\R\setminus[-\Delta,\Delta])$,
changing variables $u=t+h$ gives
\[
\int_\R f(t+h)\widehat\varphi(t)\,dt=\int_\R f(u)\widehat\varphi(u-h)\,du
=\int_\R f(u)\widehat{e^{ih\cdot}\varphi}(u)\,du=0,
\]
so $\tau_hf\in\mathcal B_\Delta(E)$. Direct substitution in the convolution
integral gives $\tau_h(\kappa_\Delta*f)=(\tau_h\kappa_\Delta)*f$ and
$\tau_h(\kappa_\Delta'*f)=(\tau_h\kappa_\Delta')*f=\kappa_\Delta'*(\tau_hf)=D(\tau_hf)$.
By Taylor's theorem with integral remainder, for every $t\in\R$ and
$\sigma\ne0$,
\[
\frac{\kappa_\Delta(t+h+\sigma)-\kappa_\Delta(t+h)}{\sigma}-\kappa_\Delta'(t+h)
=\sigma\int_0^1(1-\theta)\,\kappa_\Delta''(t+h+\theta\sigma)\,d\theta.
\]
Minkowski's integral inequality and translation invariance of $L^1(\R)$ give
\[
\Bigl\|\frac{\tau_{h+\sigma}\kappa_\Delta-\tau_h\kappa_\Delta}{\sigma}-\tau_h\kappa_\Delta'\Bigr\|_{L^1(\R)}
\le\frac{\abs\sigma}2\norm{\kappa_\Delta''}_{L^1(\R)}\longrightarrow0
\qquad(\sigma\to0).
\]
By Young's inequality, for every $f\in\mathcal B_\Delta(E)$ the map
$h\mapsto\tau_hf$ is differentiable from $\R$ into $\mathcal B_\Delta(E)$ with
$\frac{d}{dh}(\tau_hf)=(\tau_h\kappa_\Delta')*f=D(\tau_hf)$. Since
$D\in\mathcal L(\mathcal B_\Delta(E))$, the power series
$e^{sD}=\sum_{n=0}^\infty\frac{s^nD^n}{n!}$ converges in operator norm for
every $s\in\R$, and $h\mapsto e^{-hD}$ is differentiable in operator norm with
derivative $-e^{-hD}D$. Hence $F(h)=e^{-hD}\tau_hf$ satisfies
\[
F'(h)=-e^{-hD}D\tau_hf+e^{-hD}D\tau_hf=0\qquad(h\in\R).
\]
For every $\Lambda\in\mathcal B_\Delta(E)^*$, $\frac{d}{dh}\Lambda(F(h))=\Lambda(F'(h))=0$,
so $\Lambda(F(h))=\Lambda(F(0))=\Lambda(f)$. By the Hahn--Banach theorem,
$e^{-hD}\tau_hf=f$, hence $\tau_hf=e^{hD}f$ for all $h\in\R$ and
$f\in\mathcal B_\Delta(E)$.
\end{proof}

\subsection{Base-\texorpdfstring{$A$}{A} digit expansion and bilinear shift estimates}

Fix integers $A\ge2$ and $N\ge1$, and set $\Lambda_N=2\pi A^N$. For a complex
Banach space $E$, $\Delta>0$, and $\beta\in[0,1]$, set $Z=\mathcal B_\Delta(E)$.
By Lemma~\ref{lem:bernstein-exp}, the map $h\mapsto\tau_h|_Z=e^{hD}$ is
operator-norm continuous from $\R$ into $\mathcal L(Z)$ with $\norm{\tau_h|_Z}=1$.
Hence for every $g\in L^2([0,1];Z)$ and every $y\in[0,1]$, the map
$x\mapsto e^{i\Lambda_Nxy}\tau_{\beta xy}g(x)$ is strongly measurable and
Bochner integrable from $[0,1]$ into $Z$, and
\[
(\mathcal T_{N,\beta}g)(y)=\int_0^1e^{i\Lambda_Nxy}\,\tau_{\beta xy}g(x)\,dx
\]
depends continuously on $y\in[0,1]$ in $Z$ (by dominated convergence),
satisfies $\norm{(\mathcal T_{N,\beta}g)(y)}_Z\le\norm g_{L^2([0,1];Z)}$,
and hence defines a bounded operator $\mathcal T_{N,\beta}$ on $L^2([0,1];Z)$.
Under the canonical Fubini isometry
$L^2([0,1];L^2(\R;E))\cong L^2([0,1]\times\R;E)$ (verified on finite linear
combinations of simple functions $\mathbf 1_I(x)\mathbf 1_J(s)e$),
$L^2([0,1];Z)$ identifies with a closed subspace of $L^2([0,1]\times\R;E)$,
and testing against $\varphi\in L^2(\R)$ shows that
\[
(\mathcal T_{N,\beta}g)(y,s)=\int_0^1e^{i\Lambda_Nxy}g(x,s+\beta xy)\,dx
\qquad\text{for a.e.\ }(y,s)\in[0,1]\times\R.
\]

\begin{proposition}[after Yao {\cite[Proposition~3.5]{Yao}}]\label{prop:digit}
Let $E$ be a complex Banach space, let $A\ge2$ and $N\ge1$ be integers, and
suppose that $\Delta>0$, $\delta\ge0$, and $\beta\in[0,1]$ satisfy
$\beta\Delta\le\delta\Lambda_N$. Then every
$g\in L^2([0,1];\mathcal B_\Delta(E))$ satisfies
\[
\norm{\mathcal T_{N,\beta}g}_{L^2([0,1]\times\R;E)}
\le C_0\bigl(C_1\,e^{C_2\delta A}\,\rho_A(E)\bigr)^N\norm g_{L^2([0,1]\times\R;E)},
\]
where $C_0=e^{2\pi}$, $C_1=e^{2\pi}$, and $C_2=3\pi C_\chi$ are absolute
constants (with $C_\chi$ as in Lemma~\ref{lem:bernstein-exp}).
\end{proposition}

\begin{proof}
Set $Z=\mathcal B_\Delta(E)$ and discard the endpoints $\{1\}$ of measure zero.
Equip $U=(\Z/A\Z)_a^N\times[0,1)_u$ and $V=(\Z/A\Z)_b^N\times[0,1)_v$ with the
product of normalized counting measure and Lebesgue measure. Identifying each
residue class with its representative in $\{0,\dots,A-1\}$, the base-$A$
expansions
\begin{equation}\label{eq:digit-exp}
x(a,u)=\sum_{i=1}^Na_iA^{-i}+A^{-N}u,\qquad
y(b,v)=\sum_{j=1}^Nb_jA^{-j}+A^{-N}v
\end{equation}
give measure-preserving bijections $U\to[0,1)$ and $V\to[0,1)$ (indeed
$\lfloor A^Nx\rfloor=\sum_{i=1}^Na_iA^{N-i}$ and $u=A^Nx-\lfloor A^Nx\rfloor$).
Thus the pullback maps $(\mathcal U_Ng)(a,u)=g(x(a,u))$ and
$(\mathcal V_Ng)(b,v)=g(y(b,v))$ are isometric isomorphisms
$L^2([0,1);Z)\to L^2(U;Z)$ and $L^2([0,1);Z)\to L^2(V;Z)$, and for every
$F\in L^1([0,1);Z)$ one has
$\int_0^1F(x)\,dx=A^{-N}\sum_{a\in(\Z/A\Z)^N}\int_0^1F(x(a,u))\,du$.

For $j=1,\dots,N$, set $i_j=N+1-j$,
\[
m_j(b)=\sum_{k=1}^{j-1}b_kA^{j-1-k}\in\Z_{\ge0}\quad(m_1=0),\qquad
\theta_j(b,v)=\sum_{k=j+1}^Nb_kA^{j-k}+vA^{j-N}.
\]
Since $0\le b_k\le A-1$ and $0\le v<1$, we have
$0\le\theta_j(b,v)<(A-1)\sum_{k=j+1}^NA^{j-k}+A^{j-N}=1$ (with
$\theta_N(b,v)=v$), so also $0\le(b_j+\theta_j(b,v))/A<1$, and
\[
A^{j-1}y=m_j+\frac{b_j+\theta_j}{A}\qquad(1\le j\le N).
\]
Writing $A^Nxy=\sum_{i=1}^Na_iA^{N-i}y+uy=\sum_{j=1}^Na_{i_j}A^{j-1}y+uy$
therefore yields
\[
A^Nxy=\sum_{j=1}^Na_{i_j}m_j+\sum_{j=1}^N\frac{a_{i_j}b_j}{A}
+\sum_{j=1}^N\theta_j\frac{a_{i_j}}{A}+yu.
\]
Put
\begin{equation}\label{eq:h0h1}
h_0(a,b)=A^{-N}\sum_{j=1}^Na_{i_j}m_j(b),\qquad
h_1\bigl((b,v),(a,u)\bigr)=A^{1-N}\sum_{j=1}^N\frac{b_j+\theta_j(b,v)}{A}\frac{a_{i_j}}{A}+A^{-N}y(b,v)u,
\end{equation}
and
\[
\Phi\bigl((b,v),(a,u)\bigr)=2\pi\Bigl(\sum_{j=1}^N\theta_j(b,v)\frac{a_{i_j}}{A}+y(b,v)u\Bigr).
\]
Then $xy=h_0+h_1$, and since $\sum_{j=1}^Na_{i_j}m_j\in\Z$, we have
\[
e^{i\Lambda_Nxy}=\exp\Bigl(2\pi i\sum_{j=1}^N\frac{a_{i_j}b_j}{A}\Bigr)\,e^{i\Phi}.
\]

We next factor the finite Fourier core. For $0\le j\le N$ define
\[
\mathcal X_j=L^2\bigl((\Z/A\Z)_b^j\times(\Z/A\Z)_a^{N-j}\times[0,1)_u;Z\bigr),
\]
so $\mathcal X_0=L^2(U;Z)$, and let $Y_N=L^2(V;Z)$. For $1\le j\le N$, note
that $N-(j-1)=i_j$ and $m_j(b)$ depends only on $b_1,\dots,b_{j-1}$. Define
$D_j:\mathcal X_{j-1}\to\mathcal X_{j-1}$ and
$F_j:\mathcal X_{j-1}\to\mathcal X_j$ by
\begin{align*}
(D_jf)(b_1,\dots,b_{j-1},a_1,\dots,a_{i_j},u)
&=\tau_{\beta a_{i_j}A^{-N}m_j(b)}\bigl(f(b_1,\dots,b_{j-1},a_1,\dots,a_{i_j},u)\bigr), \\
(F_jf)(b_1,\dots,b_j,a_1,\dots,a_{i_j-1},u)
&=\frac1A\sum_{d=0}^{A-1}e^{2\pi idb_j/A}f(b_1,\dots,b_{j-1},a_1,\dots,a_{i_j-1},d,u).
\end{align*}
Since each $\tau_s|_Z$ is an isometry of $Z$, $D_j$ is an isometry of
$\mathcal X_{j-1}$. For each fixed tuple
$(b_1,\dots,b_{j-1},\allowbreak a_1,\dots,a_{i_j-1},u)$,
$F_j$ acts as $\mathcal F_A\otimes\Id_Z$ in the variable $a_{i_j}\mapsto b_j$;
averaging over the remaining discrete variables and integrating over $u\in[0,1)$
gives $\norm{F_j}\le\rho_A(Z)\le\rho_A(E)$, where the last step is
Lemma~\ref{lem:L2}(i) applied to the closed subspace
$Z=\mathcal B_\Delta(E)\subseteq L^2(\R;E)$. Define $J:\mathcal X_N\to Y_N$ by
$(Jf)(b,v)=\int_0^1f(b,u)\,du$; by Cauchy--Schwarz, $\norm J\le1$. Set
\[
S_N=JF_ND_N\cdots F_1D_1:L^2(U;Z)\longrightarrow L^2(V;Z).
\]
Then
\begin{equation}\label{eq:SN-bound}
\norm{S_N}_{L^2(U;Z)\to L^2(V;Z)}
\le\norm J\prod_{j=1}^N\norm{F_j}\norm{D_j}\le\rho_A(E)^N.
\end{equation}
Since each $m_k(b)$ depends only on $b_1,\dots,b_{k-1}$ and the translations
$\tau_s$ commute and satisfy $\tau_s\tau_t=\tau_{s+t}$, induction on
$k=1,\dots,N$ shows that
\begin{align*}
&(F_kD_k\cdots F_1D_1f)(b_1,\dots,b_k,a_1,\dots,a_{N-k},u) \\
&\qquad=\frac1{A^k}\sum_{a_{N-k+1},\dots,a_N=0}^{A-1}
\exp\Bigl(2\pi i\sum_{j=1}^k\frac{a_{i_j}b_j}{A}\Bigr)\,
\tau_{\beta A^{-N}\sum_{j=1}^ka_{i_j}m_j(b)}f(a,u).
\end{align*}
Taking $k=N$ and applying $J$ shows that $S_N$ is represented by the kernel
\[
K_{S_N}\bigl((b,v),(a,u)\bigr)
=\exp\Bigl(2\pi i\sum_{j=1}^N\frac{a_{i_j}b_j}{A}\Bigr)\,\tau_{\beta h_0(a,b)}\in\mathcal L(Z),
\]
which takes only finitely many values and satisfies
$\norm{K_{S_N}((b,v),(a,u))}_{\mathcal L(Z)}=1$ everywhere.

We now multiply $K_{S_N}$ by the remaining phase and translation factors by
applying Lemma~\ref{lem:schur-exp} sequentially $2(N+1)$ times:
\begin{itemize}
\item First, apply Lemma~\ref{lem:schur-exp} $N$ times with
$\alpha=\theta_j$, $\beta_U=a_{i_j}/A$, and $T=2\pi i\,\Id_Z$ ($1\le j\le N$),
and once with $\alpha=y$, $\beta_U=u$, and $T=2\pi i\,\Id_Z$. Every scalar
function has $L^\infty$ norm at most $1$ and $\norm T_{\mathcal L(Z)}=2\pi$, so
these $N+1$ steps multiply the operator norm bound by at most $e^{2\pi(N+1)}$.
\item Next, with $D\in\mathcal L(Z)$ from Lemma~\ref{lem:bernstein-exp}
($\norm D_{\mathcal L(Z)}\le C_\chi\Delta$), apply Lemma~\ref{lem:schur-exp}
$N$ times with $\alpha=(b_j+\theta_j)/A$, $\beta_U=a_{i_j}/A$, and
$T=\beta A^{1-N}D$ ($1\le j\le N$), and once with $\alpha=y$, $\beta_U=u$, and
$T=\beta A^{-N}D$. Again all scalar factors have $L^\infty$ norm at most $1$,
so these $N+1$ steps multiply the operator norm bound by at most
\[
\exp\Bigl(\beta(NA^{1-N}+A^{-N})\norm D_{\mathcal L(Z)}\Bigr)
\le\exp\bigl(C_\chi\beta\Delta(NA^{1-N}+A^{-N})\bigr).
\]
\end{itemize}
Because all scalar multiples of $\Id_Z$ and all operators of the form $e^{sD}$
commute with one another, the resulting operator
$\widetilde S_N\in\mathcal L\bigl(L^2(U;Z),L^2(V;Z)\bigr)$ is represented by
the kernel
\[
\widetilde K\bigl((b,v),(a,u)\bigr)
=e^{i\Phi}\,e^{\beta h_1D}\,K_{S_N}\bigl((b,v),(a,u)\bigr)
=e^{i\Lambda_Nxy}\,\tau_{\beta(h_0+h_1)}
=e^{i\Lambda_Nxy}\,\tau_{\beta xy},
\]
where we used $e^{\beta h_1D}\tau_{\beta h_0}=\tau_{\beta h_1}\tau_{\beta h_0}=\tau_{\beta xy}$
from Lemma~\ref{lem:bernstein-exp}. By the change-of-variables formula for
\eqref{eq:digit-exp}, for every $g\in L^2([0,1);Z)$ and a.e.\ $(b,v)\in V$ we
have $(\widetilde S_N\mathcal U_Ng)(b,v)=(\mathcal V_N\mathcal T_{N,\beta}g)(b,v)$,
hence $\mathcal V_N\mathcal T_{N,\beta}\mathcal U_N^{-1}=\widetilde S_N$.

Using $\beta\Delta\le\delta\Lambda_N=2\pi\delta A^N$ and the inequality
$NA+1\le\frac32NA$ (valid since $A\ge2$ and $N\ge1$), we have
\[
C_\chi\beta\Delta(NA^{1-N}+A^{-N})\le2\pi C_\chi\delta(NA+1)\le3\pi C_\chi\delta AN.
\]
Since $\mathcal U_N$ and $\mathcal V_N$ are isometries, combining
\eqref{eq:SN-bound} with the $2(N+1)$ applications of Lemma~\ref{lem:schur-exp}
yields
\[
\norm{\mathcal T_{N,\beta}}_{L^2([0,1];Z)\to L^2([0,1];Z)}
=\norm{\widetilde S_N}
\le e^{2\pi(N+1)}\,e^{3\pi C_\chi\delta AN}\,\rho_A(E)^N
=e^{2\pi}\bigl(e^{2\pi}e^{3\pi C_\chi\delta A}\rho_A(E)\bigr)^N.\qedhere
\]
\end{proof}

\begin{corollary}[after Yao {\cite[Corollary~3.6]{Yao}}]\label{cor:digit}
Let $1<p\le2$ and $1\le M<\infty$. There exist an integer $A\ge2$ and constants
$\delta>0$, $q\in(0,1)$, and $C_*\ge1$, depending only on $p$ and $M$
\textup{(}non-effective\textup{)}, such that $\varepsilon=\log(1/q)/\log A$
satisfies $0<\varepsilon<\frac12$ and, for every $E\in\cls$, $N\ge1$,
$\beta\in[0,1]$, and $\Delta>0$ with $\beta\Delta\le\delta\Lambda_N$,
\[
\norm{\mathcal T_{N,\beta}g}_{L^2([0,1]\times\R;E)}
\le C_*q^N\norm g_{L^2([0,1]\times\R;E)}
\qquad\bigl(g\in L^2([0,1];\mathcal B_\Delta(E))\bigr).
\]
\end{corollary}

\begin{proof}
Let $C_0,C_1,C_2$ be the absolute constants of Proposition~\ref{prop:digit} and
let $C_B,\eta_0>0$ be the constants of Theorem~\ref{thm:bourgain-unif}. Choose
an integer $A\ge2$ large enough that $C_1C_BA^{-\eta_0}\le\frac14$, then choose
$\delta>0$ small enough that $e^{C_2\delta A}\le2$, and set $q=\frac12$ and
$C_*=C_0=e^{2\pi}\ge1$. For every $E\in\cls$, Proposition~\ref{prop:digit} and
Theorem~\ref{thm:bourgain-unif} give
$C_1e^{C_2\delta A}\rho_A(E)\le2C_1C_BA^{-\eta_0}\le\frac12=q$, proving the
operator bound. Moreover, since $T_p(\C)=1\le M$ we have $\C\in\cls$, so
$C_1A^{-1/2}=C_1\rho_A(\C)\le C_1C_BA^{-\eta_0}\le\frac14$, whence
$A\ge16C_1^2=16e^{4\pi}>4$ and therefore $\varepsilon=\log2/\log A<\frac12$.
\end{proof}

\begin{proposition}[after Yao {\cite[estimate~(10) in the proof of Theorem~3.7]{Yao}}]\label{prop:est10}
Let $A,\delta,q,C_*,\varepsilon$ be as in Corollary~\ref{cor:digit}. For
$r\in\R\setminus\{0\}$, define
\[
(\mathsf A_rg)(y,s)=\int_0^1e^{irxy}g(x,s+xy)\,dx.
\]
For every $a>0$, every $E\in\cls$, every $H\ge1$, every $r\in\R$ with
$\abs r\ge aH$, every $\Delta\in(0,\delta\abs r]$, and every
$g\in L^2([0,1];\mathcal B_\Delta(E))$,
\[
\norm{\mathsf A_rg}_{L^2([0,1]\times\R;E)}
\le\sqrt2\,C_*\Bigl(\frac{2\pi A}{a}\Bigr)^\varepsilon H^{-\varepsilon}\norm g_{L^2([0,1]\times\R;E)}.
\]
\end{proposition}

\begin{proof}
All norms below are in $L^2([0,1]\times\R;E)$. First, since translations are
isometries of $L^2(\R;E)$, Minkowski's integral inequality and Cauchy--Schwarz
give the trivial bound
\[
\norm{\mathsf A_rg}^2
=\int_0^1\Bigl\|\int_0^1e^{irxy}\tau_{xy}g(x)\,dx\Bigr\|_{L^2(\R;E)}^2\,dy
\le\int_0^1\Bigl(\int_0^1\norm{g(x)}_{L^2(\R;E)}\,dx\Bigr)^2\,dy
\le\norm g^2.
\]
Next we reduce $r<0$ to $r>0$. If $r=-\abs r<0$, set
$\widetilde g(x,s)=g(1-x,-s)$. Then $\norm{\widetilde g}=\norm g$, and for a.e.\
$x\in[0,1]$ and every $\varphi\in C_c^\infty(\R\setminus[-\Delta,\Delta])$,
putting $\widetilde\varphi(\xi)=\varphi(-\xi)\in C_c^\infty(\R\setminus[-\Delta,\Delta])$
gives $\int_\R\widetilde g(x,s)\widehat\varphi(s)\,ds=\int_\R g(1-x,u)\widehat{\widetilde\varphi}(u)\,du=0$,
so $\widetilde g\in L^2([0,1];\mathcal B_\Delta(E))$. Substituting $x=1-u$ yields
\[
(\mathsf A_{-\abs r}g)(y,-s)
=\int_0^1e^{-i\abs r(1-u)y}g\bigl(1-u,-(s-y+uy)\bigr)\,du
=e^{-i\abs ry}(\mathsf A_{\abs r}\widetilde g)(y,s-y).
\]
Since $s\mapsto-s$ and $s\mapsto s-y$ preserve Lebesgue measure on $\R$ and
$\abs{e^{-i\abs ry}}=1$, we obtain $\norm{\mathsf A_{-\abs r}g}=\norm{\mathsf A_{\abs r}\widetilde g}$.

Assume therefore that $r>0$. If $r<2\pi A$, then $aH\le r<2\pi A$ implies
$H<2\pi A/a$, so $(2\pi A/a)^\varepsilon H^{-\varepsilon}>1$. Since $C_*\ge1$,
the trivial bound gives
\[
\norm{\mathsf A_rg}\le\norm g\le\sqrt2\,C_*\Bigl(\frac{2\pi A}{a}\Bigr)^\varepsilon H^{-\varepsilon}\norm g.
\]

Now suppose $r\ge2\pi A=\Lambda_1$, and choose the unique integer $N\ge1$ such
that $\Lambda_N\le r<A\Lambda_N$. Put $\beta=\Lambda_N/r\in(A^{-1},1]$ and
$\lambda=1/\beta=r/\Lambda_N\in[1,A)$. Then
$\beta\Delta\le\beta\delta r=\delta\Lambda_N$. Substituting $x=\beta u$ gives
\[
(\mathsf A_rg)(y,s)=\beta\int_0^\lambda e^{i\Lambda_Nuy}g(\beta u,s+\beta uy)\,du.
\]
Set $m=\lceil\lambda\rceil$, and for $1\le j\le m$ define
$g_j\in L^2([0,1];\mathcal B_\Delta(E))$ by
\[
g_j(v,s)=\begin{cases}
g\bigl(\beta(j-1+v),s\bigr),&j-1+v\le\lambda,\\
0,&j-1+v>\lambda.
\end{cases}
\]
Splitting $[0,\lambda]$ into $[j-1,j]\cap[0,\lambda]$ and setting $u=j-1+v$ on
the $j$-th piece gives
\[
(\mathsf A_rg)(y,s)
=\beta\sum_{j=1}^me^{i\Lambda_N(j-1)y}\,(\mathcal T_{N,\beta}g_j)\bigl(y,s+\beta(j-1)y\bigr),
\]
while changing variables gives
\[
\sum_{j=1}^m\norm{g_j}^2=\int_0^\lambda\norm{g(\beta u)}_{L^2(\R;E)}^2\,du=\lambda\norm g^2.
\]
Since $\abs{e^{i\Lambda_N(j-1)y}}=1$ and translations in $s$ preserve the norm,
the triangle inequality, Corollary~\ref{cor:digit}, and Cauchy--Schwarz give
\[
\norm{\mathsf A_rg}
\le\beta\sum_{j=1}^m\norm{\mathcal T_{N,\beta}g_j}
\le\beta\,C_*q^N\sum_{j=1}^m\norm{g_j}
\le\beta\,C_*q^N\sqrt m\Bigl(\sum_{j=1}^m\norm{g_j}^2\Bigr)^{1/2}
=C_*q^N\sqrt{\frac m\lambda}\,\norm g.
\]
Since $\lambda\ge1$, we have $m<\lambda+1\le2\lambda$, so $\sqrt{m/\lambda}\le\sqrt2$.
Finally, $q=A^{-\varepsilon}$ and $r<2\pi A^{N+1}$ imply
$q^N=A^{-N\varepsilon}\le(2\pi A/r)^\varepsilon\le(2\pi A/a)^\varepsilon H^{-\varepsilon}$,
which completes the proof.
\end{proof}

\begin{lemma}[frequency-localized bilinear shift bound; after Yao {\cite[Section~3]{Yao}}]\label{lem:yao}
Let $A,\delta,q,\varepsilon$ be as in Corollary~\ref{cor:digit} (so
$0<\varepsilon<\frac12$). For $0<a<b$ there is $C$ depending only on $p,M,a,b$
such that for every $E\in\cls$, every $H\ge1$, and every
$G\in L^2([0,1]\times\R;E)$ whose distributional Fourier transform in the
second variable is supported, for a.e.\ $x\in[0,1]$, in
$\{aH\le\abs\xi\le bH\}$, one has
\[
\Bigl\|\int_0^1G(x,s+xy)\,dx\Bigr\|_{L^2([0,1]_y\times\R_s;E)}
\le C\,H^{-\varepsilon}\norm G_{L^2([0,1]\times\R;E)}.
\]
\end{lemma}

\begin{proof}
Fix $0<\theta<\min\{\delta,1/2\}$. Cover the compact annulus
$\{a\le\abs\xi\le b\}$ by finitely many open intervals
$I_\nu=(r_\nu-\theta\abs{r_\nu},r_\nu+\theta\abs{r_\nu})$ with
$a\le\abs{r_\nu}\le b$, and choose a finite family of functions
$\chi_\nu\in C_c^\infty(I_\nu)$ whose sum $\chi=\sum_\nu\chi_\nu$ equals $1$
on an open neighbourhood of $\{a\le\abs\xi\le b\}$. These choices depend only
on $a,b,\theta$. Set $k_\nu=\check\chi_\nu\in\mathcal S(\R)$ and
$k_{\nu,H}(s)=Hk_\nu(Hs)$, so that $\norm{k_{\nu,H}}_{L^1(\R)}=\norm{k_\nu}_{L^1(\R)}$
is independent of $H$. Since convolution with $k_{\nu,H}\in L^1(\R)$ is a
bounded operator on $L^2(\R;E)$ of norm at most $\norm{k_\nu}_{L^1(\R)}$ by
Young's inequality, applying it fiberwise in $x\in[0,1]$ under the Fubini
identification $L^2([0,1]\times\R;E)\cong L^2([0,1];L^2(\R;E))$ (as above)
defines $G_\nu\in L^2([0,1]\times\R;E)$ by $G_\nu(x,\cdot)=k_{\nu,H}*G(x,\cdot)$
for a.e.\ $x\in[0,1]$, with
$\norm{G_\nu}_{L^2([0,1]\times\R;E)}\le\norm{k_\nu}_{L^1(\R)}\norm G_{L^2([0,1]\times\R;E)}$.

As in the proof of Lemma~\ref{lem:bernstein-exp}, for every $x\in[0,1]$ at
which $G(x,\cdot)\in L^2(\R;E)$ has distributional Fourier transform supported
in $\{aH\le\abs\xi\le bH\}$ (which holds for a.e.\ $x$) and every
$\varphi\in C_c^\infty(\R)$,
\[
\int_\R\Bigl(\sum_\nu G_\nu(x,s)-G(x,s)\Bigr)\widehat\varphi(s)\,ds
=\int_\R G(x,u)\,\widehat{(\chi(\cdot/H)-1)\varphi}(u)\,du=0,
\]
because $\chi(\cdot/H)-1$ vanishes on a neighbourhood of $\{aH\le\abs\xi\le bH\}$.
By the same Plancherel density and countable-norming argument as in
Lemma~\ref{lem:bernstein-exp}, $G=\sum_\nu G_\nu$ in $L^2([0,1]\times\R;E)$.

For each $\nu$, set $r=Hr_\nu$ (so $aH\le\abs r\le bH$) and
$\Delta=\theta\abs r\le\delta\abs r$, and put
$g_\nu(x,s)=e^{-irs}G_\nu(x,s)$. Then $\norm{g_\nu}=\norm{G_\nu}$. For every
$x\in[0,1]$ with $G(x,\cdot)\in L^2(\R;E)$ and every
$\varphi\in C_c^\infty(\R\setminus[-\Delta,\Delta])$,
using $e^{-irs}\widehat\varphi(s)=\widehat{\varphi(\cdot-r)}(s)$ gives
\[
\int_\R g_\nu(x,s)\widehat\varphi(s)\,ds
=\int_\R G_\nu(x,s)\widehat{\varphi(\cdot-r)}(s)\,ds
=\int_\R G(x,u)\,\widehat{\chi_\nu(\cdot/H)\varphi(\cdot-r)}(u)\,du=0,
\]
because $\supp\chi_\nu(\cdot/H)\subseteq(r-\Delta,r+\Delta)$ while
$\varphi(\cdot-r)$ vanishes on $[r-\Delta,r+\Delta]$. Thus
$g_\nu\in L^2([0,1];\mathcal B_\Delta(E))$. Finally,
$G_\nu(x,s+xy)=e^{irs}e^{irxy}g_\nu(x,s+xy)$ gives
$\int_0^1G_\nu(x,s+xy)\,dx=e^{irs}(\mathsf A_rg_\nu)(y,s)$. Applying
Proposition~\ref{prop:est10} to each $\nu$ and summing over the finite index
set yields the claim.
\end{proof}

\subsection{Translations of the torus and the directional estimate}

Outside the proofs of Lemma~\ref{lem:L2}(ii) and Lemma~\ref{lem:yao} above,
the type of $E$ enters Sections~\ref{sec:yao}--\ref{sec:latitude} only through
Lemma~\ref{lem:yao} and Lemma~\ref{lem:L2}(ii). We now transfer
Lemma~\ref{lem:yao} to translations on the torus.

Let $X=L^2(\T^2;E)$ with the probability Haar measure of $\T^2$; by
Lemma~\ref{lem:L2}(ii), $X\in\cls$. For $w\in\R^2$ let $\tau_w$ be the
translation $(\tau_wg)(t,u)=g((t,u)+w)$, an isometry of $X$, and for
$v\in\R^2$ and $\sigma\in\R$ put $U_v(\sigma)=\tau_{\sigma v}$. Write
$e_l(t,u)=e^{i(l_1t+l_2u)}$ for $l=(l_1,l_2)\in\Z^2$. A \emph{trigonometric
polynomial} in $X$ is a finite sum $g=\sum_lc_l\,e_l$ with $c_l\in E$; its
frequencies are the $l$ with $c_l\ne0$. Such polynomials are dense in $X$
(Fej\'er means). For $\varphi\in\mathcal S(\R)$ put
$h_\varphi(s)=\frac1{2\pi}\widehat\varphi(s)\in\mathcal S(\R)$, so that
$\varphi(\sigma)=\int_\R h_\varphi(s)e^{is\sigma}\,ds$ by Fourier inversion.
For $v\in\R^2$ and $H>0$, define the Fourier multiplier $\varphi(D_v/H)$ on
trigonometric polynomials by $e_l\mapsto\varphi(v\cdot l/H)e_l$.

\begin{lemma}\label{lem:mult}
\begin{enumerate}
\item[(i)] $\varphi(D_v/H)$ extends uniquely to a bounded operator on $X$,
given by
\[
\varphi(D_v/H)g=\int_\R h_\varphi(s)\,U_v(s/H)g\,ds,
\]
and satisfies $\norm{\varphi(D_v/H)}_{X\to X}\le\norm{h_\varphi}_{L^1(\R)}$
for every $v\in\R^2$ and $H>0$.
\item[(ii)] Let $c>0$ and $K>0$. If $g\in X$ is a trigonometric polynomial with
frequencies in $\{\abs{l_1}+\abs{l_2}\le cK\}$, then
$\norm{\partial_tg}_X+\norm{\partial_ug}_X\le C_cK\norm g_X$, and
$\norm{\tau_wg-\tau_{w'}g}_X\le C_cK\abs{w-w'}\norm g_X$ for all $w,w'\in\R^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since translations act strongly continuously on $X$ (by density of
$C(\T^2;E)$) and isometrically, the Bochner integral
$g\mapsto\int_\R h_\varphi(s)U_v(s/H)g\,ds$ defines a bounded operator on $X$
of norm at most $\norm{h_\varphi}_{L^1(\R)}$. On each mode $e_l$,
$U_v(s/H)e_l=e^{is(v\cdot l)/H}e_l$, so the integral evaluates to
$\varphi(v\cdot l/H)e_l$; density of trigonometric polynomials gives the
claim.

(ii) Fix $\phi\in C_c^\infty(\R)$ equal to $1$ on $[-c,c]$ and put
$\varphi_1(\sigma)=i\sigma\phi(\sigma)$. For $g=\sum_lc_le_l$ with
$\abs{l_1}+\abs{l_2}\le cK$, we have $\phi(l_1/K)=\phi(l_2/K)=1$, so
$\partial_tg=K\,\varphi_1(D_{(1,0)}/K)g$ and
$\partial_ug=K\,\varphi_1(D_{(0,1)}/K)g$; apply (i) with
$C_c=2\norm{h_{\varphi_1}}_{L^1(\R)}$. For $w,w'\in\R^2$, differentiating the
finite sum $r\mapsto\tau_{w'+r(w-w')}g$ yields
\[
\tau_wg-\tau_{w'}g=\int_0^1\tau_{w'+r(w-w')}\bigl((w_1-w_1')\partial_tg+(w_2-w_2')\partial_ug\bigr)\,dr,
\]
and taking norms gives $\norm{\tau_wg-\tau_{w'}g}_X\le\abs{w-w'}(\norm{\partial_tg}_X+\norm{\partial_ug}_X)\le C_cK\abs{w-w'}\norm g_X$.
\end{proof}

\begin{proposition}[directional form of the bilinear shift estimate]\label{prop:dir}
Let $0<a_0<b_0$, and let $\varepsilon$ be as in Corollary~\ref{cor:digit}.
There is $C$ depending only on $p,M,a_0,b_0$ with the following property. Let
$E\in\cls$, $v\in\R^2$, $H>0$, and let $F\in L^2([0,1];X)$ take values in the
trigonometric polynomials with frequencies in a finite set $S\subset\Z^2$ such
that $a_0H\le\abs{v\cdot l}\le b_0H$ for all $l\in S$. Then
\[
\Bigl\|\int_0^1U_v(uw)F(u)\,du\Bigr\|_{L^2([0,1]_w;X)}
\le C(1+H)^{-\varepsilon}\norm F_{L^2([0,1];X)}.
\]
\end{proposition}

\begin{proof}
Write $F(u)=\sum_{l\in S}c_l(u)e_l$; each coefficient
$c_l(u)=\int_{\T^2}F(u)(\theta_1,\theta_2)e^{-i(l_1\theta_1+l_2\theta_2)}\,\frac{d\theta_1\,d\theta_2}{4\pi^2}$
lies in $L^2([0,1];E)$, so $(u,w)\mapsto U_v(uw)F(u)=\sum_{l\in S}e^{iuw(v\cdot l)}c_l(u)e_l$
is jointly strongly measurable. For $0<H<1$, Minkowski's inequality and
Cauchy--Schwarz give
\[
\Bigl\|\int_0^1U_v(uw)F(u)\,du\Bigr\|_{L^2([0,1]_w;X)}
\le\int_0^1\norm{F(u)}_X\,du\le\norm F_{L^2([0,1];X)}
\le2^\varepsilon(1+H)^{-\varepsilon}\norm F_{L^2([0,1];X)},
\]
since every $U_v(uw)$ is an isometry.

Now assume $H\ge1$. Fix $h\in\mathcal S(\R)$ with $\norm h_{L^2(\R)}=1$ and
$\supp\widehat h\subseteq[-1,1]$, and for $T\ge1$ put
$h_T(s)=T^{-1/2}h(s/T)$, so that $\norm{h_T}_{L^2(\R)}=1$,
$\norm{h_T'}_{L^2(\R)}=T^{-1}\norm{h'}_{L^2(\R)}$, and
$\supp\widehat{h_T}\subseteq[-1/T,1/T]$. Define $G(u,s)=h_T(s)\,U_v(s)F(u)$ on
$[0,1]\times\R$. Since $U_v(s)$ is an isometry of $X$,
$\norm G_{L^2([0,1]\times\R;X)}=\norm{h_T}_{L^2(\R)}\norm F_{L^2([0,1];X)}=\norm F_{L^2([0,1];X)}$.
Moreover, $G(u,s)=\sum_{l\in S}h_T(s)e^{is(v\cdot l)}c_l(u)e_l$, so for a.e.\
$u\in[0,1]$ and every $\varphi\in C_c^\infty(\R)$,
\[
\int_\R G(u,s)\widehat\varphi(s)\,ds
=\sum_{l\in S}\Bigl(\int_\R\varphi(\xi)\widehat{h_T}(\xi-v\cdot l)\,d\xi\Bigr)c_l(u)e_l.
\]
Hence the distributional Fourier transform of $s\mapsto G(u,s)$ is supported in
$\bigcup_{l\in S}[v\cdot l-1/T,\,v\cdot l+1/T]$. For every
$T\ge\max\{1,2/a_0\}$, we have $1/T\le\frac{a_0}2\le\frac{a_0}2H$, so this
support lies in $\{\frac{a_0}2H\le\abs\xi\le2b_0H\}$. Since $X\in\cls$ by
Lemma~\ref{lem:L2}(ii), Lemma~\ref{lem:yao} applied with the Banach space $X$
and annulus constants $a=a_0/2$, $b=2b_0$ gives
\[
\Bigl\|\int_0^1G(u,s+uw)\,du\Bigr\|_{L^2([0,1]_w\times\R_s;X)}
\le C_3H^{-\varepsilon}\norm F_{L^2([0,1];X)},
\]
where $C_3$ depends only on $p,M,a_0,b_0$.

Now $G(u,s+uw)=h_T(s+uw)\,U_v(s)\,U_v(uw)F(u)$. For every $u,w\in[0,1]$,
writing $h_T(s+uw)-h_T(s)=\int_0^{uw}h_T'(s+r)\,dr$ and applying Minkowski's
integral inequality yields
\[
\norm{h_T(\cdot+uw)-h_T(\cdot)}_{L^2(\R)}
\le\int_0^{uw}\norm{h_T'(\cdot+r)}_{L^2(\R)}\,dr
=uw\,\norm{h_T'}_{L^2(\R)}\le T^{-1}\norm{h'}_{L^2(\R)}.
\]
Since $U_v(s)$ and $U_v(uw)$ are isometries of $X$, Minkowski's inequality in
$L^2(\R_s;X)$ gives, for every $w\in[0,1]$,
\begin{align*}
&\Bigl\|\int_0^1\bigl(h_T(s+uw)-h_T(s)\bigr)U_v(s)U_v(uw)F(u)\,du\Bigr\|_{L^2(\R_s;X)} \\
&\qquad\le\int_0^1\norm{h_T(\cdot+uw)-h_T(\cdot)}_{L^2(\R)}\norm{F(u)}_X\,du
\le T^{-1}\norm{h'}_{L^2(\R)}\norm F_{L^2([0,1];X)},
\end{align*}
and taking the $L^2([0,1]_w)$ norm preserves this bound. On the other hand,
because $\norm{h_T}_{L^2(\R)}=1$ and $U_v(s)$ is an isometry of $X$,
\[
\Bigl\|h_T(s)\,U_v(s)\int_0^1U_v(uw)F(u)\,du\Bigr\|_{L^2([0,1]_w\times\R_s;X)}
=\Bigl\|\int_0^1U_v(uw)F(u)\,du\Bigr\|_{L^2([0,1]_w;X)}.
\]
By the triangle inequality, for every $T\ge\max\{1,2/a_0\}$,
\[
\Bigl\|\int_0^1U_v(uw)F(u)\,du\Bigr\|_{L^2([0,1]_w;X)}
\le\bigl(C_3H^{-\varepsilon}+T^{-1}\norm{h'}_{L^2(\R)}\bigr)\norm F_{L^2([0,1];X)}.
\]
Letting $T\to\infty$ and using $1+H\le2H$ (as $H\ge1$) yields the bound with
$C=2^\varepsilon\max\{1,C_3\}$.
\end{proof}

The constant $C$ does not depend on the direction or length of $v$; only the
frequency scale $H$ of the inner products $v\cdot l$ matters.

\section{Torus coordinates on \texorpdfstring{$\SU(2)$}{SU(2)}}\label{sec:geometry}

Identify $g\in\SU(2)$ with its first row $z=(z_1,z_2)\in S^3\subset\C^2$, so
$g=\bigl(\begin{smallmatrix}z_1&z_2\\-\bar z_2&\bar z_1\end{smallmatrix}\bigr)$.
For $g,h$ with first rows $z,w$, the $(1,1)$ entry of $gh^{-1}=gh^*$ is
$\ip zw=z_1\bar w_1+z_2\bar w_2$.

\begin{lemma}[coordinates]\label{lem:coord}
Write
$z=\bigl(\sqrt{(1+y)/2}\,e^{it},\ \sqrt{(1-y)/2}\,e^{i(t+u)}\bigr)$ with
$y\in[-1,1]$ and $(t,u)\in\T^2$. Then the probability Haar measure of
$\SU(2)$ is $\frac{dy}2\otimes\frac{dt\,du}{4\pi^2}$, the operator
$\lambda(d_\theta)$ is the translation $t\mapsto t-\theta$, and $P_R$ acts on
$c(y)e^{i(kt+nu)}$ as multiplication by $\psi(-k/R)$.
\end{lemma}

\begin{proof}
For the uniform measure on $S^3$, $\abs{z_1}^2$ is uniform on $[0,1]$ and the
arguments of $z_1,z_2$ are independent and uniform; the change
$(\arg z_1,\arg z_2)\mapsto(t,u)=(\arg z_1,\arg z_2-\arg z_1)$ preserves the
Haar measure of $\T^2$. The first row of $d_{-\theta}g$ is $e^{-i\theta}z$,
so $\lambda(d_\theta)$ shifts $t$ by $-\theta$ and fixes $y,u$; then
$\Pi_m$ keeps the modes with $k=-m$.
\end{proof}

\begin{lemma}[the kernel of $S_0$]\label{lem:kernel}
Let $D(x,y)=1-x^2-y^2$ and, for $D>0$, let $\Gamma(x,y)=(A_1,B_1)$ be given
by $B_1\in(0,\pi)$ and $A_1\in(-\pi,0)$ with
\[
\cos B_1=\frac{-xy}{\sqrt{(1-x^2)(1-y^2)}},\qquad
(\cos A_1,\sin A_1)=\frac{(1+x+y,\,-\sqrt D)}{\sqrt{2(1+x)(1+y)}} .
\]
For a continuous $f$ on $\SU(2)$ and an output point with height $\abs y<1$
and angles $(t,u)$,
\[
(S_0f)(y,t,u)=\sum_{\sigma=\pm1}\int_{\{x:\,D(x,y)>0\}}f\bigl(x,(t,u)+\sigma\Gamma(x,y)\bigr)\frac{dx}{2\pi\sqrt{D(x,y)}} .
\]
\end{lemma}

\begin{proof}
By definition $(S_0f)(z)=\frac1{2\pi}\int_0^{2\pi}f(c_\alpha^{-1}z)\,d\alpha$ with
$c_\alpha=d_\alpha u_0d_{-\alpha}$; $c_\alpha$ runs uniformly over the matrices
$\bigl(\begin{smallmatrix}2^{-1/2}&\beta\\-\bar\beta&2^{-1/2}\end{smallmatrix}\bigr)$,
$\abs\beta=2^{-1/2}$. The first row of $c_\alpha^{-1}g=c_\alpha^*g$ is
$w=2^{-1/2}(z+e^{i\phi}z^\perp)$ with $z^\perp=(-\bar z_2,\bar z_1)$ and
$e^{i\phi}=-\sqrt2\beta$ uniform on the circle. These are the $w$ with
$\ip zw=2^{-1/2}$. The height of $w$ is
$x=2\abs{w_1}^2-1=-2\operatorname{Re}(e^{-i\phi}z_1z_2)
=-\sqrt{1-y^2}\cos(\phi-\arg(z_1z_2))$. Each value of $x$ with $D(x,y)>0$ is
taken at exactly two values of $\phi$, and at both of them
$\abs{dx/d\phi}=\sqrt{D(x,y)}$. So each of the two points carries the
density $dx/(2\pi\sqrt{D(x,y)})$. Write the angles of $w$ as $(t+A,u+B)$. With
$a_\pm=\sqrt{(1\pm x)(1\pm y)}/2$, the incidence $\ip zw=2^{-1/2}$ reads
$e^{-iA}(a_++a_-e^{-iB})=2^{-1/2}$. Taking moduli, and using
$a_+^2+a_-^2=(1+xy)/2$ and $a_+a_-=\sqrt{(1-x^2)(1-y^2)}/4$, gives the formula
for $\cos B$, so $B=\pm B_1$; then
$e^{iA}=\sqrt2(a_++a_-e^{-iB})$ gives $A=A_1$ for $B=B_1$, with the stated
cosine and sine (use
$a_-\cos B_1=-xy/(2\sqrt{(1+x)(1+y)})$ and
$a_-\sin B_1=\sqrt D/(2\sqrt{(1+x)(1+y)})$), and $A=-A_1$ for $B=-B_1$. The
two incident points of height $x$ are the points with $B=B_1$ and $B=-B_1$.
\end{proof}

\begin{lemma}[mixed derivative]\label{lem:mixed}
On $I^2$, $I=[-\frac12,\frac12]$, we have $D\ge\frac12$, $\Gamma$ is smooth
on a neighbourhood of $I^2$, and
\[
\partial_xB_1=\frac{y}{(1-x^2)\sqrt D},\qquad
\partial_xA_1=\frac{1+x-y}{2(1+x)\sqrt D},
\]
\[
\partial_x\partial_y\Gamma=D^{-3/2}\,(\kappa,1),\qquad \kappa(x,y)=\frac{x+y-1}2 .
\]
\end{lemma}

\begin{proof}
With $c=-xy(1-x^2)^{-1/2}(1-y^2)^{-1/2}$ we have
$\partial_xc=-y(1-x^2)^{-3/2}(1-y^2)^{-1/2}$ and
$\sin B_1=\sqrt{1-c^2}=\sqrt D/\sqrt{(1-x^2)(1-y^2)}$, so
$\partial_xB_1=-\partial_xc/\sin B_1=y/((1-x^2)\sqrt D)$; then
$\partial_y\partial_xB_1=(1-x^2)^{-1}(D^{-1/2}+y^2D^{-3/2})=D^{-3/2}$. For
$A_1=\arg(X+iY)$ with $X=1+x+y$, $Y=-\sqrt D$ we have
$X^2+Y^2=2(1+x)(1+y)$ and
$XY_x-YX_x=(x(1+x+y)+D)/\sqrt D=(1+y)(1+x-y)/\sqrt D$, which gives
$\partial_xA_1$; then
$\partial_y\partial_xA_1=\frac{-D+y(1+x-y)}{2(1+x)D^{3/2}}=\frac{(1+x)(x+y-1)}{2(1+x)D^{3/2}}$.
On $I^2$ we have $D\ge\frac12$, so $\abs{\cos B_1}<1$ and $Y=-\sqrt D<0$;
hence $B_1=\arccos c$ and $A_1=\arg(X+iY)\in(-\pi,0)$ are smooth on a
neighbourhood of $I^2$.
\end{proof}

We checked the formulas of Lemmas~\ref{lem:kernel} and~\ref{lem:mixed} also by
computer: exact symbolic differentiation, and a Monte Carlo test of the
branch formula on points generated from the definition of $S_0$ (largest
error $3\cdot10^{-15}$ on $20000$ samples); see Section~\ref{sec:record}.

\begin{lemma}[localization]\label{lem:local}
Let $b\in C_c^\infty((-\frac12,\frac12))$ with $b\ge0$ and $b(0)>0$, and let
$M_b$ be multiplication by $b(y)$, $y$ the height. There is $c_b>0$ such that
for every Banach space $E$ and every $R$,
\[
\norm{P_RS_0}_{L^2(\SU(2);E)}\le c_b^{-1}\norm{M_bS_0M_bP_R}_{L^2(\SU(2);E)} .
\]
\end{lemma}

\begin{proof}
Let $\rho(h)f(z)=f(zh)$ be the right regular representation. It is
isometric and commutes with every $\lambda(g)$, hence with $S_0$ and $P_R$,
and $\rho(h)^{-1}M_b\rho(h)$ is multiplication by $b(y(zh^{-1}))$. Hence
$V=\int\rho(h)^{-1}M_bS_0M_b\rho(h)\,dh$ is the operator with the incidence
measure of $S_0$ weighted by
$c(z,w)=\int b(y(zh))\,b(y(wh))\,dh$, where $y(\cdot)$ is the height. The first
entry of the row vector $zh$ is $z\cdot\zeta=z_1\zeta_1+z_2\zeta_2$, where
$\zeta$ is the first column of $h$, uniform on $S^3$. Two incident pairs
$(z,w)$ and $(z',w')$ have the same Hermitian Gram matrix, so $z'=zU$, $w'=wU$
for a unitary $U$; since $U\zeta$ is again uniform, $c(z',w')=c(z,w)=:c_b$. For
$z=(1,0)$, $w=2^{-1/2}(1,1)$ and $\zeta=2^{-1/2}(1,i)$ both heights vanish, so
$c_b>0$. Thus $V=c_bS_0$ and
$c_b\norm{P_RS_0f}=\norm{VP_Rf}\le\int\norm{M_bS_0M_bP_R\,\rho(h)f}\,dh$.
\end{proof}

\section{Proof of Theorem~\ref{thm:A}}\label{sec:proofA}

\subsection{Reduction}
Fix $\psi$ with $\supp\psi\subseteq\{a_\psi\le\abs\sigma\le b_\psi\}$,
$0<a_\psi<b_\psi$, and $b$ as in Lemma~\ref{lem:local}. Put
$I=[-\frac12,\frac12]$, $X=L^2(\T^2;E)$, and
$a(x,y)=b(x)b(y)/(2\pi\sqrt{D(x,y)})$, a smooth function on $I^2$. For
$\sigma=\pm1$ define on $L^2(I;X)$
\[
(\mathcal T_\sigma F)(y)=\int_Ia(x,y)\,\tau_{\sigma\Gamma(x,y)}F(x)\,dx .
\]
By Lemma~\ref{lem:kernel} (which extends from continuous functions to
$L^2$ by density, both sides being bounded operators on the functions
supported in heights $x\in I$), for $f\in L^2(\SU(2);E)$ and $F=(P_Rf)|_I$
(viewed as a function of the height with values in $X$),
$M_bS_0M_bP_Rf=(\mathcal T_++\mathcal T_-)F$ on $I$ and $0$ elsewhere. By
Lemma~\ref{lem:coord} the Haar measure is $\frac{dy}2$ times the Haar measure
of $\T^2$, so
\[
\norm{M_bS_0M_bP_Rf}_{L^2(\SU(2);E)}=2^{-1/2}\norm{(\mathcal T_++\mathcal T_-)F}_{L^2(I;X)},
\qquad
\norm F_{L^2(I;X)}\le2^{1/2}\norm{P_Rf}\le C_\psi\norm f ,
\]
where the last step is the uniform bound for $P_R$ of Section~\ref{sec:intro}.
By Lemma~\ref{lem:local} and the density of functions with finitely many
angular frequencies (Fej\'er means in $(t,u)$), it suffices to prove
\begin{equation}\label{eq:goal}
\norm{\mathcal T_\sigma F}_{L^2(I;X)}\le CR^{-\eta}\norm F_{L^2(I;X)}
\end{equation}
for $F$ with values in trigonometric polynomials with frequencies in a finite
set of $(k,n)$ with $a_\psi R\le\abs k\le b_\psi R$ (Lemma~\ref{lem:coord}).

Let $\chi\in C_c^\infty(\R)$ be even, $\chi=1$ on $[-1,1]$,
$\supp\chi\subseteq[-2,2]$, and $d(s)=\chi(s/2)-\chi(s)$, so
$\supp d\subseteq\{1\le\abs s\le4\}$ and
$\chi(s)+\sum_{h\ge0}d(s/2^h)=1$. Put $D_\psi=4(1+b_\psi)$. With the
multipliers in the variable $n$ (Lemma~\ref{lem:mult}(i) with $v=(0,1)$),
\[
F=F_{\rm low}+\sum_{j\ge0}F_j,\qquad F_{\rm low}=\chi\bigl(D_{(0,1)}/(D_\psi R)\bigr)F,\quad
F_j=d\bigl(D_{(0,1)}/(2^jD_\psi R)\bigr)F,
\]
a finite sum, with $\norm{F_{\rm low}},\norm{F_j}\le C\norm F$. The
frequencies of $F_{\rm low}$ have $\abs n\le2D_\psi R$; those of $F_j$ have
$K\le\abs n\le4K$ with $K=2^jD_\psi R$, and $\abs k\le b_\psi R\le K/4$.
Hence \eqref{eq:goal} follows, by summing a geometric series, from the
following proposition, with $\eta=\frac18\min\{1,\varepsilon\}$.

\begin{proposition}\label{prop:pieces}
Let $\sigma=\pm1$ and let $G\in L^2(I;X)$ take values in trigonometric
polynomials with frequencies in a finite set $S$.
\begin{enumerate}
\item[(a)] If $K\ge1$ and $\abs k\le K/4$, $K\le\abs n\le4K$ for all
$(k,n)\in S$, then $\norm{\mathcal T_\sigma G}\le CK^{-\eta}\norm G$.
\item[(b)] If $R\ge1$ and $a_\psi R\le\abs k\le b_\psi R$,
$\abs n\le2D_\psi R$ for all $(k,n)\in S$, then
$\norm{\mathcal T_\sigma G}\le CR^{-\eta}\norm G$.
\end{enumerate}
\end{proposition}

\subsection{Rectangles}
Fix $K\ge1$ (in case (b), $K=R$). Let $J=\lceil K^{3/8}\rceil$,
$\ell=1/J$ and $B=K^{7/8}$. Split $I$ into the intervals
$I_i=[x_i,x_i+\ell)$, $x_i=-\frac12+(i-1)\ell$, $1\le i\le J$ (the last one
closed); we use the same intervals $I_j=[y_j,y_j+\ell)$ for the output.
Put $\kappa_{ij}=\kappa(x_i,y_j)$ and
$\gamma_{ij}=\sigma D(x_i,y_j)^{-3/2}$, so that $1\le\abs{\gamma_{ij}}\le2^{3/2}$,
and $\abs\kappa\le1$ on $I^2$. Since $J\le2K^{3/8}$,
\begin{equation}\label{eq:scales}
\ell^2B\ge\tfrac14K^{1/8},\qquad K\ell^3\le K^{-1/8},\qquad
\ell\le K^{-3/8},\qquad K\ell/B\le K^{-1/4},\qquad K/B=K^{1/8}.
\end{equation}

For each pair $(i,j)$ let $\mathcal Q_{ij}$ be a Fourier multiplier on $X$ with
$\norm{\mathcal Q_{ij}}\le C_0$, and define
\[
(\mathcal W G)(y)=\sum_i\int_{I_i}a(x,y)\,\tau_{\sigma\Gamma(x,y)}\mathcal Q_{ij}G(x)\,dx\qquad(y\in I_j).
\]
Let $a_{ij}=a(x_i,y_j)$ and
\[
\widetilde\Gamma_{ij}(x,y)=\Gamma(x,y_j)-\Gamma(x_i,y_j)+\Gamma(x_i,y)+\partial_x\partial_y\Gamma(x_i,y_j)(x-x_i)(y-y_j),
\]
and let $\widetilde{\mathcal W}$ be $\mathcal W$ with $a$ replaced by $a_{ij}$ and
$\Gamma$ by $\widetilde\Gamma_{ij}$ on $I_i\times I_j$.

\begin{lemma}[freezing]\label{lem:freeze}
If all frequencies in $S$ satisfy $\abs k+\abs n\le c_1K$, then
$\norm{\mathcal WG-\widetilde{\mathcal W}G}\le C\,C_0(\ell+K\ell^3)\norm G$, with
$C$ depending also on $c_1$.
\end{lemma}

\begin{proof}
On $I_i\times I_j$, $\abs{a-a_{ij}}\le C\ell$, and
$\Gamma-\widetilde\Gamma_{ij}$ is the integral of
$\partial_x\partial_y\Gamma-\partial_x\partial_y\Gamma(x_i,y_j)$ over the rectangle
between $(x_i,y_j)$ and $(x,y)$, so $\abs{\Gamma-\widetilde\Gamma_{ij}}\le C\ell^3$.
The multiplier $\mathcal Q_{ij}$ keeps the frequencies, so by
Lemma~\ref{lem:mult}(ii) the translation error is at most
$C K\ell^3C_0\norm{G(x)}$. For each $y$, the sum over $i$ is one integral
over $I$, so pointwise in $y$ the difference is at most
$CC_0(\ell+K\ell^3)\int_I\norm{G(x)}\,dx\le CC_0(\ell+K\ell^3)\norm G_{L^2(I;X)}$.
\end{proof}

\begin{lemma}[one frozen rectangle]\label{lem:rect}
Let $v_{ij}=\ell^2\gamma_{ij}(\kappa_{ij},1)$ and $0<a_0<b_0$. If $g\in
L^2(I_i;X)$ takes values in trigonometric polynomials with frequencies $l$
in a finite set, all satisfying $a_0H\le\abs{v_{ij}\cdot l}\le b_0H$, then
\[
\Bigl\|\int_{I_i}a_{ij}\tau_{\sigma\widetilde\Gamma_{ij}(x,\cdot)}g(x)\,dx\Bigr\|_{L^2(I_j;X)}\le C\ell(1+H)^{-\varepsilon}\norm g_{L^2(I_i;X)} .
\]
\end{lemma}

\begin{proof}
The translations commute. The term $\Gamma(x,y_j)-\Gamma(x_i,y_j)$ depends
only on $x$; it is an isometry applied to $g(x)$ that keeps its frequencies.
The term $\Gamma(x_i,y)$ depends only on $y$; it is an isometry of the
output. With $x=x_i+\ell u$, $y=y_j+\ell w$, the last term is
$U_{v_{ij}}(uw)$ by Lemma~\ref{lem:mixed}. The Jacobian $dx=\ell\,du$ gives
the factor $\ell$, and the rescalings of the $L^2$ norms of input and output
cancel. Apply Proposition~\ref{prop:dir}.
\end{proof}

If every block of a $J\times J$ block operator from
$\bigoplus_iL^2(I_i;X)$ to $\bigoplus_jL^2(I_j;X)$ has norm at most $b_*$,
then by Cauchy--Schwarz the norm of the whole operator is at most $Jb_*$. With
$b_*=C\ell(\dots)$ and $J\ell=1$ this removes the factor $\ell$.

\subsection{Proof of Proposition~\ref{prop:pieces}(a)}
Take $\mathcal Q_{ij}=\Id$. For $(k,n)\in S$ and every $\abs\kappa\le1$,
$\frac34K\le\abs{n+\kappa k}\le5K$, so
$\abs{v_{ij}\cdot(k,n)}=\ell^2\abs{\gamma_{ij}}\abs{n+\kappa_{ij}k}$ lies between
$\frac34H$ and $5\cdot2^{3/2}H$ with $H=\ell^2K$. By Lemma~\ref{lem:rect} and
the block bound, $\norm{\widetilde{\mathcal W}G}\le C(\ell^2K)^{-\varepsilon}\norm G$
for the functions $G$ of part~(a) (not for all of $L^2(I;X)$), and
Lemma~\ref{lem:freeze} (with $c_1=5$) adds $C(\ell+K\ell^3)\norm G$. By
\eqref{eq:scales}, $\ell^2K\ge\ell^2B\ge\frac14K^{1/8}$, so
$\norm{\mathcal T_\sigma G}\le C(K^{-\varepsilon/8}+K^{-3/8}+K^{-1/8})\norm G\le
CK^{-\eta}\norm G$.

\subsection{Proof of Proposition~\ref{prop:pieces}(b)}
Now $K=R$. Let $L_{ij}=D_{(\kappa_{ij},1)}$, the multiplier with symbol
$\kappa_{ij}k+n$, and $Q_{ij}=\chi(L_{ij}/B)$. Then
$\mathcal T_\sigma=\mathcal W^{\rm away}+\mathcal W^{\rm fold}$, where
$\mathcal W^{\rm away}$ uses $\mathcal Q_{ij}=\Id-Q_{ij}$ and
$\mathcal W^{\rm fold}$ uses $\mathcal Q_{ij}=Q_{ij}$; both have
$C_0\le1+\norm{h_\chi}_1$ by Lemma~\ref{lem:mult}(i). All frequencies have
$\abs k+\abs n\le(b_\psi+2D_\psi)R$.

\emph{Away from the fold.} Write
$\Id-Q_{ij}=\sum_{h\ge0}d(L_{ij}/(2^hB))$ (a finite sum on $S$); each term has
norm at most $\norm{h_d}_1$, and on its range
$2^hB\le\abs{\kappa_{ij}k+n}\le4\cdot2^hB$, so
$H_h\le\abs{v_{ij}\cdot l}\le4\cdot2^{3/2}H_h$ with $H_h=\ell^22^hB$. By
Lemma~\ref{lem:rect}, the frozen block $(i,j)$ has norm at most
$C\ell\sum_hH_h^{-\varepsilon}\le C\ell(\ell^2B)^{-\varepsilon}/(1-2^{-\varepsilon})$. With
the block bound, Lemma~\ref{lem:freeze} and \eqref{eq:scales},
\[
\norm{\mathcal W^{\rm away}G}\le C\bigl(R^{-\varepsilon/8}+R^{-3/8}+R^{-1/8}\bigr)\norm G .
\]

\emph{At the fold.} For $\kappa\in\R$ put
$Q_\kappa=\chi(D_{(\kappa,1)}/B)=\int h_\chi(s)\tau_{(s/B)(\kappa,1)}\,ds$. For
$x\in I_i$, $y\in I_j$ we have
$\abs{\kappa_{ij}-\kappa(x,y)}=\frac12\abs{(x-x_i)+(y-y_j)}\le\ell$, and the two
translations $\tau_{(s/B)(\kappa_{ij},1)}$ and $\tau_{(s/B)(\kappa(x,y),1)}$ differ
by a translation by $\bigl(s(\kappa_{ij}-\kappa(x,y))/B,0\bigr)$. By
Lemma~\ref{lem:mult}(ii) (all frequencies satisfy
$\abs k+\abs n\le(b_\psi+2D_\psi)R$),
\[
\norm{(Q_{ij}-Q_{\kappa(x,y)})G(x)}\le\frac{\ell}{B}\Bigl(\int\abs{s\,h_\chi(s)}\,ds\Bigr)\norm{\partial_tG(x)}\le C\frac{R\ell}{B}\norm{G(x)} .
\]
As in Lemma~\ref{lem:freeze}, replacing $Q_{ij}$ by $Q_{\kappa(x,y)}$ in
$\mathcal W^{\rm fold}$ therefore costs at most $CR\ell B^{-1}\norm G\le
CR^{-1/4}\norm G$. What remains is
\[
(\mathcal ZG)(y)=\int_Ia(x,y)\,\tau_{\sigma\Gamma(x,y)}\,Q_{\kappa(x,y)}G(x)\,dx .
\]
Each $\tau_{\sigma\Gamma(x,y)}$ is an isometry, so Minkowski's inequality in
$L^2(I;X)$ gives
\[
\norm{\mathcal ZG}\le\norm a_\infty\int_I\norm{Q_{\kappa(x,\cdot)}G(x)}_{L^2(I;X)}\,dx,
\]
and Lemma~\ref{lem:fold} below gives
$\norm{\mathcal ZG}\le C(R/B)^{-\varepsilon}\norm G=CR^{-\varepsilon/8}\norm G$.
Adding up, $\norm{\mathcal T_\sigma G}\le CR^{-\eta}\norm G$.

\begin{lemma}[the fold]\label{lem:fold}
For every $x\in I$ and every trigonometric polynomial $g\in X$ whose
frequencies satisfy $a_\psi R\le\abs k\le b_\psi R$,
\[
\Bigl(\int_I\norm{Q_{\kappa(x,y)}g}_X^2\,dy\Bigr)^{1/2}\le C\Bigl(1+\frac RB\Bigr)^{-\varepsilon}\norm g_X .
\]
\end{lemma}

\begin{proof}
Write $y=-\frac12+w$, $w\in[0,1]$. Then $\kappa(x,y)=\kappa_0+w/2$ with
$\kappa_0=\kappa(x,-\frac12)$, and
$\tau_{(s/B)(\kappa_0+w/2,1)}=\tau_{(sw/(2B),0)}\,\tau_{(s/B)(\kappa_0,1)}$.
Split $s=j+u$ with $j\in\Z$, $u\in[0,1)$. With $v_*=(1/(2B),0)$,
\[
Q_{\kappa(x,y)}g=\sum_{j\in\Z}\tau_{(jw/(2B),0)}\int_0^1U_{v_*}(uw)\,F_j(u)\,du,\qquad
F_j(u)=h_\chi(j+u)\,\tau_{((j+u)/B)(\kappa_0,1)}\,g .
\]
The translation $\tau_{(jw/(2B),0)}$ is an isometry for each $w$. The large
translation $\tau_{((j+u)/B)(\kappa_0,1)}$ depends only on the integration
variable $u$, so it sits inside $F_j(u)$, which has the frequencies of $g$ and
$\norm{F_j}_{L^2([0,1];X)}=\norm{h_\chi(j+\cdot)}_{L^2(0,1)}\norm g$. The
bilinear translation $U_{v_*}(uw)$ acts in the first angle only, and
$\abs{v_*\cdot(k,n)}=\abs k/(2B)\in[\frac{a_\psi}2H,\frac{b_\psi}2H]$ with
$H=R/B$. Proposition~\ref{prop:dir} bounds the $j$-th term by
$C(1+R/B)^{-\varepsilon}\norm{h_\chi(j+\cdot)}_{L^2(0,1)}\norm g$, and
$\sum_j\norm{h_\chi(j+\cdot)}_{L^2(0,1)}<\infty$ because $h_\chi$ is a
Schwartz function. So the series converges absolutely in $L^2(I;X)$, and the
triangle inequality gives the claim.
\end{proof}

This lemma is the step that handles the degeneracy. Estimating each
frequency $(k,n)$ separately would lose the whole gain near the fold
$n+\kappa k=0$. Written as an integral of translations, the cutoff to the fold
exposes the exact bilinear translation $uw/(2B)$ between the integration
variable of the cutoff and the output height, and its frequency size
$R/B=R^{1/8}$ gives decay on the very set where the original mixed derivative
vanishes.

This completes the proof of Proposition~\ref{prop:pieces}, and hence of
Theorem~\ref{thm:A}: the low piece costs $CR^{-\eta}$, and the pieces $F_j$
cost $C(2^jD_\psi R)^{-\eta}$, whose sum over $j$ is $CR^{-\eta}$. \qed

\section{The H\"older estimate}\label{sec:holder}

\begin{proof}[Proof of Corollary~\ref{cor:holder}]
Write $R_\alpha=\lambda(d_\alpha)$. Since $u_\theta=d_{\theta/2}u_0d_{\theta/2}$,
we have
\[
d_\alpha u_\theta d_{-\alpha}=d_{\theta/2}(d_\alpha u_0d_{-\alpha})d_{\theta/2},\qquad\text{so}\qquad
S_\theta=R_{\theta/2}S_0R_{\theta/2}=R_\theta S_0=S_0R_\theta,
\]
because $S_0$ commutes with every $R_\beta$. Hence
$\norm{S_\theta-S_{\theta'}}\le\norm{(R_\alpha-\Id)S_0}$ with
$\alpha=\theta-\theta'$, and we may assume $\abs\alpha\le\pi$.

Let $\phi_0\in C_c^\infty((-2,2))$ equal $1$ on $[-1,1]$ and
$\psi_1(\sigma)=\phi_0(\sigma/2)-\phi_0(\sigma)$, so that
$1=\phi_0(m)+\sum_{j\ge0}\psi_1(m/2^j)$ for every integer $m$. Let
$P_{2^j}=\sum_m\psi_1(m/2^j)\Pi_m$, and let $\widetilde P_j$ be defined in the
same way from a $\widetilde\psi\in C_c^\infty(\R\setminus\{0\})$ equal to $1$ on
$\supp\psi_1$. Then $(R_\alpha-\Id)P_{2^j}=(R_\alpha-\Id)\widetilde P_jP_{2^j}$.
If $\widetilde k_j$ is the kernel of $\widetilde P_j$, then
$R_\alpha\widetilde P_j=\int\widetilde k_j(\theta-\alpha)R_\theta\,d\theta$, so
$\norm{(R_\alpha-\Id)\widetilde P_j}\le\norm{\widetilde k_j(\cdot-\alpha)-\widetilde k_j}_{L^1(\T)}\le
C\min\{1,2^j\abs\alpha\}$. Theorem~\ref{thm:A} with $\psi=\psi_1$ gives
$\norm{P_{2^j}S_0}\le C2^{-j\eta}$. The low part is
$\sum_{\abs m\le1}\phi_0(m)\Pi_m$, and $\norm{(R_\alpha-\Id)\Pi_m}\le\abs{m\alpha}$
since $R_\alpha\Pi_m=e^{im\alpha}\Pi_m$. On functions with finitely many
frequencies $m$ the decomposition is a finite sum, so
\[
\norm{(R_\alpha-\Id)S_0}\le C\abs\alpha+C\sum_{j\ge0}\min\{1,2^j\abs\alpha\}\,2^{-j\eta}\le C'\abs\alpha^\eta ,
\]
splitting the sum at $2^j\abs\alpha=1$ and using $0<\eta<1$; the bound extends to
the whole space by density.
\end{proof}

\section{The latitude estimate}\label{sec:latitude}

In this section we prove Theorem~\ref{thm:C}. For $\delta_0=0$, with some
positive exponent, it is Yao's Theorem~5.4 \cite{Yao}; Yao proves it with his
parabolic partition
\cite[Lemma~4.4]{Yao} and his theorem on averages over curves with rotational
curvature \cite[Theorem~4.6]{Yao}. The proof below is different and short. It
uses only Proposition~\ref{prop:dir}, which is proved self-containedly in
Section~\ref{sec:yao} directly from Bourgain's theorem \cite{Bourgain}. The geometric point is that on $S^2$, in height and azimuth
coordinates, the latitude operator has no fold: the mixed derivative of the
azimuthal shift is positive (Lemma~\ref{lem:latkernel}), and the poles and
tangencies can be avoided by choosing a polar axis for each pair of small caps.

Throughout this section $X_1=L^2(\T;E)$ with the probability Haar measure,
$(\tau_ag)(\phi)=g(\phi+a)$ for $a\in\R$, and a \emph{trigonometric
polynomial} in $X_1$ is a finite sum $\sum_mc_me^{im\phi}$ with $c_m\in E$.
For $N\ge1$ let $X_{1,N}\subseteq X_1$ be the closed subspace of the
trigonometric polynomials with frequencies in $\{N\le\abs m\le4N\}$. On
$X_{1,N}$ the derivative $\partial_\phi$ is bounded, with norm at most $C_4N$,
by Lemma~\ref{lem:mult}(ii) applied to functions of the first angle only.

\begin{lemma}[one angle]\label{lem:oneangle}
Let $0<a_0<b_0$. There is $C$ depending only on $p,M,a_0,b_0$ such that for
every $E\in\cls$, $v\in\R$, $H>0$ and every $F\in L^2([0,1];X_1)$ with values
in trigonometric polynomials whose frequencies $m$ all satisfy
$a_0H\le\abs{vm}\le b_0H$,
\[
\Bigl\|\int_0^1\tau_{uwv}F(u)\,du\Bigr\|_{L^2([0,1]_w;X_1)}\le C(1+H)^{-\varepsilon}\norm F_{L^2([0,1];X_1)} .
\]
\end{lemma}

\begin{proof}
Identify $X_1$ isometrically with the closed subspace of $X=L^2(\T^2;E)$ of
the functions of the first angle only. Then $\tau_{uwv}$ is $U_{(v,0)}(uw)$,
the frequencies become $(m,0)$, and $(v,0)\cdot(m,0)=vm$. Apply
Proposition~\ref{prop:dir}.
\end{proof}

\subsection{Coordinates and the kernel}
For $\abs s<1$ put $r_s=\sqrt{1-s^2}$ and
\[
x(s,\phi)=(r_s\cos\phi,\,r_s\sin\phi,\,s).
\]
The coordinate vectors are orthogonal
with lengths $1/r_s$ and $r_s$, so the normalized area of $S^2$ is
$\frac12\,ds\,\frac{d\phi}{2\pi}$. For a function $f$ on $S^2$ supported in
$\{\abs{x_3}\le\rho\}$ with $\rho<1$ we therefore have
\[
\norm f_{L^2(S^2;E)}=2^{-1/2}\norm{f\circ x}_{L^2([-\rho,\rho];X_1)} .
\]

Fix $\abs s<1$, $\abs\delta<1$ and $x=x(s,\phi)$. The vectors
$e_1=(-s\cos\phi,-s\sin\phi,r_s)$ and $e_2=(-\sin\phi,\cos\phi,0)$ form an
orthonormal basis of $x^\perp$, and
$y(\theta)=\delta x+\sqrt{1-\delta^2}\,(e_1\cos\theta+e_2\sin\theta)$ is a
constant-speed parametrization of the circle $\{y:\ip xy=\delta\}$, so the
normalized arc length is $d\theta/2\pi$. The height of $y(\theta)$ is
$t=\delta s+\sqrt{1-\delta^2}\,r_s\cos\theta$, which runs between
$t_\pm=\delta s\pm\sqrt{1-\delta^2}\,r_s$. Put
\begin{equation}\label{eq:Q}
\begin{aligned}
Q&=1-\delta^2-s^2-t^2+2\delta st=(1-s^2)(1-t^2)-(\delta-st)^2\\
&=(1-\delta^2)(1-s^2)-(t-\delta s)^2=(t_+-t)(t-t_-).
\end{aligned}
\end{equation}
Then $(dt/d\theta)^2=(1-\delta^2)r_s^2\sin^2\theta=Q$. For $t_-<t<t_+$ the
azimuth $\phi_y$ of $y$ satisfies, by the scalar products of $y$ with $x$ and
$e_2$, $\cos(\phi_y-\phi)=(\delta-st)/(r_sr_t)$ and
$r_t\sin(\phi_y-\phi)=\sqrt{1-\delta^2}\sin\theta$; the two values of
$\theta$ with height $t$ have opposite signs of $\sin\theta$.

\begin{lemma}[the latitude kernel]\label{lem:latkernel}
For $Q>0$ let
$\Theta(s,t;\delta)=\arccos\bigl((\delta-st)/(r_sr_t)\bigr)\in(0,\pi)$ and
$k(s,t;\delta)=1/(2\pi\sqrt Q)$. For continuous $f$ on $S^2$,
with $\Theta=\Theta(s,t;\delta)$,
\[
(T_\delta f)(x(s,\phi))=\sum_{\sigma=\pm1}\int_{t_-}^{t_+}k(s,t;\delta)\,f\bigl(x(t,\phi+\sigma\Theta)\bigr)\,dt .
\]
Moreover
\[
\partial_t\Theta=\frac{s-\delta t}{(1-t^2)\sqrt Q},\qquad
\partial_\delta\Theta=-\frac1{\sqrt Q},\qquad
\partial_s\partial_t\Theta=\frac{1-\delta^2}{Q^{3/2}} .
\]
\end{lemma}

\begin{proof}
The kernel formula is the change of variables $\theta\mapsto t$ on
$(0,\pi)$ and on $(\pi,2\pi)$, where $\phi_y=\phi+\Theta$ and $\phi_y=\phi-\Theta$
respectively, with $\abs{dt/d\theta}=\sqrt Q$. With
$c=(\delta-st)/(r_sr_t)$ we have $1-c^2=Q/(r_s^2r_t^2)$ by \eqref{eq:Q},
$\partial_tc=(\delta t-s)/(r_sr_t^3)$ and $\partial_\delta c=1/(r_sr_t)$, which give
the first two derivatives. Since $\partial_sQ=-2(s-\delta t)$,
\[
\partial_s\partial_t\Theta=\frac{Q+(s-\delta t)^2}{(1-t^2)Q^{3/2}}=\frac{1-\delta^2}{Q^{3/2}}
\]
by the last but one form of $Q$ in \eqref{eq:Q} with $s$ and $t$ exchanged.
\end{proof}

\subsection{Caps}
Let $\rho=\frac18$ and $I=[-\rho,\rho]$. For $\abs\delta\le\frac34$ and
$s,t\in I$, \eqref{eq:Q} gives
\begin{equation}\label{eq:Qbound}
1\ge Q\ge(1-\delta^2)(1-s^2)-(\abs t+\abs\delta\abs s)^2\ge\tfrac7{16}\cdot\tfrac{63}{64}-\bigl(\tfrac7{32}\bigr)^2=\tfrac{49}{128}.
\end{equation}
Hence $t_-<t<t_+$ for all $s,t\in I$; the functions $\Theta$, $k$ are smooth
on a neighbourhood of the compact set $\{(s,t,\delta):s,t\in I,\ \abs\delta\le\frac34\}$,
so all their derivatives are bounded there; and
\begin{equation}\label{eq:thetast}
\tfrac7{16}\le\partial_s\partial_t\Theta\le(128/49)^{3/2}<8 .
\end{equation}
Choose finitely many points $c_1,\dots,c_L\in S^2$ such that the balls of
radius $\rho/2$ around them cover $S^2$, and put
$\chi_i(x)=(\rho-\abs{x-c_i})_+/\sum_l(\rho-\abs{x-c_l})_+$, a continuous
partition of unity with $\chi_i$ supported in $\{\abs{x-c_i}\le\rho\}$. For a
pair $(i,j)$ choose a unit vector $n_{ij}$ orthogonal to $c_i$ and $c_j$. On
the supports, $\abs{\ip x{n_{ij}}}=\abs{\ip{x-c_i}{n_{ij}}}\le\rho$ and
likewise for $c_j$. So in coordinates $x(s,\phi)$ with polar axis $n_{ij}$
(a rotation, which commutes with $T_\delta$), both $\chi_i$ and $\chi_j$ are
supported in heights in $I$, and by Lemma~\ref{lem:latkernel} and density of
continuous functions,
\begin{equation}\label{eq:capterm}
\chi_iT_\delta(\chi_jf)=\chi_i\sum_{\sigma=\pm1}\mathcal A^\sigma_{\delta,k}(\chi_jf)\qquad(\abs\delta\le\tfrac34),
\end{equation}
where for a bounded function $b$ on $I^2$ we write
\[
(\mathcal A^\sigma_{\delta,b}F)(s)=\int_Ib(s,t)\,\tau_{\sigma\Theta(s,t;\delta)}F(t)\,dt\qquad(F\in L^2(I;X_1),\ s\in I).
\]
By Minkowski's inequality,
$\norm{\mathcal A^\sigma_{\delta,b}}_{L^2(I;X_1)}\le\abs I\,\norm b_\infty$.

\subsection{One frequency band}

\begin{lemma}\label{lem:band}
Let $\sigma=\pm1$, $\abs\delta\le\frac34$, $b\in C^1(I^2)$ and
$\mathsf B=\norm b_\infty+\norm{\partial_tb}_\infty$. There is $C$, depending
only on $p,M$, such that for $N\ge1$ and every $F\in L^2(I;X_{1,N})$,
\[
\norm{\mathcal A^\sigma_{\delta,b}F}_{L^2(I;X_1)}\le C\,\mathsf B\,N^{-\varepsilon/2}\norm F_{L^2(I;X_1)} .
\]
\end{lemma}

\begin{proof}
Write $\Phi=\sigma\Theta(\cdot,\cdot;\delta)$ and $I=[s_-,s_+]$. Split $I$ into
$\lceil\sqrt N\rceil$ intervals of length $r=\abs I/\lceil\sqrt N\rceil$, so
that $Nr^2\le\abs I^2$, $r\le\abs I$ and $Nr\ge\abs I\sqrt N/2$. Fix one of
them, $J=[c,c+r]$, and put $q(s)=\partial_t\Phi(s,c)$. By \eqref{eq:thetast},
$q'=\sigma\,\partial_s\partial_t\Theta$ has the sign $\sigma$ and
$\frac7{16}\le\abs{q'}\le8$. Hence $L=q(s_+)-q(s_-)$ satisfies
$\frac7{16}\abs I\le\abs L\le8\abs I$, and $w(s)=(q(s)-q(s_-))/L$ is an
increasing $C^1$ bijection of $I$ onto $[0,1]$ with
$0<ds/dw=\abs L/\abs{q'(s)}\le\frac{32}7$.

\emph{The linearized operator.} For $c\le z\le c+r$ let
$G_z(s)=\int_c^z\tau_{(t-c)q(s)}F(t)\,dt$. With $t=c+ru$ and
$(t-c)q(s)=ruq(s_-)+rLuw(s)$,
\[
G_z(s)=r\int_0^1\tau_{rLuw(s)}F_z(u)\,du,\qquad
F_z(u)=\mathbf 1_{\{c+ru\le z\}}\tau_{ruq(s_-)}F(c+ru),
\]
and $F_z$ takes values in $X_{1,N}$, with
$\norm{F_z}_{L^2([0,1];X_1)}\le r^{-1/2}\norm F_{L^2(J;X_1)}$. Lemma~\ref{lem:oneangle}
with $v=rL$, $H=Nr\abs L$, $a_0=1$, $b_0=4$, and the change of variables
$s\mapsto w$, give, for every $z$,
\begin{equation}\label{eq:Gz}
\norm{G_z}_{L^2(I;X_1)}\le\bigl(\tfrac{32}7\bigr)^{1/2}rC\,(Nr\abs L)^{-\varepsilon}r^{-1/2}\norm F_{L^2(J;X_1)}\le C\,r^{1/2}(Nr)^{-\varepsilon}\norm F_{L^2(J;X_1)} .
\end{equation}

\emph{The remainder.} Let
$\mathcal R(s,t)=\Phi(s,t)-\Phi(s,c)-(t-c)q(s)$. Then
$\abs{\partial_t\mathcal R(s,t)}=\abs{\partial_t\Phi(s,t)-\partial_t\Phi(s,c)}\le C\abs{t-c}\le Cr$
on $J$, because $\partial_t^2\Theta$ is bounded. For $s\in I$ and $t\in J$ let
$V_s(t)=b(s,t)\tau_{\mathcal R(s,t)}$, an operator on $X_{1,N}$. On
$X_{1,N}$ the map $t\mapsto V_s(t)$ is $C^1$ in the operator norm, with
$V_s'(t)=\partial_tb\,\tau_{\mathcal R}+b\,\partial_t\mathcal R\,\tau_{\mathcal R}\partial_\phi$, so
\begin{equation}\label{eq:Vbounds}
\norm{V_s(t)}\le\mathsf B,\qquad\norm{V_s'(t)}\le C\mathsf B(1+Nr)\qquad\text{on }X_{1,N}.
\end{equation}
Since $\tau_{\Phi(s,t)}=\tau_{\Phi(s,c)}\tau_{(t-c)q(s)}\tau_{\mathcal R(s,t)}$ and
$V_s(t)=V_s(c+r)-\int_t^{c+r}V_s'(z)\,dz$, Fubini's theorem gives
\[
\mathcal A^\sigma_{\delta,b}(\mathbf 1_JF)(s)=\tau_{\Phi(s,c)}\Bigl[V_s(c+r)G_{c+r}(s)-\int_c^{c+r}V_s'(z)G_z(s)\,dz\Bigr].
\]
Here all vectors lie in $X_{1,N}$, on which the operators are bounded.
If $F(t)=\sum_mc_m(t)e^{im\phi}$ (with $N\le\abs m\le4N$), then the map
$(s,z)\mapsto G_z(s)$ is continuous, so the integrals are well defined. By
\eqref{eq:Gz}, \eqref{eq:Vbounds} and Minkowski's inequality,
\[
\begin{aligned}
\norm{\mathcal A^\sigma_{\delta,b}(\mathbf 1_JF)}_{L^2(I;X_1)}&\le C\mathsf B\,(1+r+Nr^2)\,r^{1/2}(Nr)^{-\varepsilon}\norm F_{L^2(J;X_1)}\\
&\le C\mathsf B\,N^{-\varepsilon/2}r^{1/2}\norm F_{L^2(J;X_1)} .
\end{aligned}
\]
Finally $\sum_Jr^{1/2}\norm F_{L^2(J;X_1)}\le\abs I^{1/2}\norm F_{L^2(I;X_1)}$ by
the Cauchy--Schwarz inequality.
\end{proof}

The step that costs half of the exponent is the choice $r\approx N^{-1/2}$:
the variation of the remainder costs $Nr^2$, and keeping it bounded leaves the
frequency size $Nr\approx\sqrt N$ in \eqref{eq:Gz}.

\subsection{Proof of Theorem~\ref{thm:C}}
Put $\beta=\varepsilon/2$; recall $0<\varepsilon<\frac12$ (Corollary~\ref{cor:digit}).
Let $\abs\delta,\abs{\delta_0}\le\frac34$ and $h=\abs{\delta-\delta_0}\le1$.
On $I^2$, uniformly in $\abs\delta\le\frac34$, the functions
\[
k=\frac1{2\pi\sqrt Q},\qquad\partial_\delta k=\frac{\delta-st}{2\pi Q^{3/2}},\qquad
\sigma k\,\partial_\delta\Theta=-\frac{\sigma}{2\pi Q}
\]
are smooth with bounded $\mathsf B$, by \eqref{eq:Qbound}. For $F$ with values in
trigonometric polynomials with frequencies in a finite set, differentiation
under the integral gives
\[
\partial_\delta\mathcal A^\sigma_{\delta,k}F=\mathcal A^\sigma_{\delta,\partial_\delta k}F+\mathcal A^\sigma_{\delta,\sigma k\partial_\delta\Theta}\,\partial_\phi F .
\]
If $F$ takes values in $X_{1,N}$, Lemma~\ref{lem:band} and
$\norm{\partial_\phi}\le C_4N$ on $X_{1,N}$ give
$\norm{\partial_\delta\mathcal A^\sigma_{\delta,k}F}\le CN^{1-\beta}\norm F$; integrating
in $\delta$, and using Lemma~\ref{lem:band} at $\delta$ and at $\delta_0$, we get
\begin{equation}\label{eq:bandiff}
\norm{(\mathcal A^\sigma_{\delta,k}-\mathcal A^\sigma_{\delta_0,k})F}\le CN^{-\beta}\min\{1,hN\}\norm F .
\end{equation}
If $F$ takes values in the trigonometric polynomials with frequencies
$\abs m\le1$, the bound $\abs I\norm b_\infty$ for each term of the derivative
gives $\norm{(\mathcal A^\sigma_{\delta,k}-\mathcal A^\sigma_{\delta_0,k})F}\le Ch\norm F$.

Let $\eta_0\in C_c^\infty((-2,2))$ equal $1$ on $[-1,1]$ and
$P_K=\eta_0(D_\phi/K)$ on $X_1$ (the multiplier
$e^{im\phi}\mapsto\eta_0(m/K)e^{im\phi}$), so that $\norm{P_K}\le\norm{h_{\eta_0}}_1$
by Lemma~\ref{lem:mult}(i). The range of $P_1$ has frequencies $\abs m\le1$,
and that of $P_{2^{j+1}}-P_{2^j}$ has frequencies $2^j<\abs m<4\cdot2^j$, so lies
in $X_{1,2^j}$. These multipliers commute with every
$\mathcal A^\sigma_{\delta,b}$, since translations in $\phi$ do. For $F$ with
values in trigonometric polynomials with frequencies in a finite set,
$F=P_1F+\sum_{0\le j<j_0}(P_{2^{j+1}}-P_{2^j})F$ for $j_0$ large, and therefore
\[
\norm{(\mathcal A^\sigma_{\delta,k}-\mathcal A^\sigma_{\delta_0,k})F}\le C\Bigl(h+\sum_{j\ge0}2^{-j\beta}\min\{1,h2^j\}\Bigr)\norm F\le C'h^\beta\norm F ,
\]
splitting the sum at $2^j\approx1/h$ and using $0<\beta<1$, $0<h\le1$. Such $F$
are dense in $L^2(I;X_1)$ (Fej\'er means in $\phi$), and the operators are
bounded, so the bound holds on $L^2(I;X_1)$.

By \eqref{eq:capterm}, applied in the coordinates of each pair $(i,j)$, and
since the factors $2^{\pm1/2}$ between the norms of $L^2(S^2;E)$ and
$L^2(I;X_1)$ cancel,
\[
\norm{T_\delta-T_{\delta_0}}_{L^2(S^2;E)}\le\sum_{i,j}\ \sum_{\sigma=\pm1}\norm{\mathcal A^\sigma_{\delta,k}-\mathcal A^\sigma_{\delta_0,k}}_{L^2(I;X_1)}\le C\,h^\beta ,
\]
for $\abs\delta,\abs{\delta_0}\le\frac34$ and $h\le1$; the number of pairs depends
only on $\rho$. With $\delta_0=0$ this is Theorem~\ref{thm:C} for
$\abs\delta\le\frac34$; for $\abs\delta>\frac34$ use
$\norm{T_\delta-T_0}\le2\le2(4/3)^\beta\abs\delta^\beta$. For the other base
points, if $\abs{\delta_0}\le\frac12$ and $\abs{\delta-\delta_0}\le\frac14$ then
$\abs\delta\le\frac34$ and the bound above applies; if
$\abs{\delta-\delta_0}>\frac14$ then $\norm{T_\delta-T_{\delta_0}}\le2\le2\cdot4^\beta\abs{\delta-\delta_0}^\beta$.
So Theorem~\ref{thm:C} holds with the constant $\max\{C,2\cdot4^\beta\}$. \qed

\begin{remark}[no decay for $\ell^1$; the exponent]\label{rem:latl1}
For $E=\ell^1$ and $\delta\ne0$ the norm of $T_\delta-T_0$ is $2$: take a
continuous partition of unity $(\psi_j)$ of $S^2$ with supports of diameter
less than $\abs\delta$ and $f=\sum_j\psi_je_j$; if $\ip xy=\delta$ and
$\ip x{y'}=0$ then $\abs{y-y'}\ge\abs\delta$, so $(T_\delta f)(x)$ and
$(T_0f)(x)$ have disjoint supports, nonnegative entries and entry sums one. In
the proof, the type of $E$ enters only through Lemma~\ref{lem:oneangle}. For
$E=\C$, where Proposition~\ref{prop:dir} holds with the exponent $\frac12$ (by
Plancherel), the proof gives the exponent $\frac14$; with the constants of
Theorem~\ref{thm:A} it gives $\varepsilon/2<\frac14$. The sharp exponent is
$\frac12$ (Legendre polynomials).
\end{remark}

\section{Groups and lattices}\label{sec:groups}

\subsection{De la Salle's criterion}

\begin{definition}[{de la Salle \cite[Definition~1.2 and before Theorem~1.4]{dlS19}}]\label{def:star}
A \emph{length function} on a locally compact group $G$ is a function
$\ell:G\to[0,\infty)$ that is bounded on compact sets, symmetric and
subadditive. A \emph{two-step representation} is
$(X_0,X_1,X_2,\pi_0,\pi_1)$ with Banach spaces $X_i$ and strongly continuous
maps $\pi_i:G\to B(X_i,X_{i+1})$ such that
$\pi_1(gg')\pi_0(g'')=\pi_1(g)\pi_0(g'g'')$; then
$\pi(gg')=\pi_1(g)\pi_0(g')$ is well defined. For a class $\mathcal E$ of
Banach spaces, $(G,\ell)$ has property $(*_{\mathcal E})$ if there are
$s,t,C>0$ and probability measures $m_n$ supported in $\{\ell\le n\}$ such
that for every two-step representation with $X_1\in\mathcal E$ and
$\norm{\pi_i(g)}\le L e^{s\ell(g)}$ ($i=0,1$, $g\in G$) there is
$P\in B(X_0,X_2)$ with $\norm{\pi(m_n)-P}\le CL^2e^{-tn}$ and
$\lim_n\norm{\pi(\delta_gm_n\delta_{g'})-\pi(m_n)}=0$ for all $g,g'\in G$.
$G$ has $(*_{\mathcal E})$ if $(G,\ell)$ has it for every length function
$\ell$. (We follow the conventions of \cite{dlS19}: the measures are Borel
probability measures, and $n$ runs over the integers for which
$\{\ell\le n\}$ is not empty.)
\end{definition}

Property $(*_{\mathcal E})$ implies strong Banach property $(T)$ with
respect to $\mathcal E$ in the sense of \cite[Definition~1.1]{dlS16},
\cite[Definition~1.1]{Yao} (take $X_0=X_1=X_2$ and $\pi_0=\pi_1$ a
representation) \cite[Theorems~1.5 and~5.11]{dlS19}.

For $n\ge2$ and $\delta\in[-1,1]$ let $T^{(n)}_\delta$ average a function on
the sphere $S^n\subset\R^{n+1}$ over $\{y:\ip xy=\delta\}$; write
$T_\delta=T^{(2)}_\delta$.

\begin{theorem}[{de la Salle \cite[Theorem~1.5]{dlS19}}]\label{thm:dlS}
Let $G$ be a connected simple Lie group with Lie algebra $\mathfrak g$, let
$\Gamma\subset G$ be a lattice, and let $\mathcal E$ be a class of Banach
spaces. Then $G$ and $\Gamma$ have $(*_{\mathcal E})$ if one of the following
holds.
\begin{enumerate}
\item $\mathfrak g$ contains a subalgebra isomorphic to $\mathfrak{sp}_4$, and
there are $\alpha\in(0,1]$ and $C>0$ such that for every $X\in\mathcal E$:
$\norm{S_\theta-S_{\pi/4}}_{B(L^2(\SU(2);X))}\le C\abs{\theta-\frac\pi4}^{\alpha/4}$ for
$\theta\in[0,2\pi]$ \textup{(1.3)}, and
$\norm{T_\delta-T_0}_{B(L^2(S^2;X))}\le C\abs\delta^{\alpha/2}$ for $\delta\in[-1,1]$
\textup{(1.4)}.
\item $\mathfrak g$ contains a subalgebra isomorphic to $\mathfrak{sl}_{3n-3}$,
$n\ge2$, and there are $\alpha\in(0,1]$ and $C>0$ such that for every
$X\in\mathcal E$:
$\norm{T^{(n)}_\delta-T^{(n)}_0}_{B(L^2(S^n;X))}\le C\abs\delta^{\alpha/2}$ for
$\delta\in[-1,1]$ \textup{(1.5)}.
\end{enumerate}
\end{theorem}

\cite[Theorem~5.11]{dlS19} is the version for finite products of higher
rank groups. Three features of the proof matter here. (i) For lattices, the
class must be stable under $X\mapsto L^2(\Omega,\mu;X)$
\cite[Remark~5.5 and before Theorem~5.11]{dlS19}. (ii) In the proof of
\cite[Theorem~5.4]{dlS19}, right invariance is obtained ``by symmetry'' from
the dual maps $\pi(g^{-1})^*$, whose middle space is $X_1^*$. We therefore
apply the theorem to a class that is stable under both operations. (iii) The
same step gives right invariance for the reflected measures; it gives the
statement of \cite{dlS19} when the measures are symmetric.
Remark~\ref{rem:sym} shows that this is no restriction.

\begin{definition}\label{def:D}
For $C\ge1$, $\eta\in(0,1)$ and $\alpha_1\in(0,\frac12]$ let
$\Dcl=\Dcl(C,\eta,\alpha_1)$ be the class of complex Banach spaces $X$ such
that, on $L^2(\SU(2);X)$ and $L^2(S^2;X)$ respectively,
\[
\norm{S_\theta-S_{\theta'}}\le C\,d_\T(\theta,\theta')^\eta\quad(\theta,\theta'\in\T),
\qquad
\norm{T_\delta-T_0}\le C\abs\delta^{\alpha_1}\quad(\delta\in[-1,1]).
\]
\end{definition}

\begin{lemma}\label{lem:D}
(i) For $1<p\le2$ and $1\le M<\infty$ there are $C,\eta,\alpha_1$ with
$\cls\subseteq\Dcl(C,\eta,\alpha_1)$.
(ii) Each class $\Dcl(C,\eta,\alpha_1)$ is stable under closed subspaces,
under $X\mapsto L^2(\Omega,\mu;X)$ for every measure space, and under
$X\mapsto X^*$.
(iii) Each class $\Dcl(C,\eta,\alpha_1)$ has uniformly nontrivial type: there
are $p_0\in(1,2]$ and $M_0<\infty$ with $\Dcl(C,\eta,\alpha_1)\subseteq\mathcal C_{p_0,M_0}$.
\end{lemma}

\begin{proof}
(i) The first bound is Corollary~\ref{cor:holder}. The second is
Theorem~\ref{thm:C} with $\delta_0=0$ and $\alpha_1=\varepsilon/2<\frac14$.
(Yao first proved a bound of this form, with his own exponent,
\cite[Theorem~5.4]{Yao}; his $T_\delta$ is the same latitude average.)

(ii) Subspaces: $L^2(K;Y)$ is an invariant closed subspace of $L^2(K;X)$ for
$Y\subseteq X$. Bochner $L^2$: the spaces $L^2(K;L^2(\Omega;X))$ and
$L^2(\Omega;L^2(K;X))$ are identified isometrically by Fubini (check the norms
on finite sums of functions $a(k)b(\omega)x$, which are dense in both), and
under this identification the operators act fiberwise, with the same norm
bounds. Duals: let $K$ be a compact
group with probability Haar measure and $\mu$ a probability measure on $K$.
For $f\in L^2(K;X)$ and $g\in L^2(K;X^*)$, Fubini and the invariance of Haar
measure give
$\int\ip{f(x)}{(\lambda(\mu)g)(x)}\,dx=\int\ip{(\lambda(\check\mu)f)(x)}{g(x)}\,dx$, where
$\check\mu$ is the image of $\mu$ under inversion. Since $L^2(K;X^*)$ embeds
isometrically into $L^2(K;X)^*$ (check on simple functions, using almost
norming vectors on each level set; no Radon--Nikodym property is needed), we
get
$\norm{(\lambda(\mu)-\lambda(\nu))\otimes\Id_{X^*}}\le\norm{(\lambda(\check\mu)-\lambda(\check\nu))\otimes\Id_X}$.
For the circle measure $\mu_\theta$ of $S_\theta$,
$u_\theta^{-1}=d_{\pi/2}u_{-\theta}d_{-\pi/2}$, so $\check\mu_\theta=\mu_{-\theta}$,
and the bound for all pairs $\theta,\theta'$ passes to $X^*$. The same argument
applies to $T_\delta$ on $S^2$: it is its own transpose, because the
rotation-invariant probability measure on $\{(x,y):\ip xy=\delta\}$ is
symmetric under $(x,y)\mapsto(y,x)$.

(iii) The class $\Dcl=\Dcl(C,\eta,\alpha_1)$ is stable under countable
$\ell^2$-direct sums, because
\[
L^2\bigl(K;\bigl(\textstyle\bigoplus_kX_k\bigr)_{\ell^2}\bigr)=\bigl(\textstyle\bigoplus_kL^2(K;X_k)\bigr)_{\ell^2}
\]
and the operators act coordinatewise. Suppose that (iii) fails. Then for every
$k\ge1$ there is $X_k\in\Dcl$ with $T_{1+1/k}(X_k)>k$. Put
$Y=(\bigoplus_kX_k)_{\ell^2}\in\Dcl$. If $Y$ had type $p>1$, then
$T_{1+1/k}(X_k)\le T_{1+1/k}(Y)\le T_p(Y)$ whenever $1+1/k\le p$, which is false
for large $k$. So $Y$ has no nontrivial type, and by the theorem of Pisier \cite{Pisier73}
and Maurey--Pisier \cite{MP} the spaces $\ell^1_n$ are uniformly finitely
representable in $Y$: for all $n$ and $\epsilon>0$ there is a linear map $u$
from $\ell^1_n$ into $Y$ with $\norm x\le\norm{ux}\le(1+\epsilon)\norm x$. Hence, for
$0<\theta\le\pi$,
\[
\norm{(S_\theta-S_0)\otimes\Id_{\ell^1_n}}\le(1+\epsilon)\norm{(S_\theta-S_0)\otimes\Id_Y}\le(1+\epsilon)C\theta^\eta .
\]
On the other hand
$\sup_n\norm{(S_\theta-S_0)\otimes\Id_{\ell^1_n}}=2$. Indeed $S_\theta-S_0$ is
convolution by $\mu=\mu_\theta-\mu_0$, and $\mu_\theta$, $\mu_0$ are probability
measures carried by disjoint circles, so $\mu$ has total variation $2$. For a
finite Borel partition $\mathcal P$ of $K=\SU(2)$ let
$f_{\mathcal P}(x)=(1_A(x))_{A\in\mathcal P}$, a unit vector of
$L^2(K;\ell^1_{\abs{\mathcal P}})$. Then
\[
\norm{(\lambda(\mu)f_{\mathcal P})(x)}_{\ell^1}=\sum_{A\in\mathcal P}\abs{\mu(xA^{-1})},
\]
and for partitions of mesh tending to $0$ this tends to the total variation of
$\mu$ for every $x$ (test against continuous functions of norm at most one,
which are uniformly close to functions constant on the cells); dominated
convergence gives the claim. For small $\theta$ this contradicts the display.
\end{proof}

\begin{lemma}[quotients]\label{lem:quot}
Let $q:\widetilde G\to G$ be a continuous surjective homomorphism of locally
compact groups, $\ell$ a length function on $G$, and $\mathcal E$ a class of
Banach spaces. If $(\widetilde G,\ell\circ q)$ has $(*_{\mathcal E})$, then
$(G,\ell)$ has $(*_{\mathcal E})$, with the image measures $q_*m_n$.
\end{lemma}

\begin{proof}
$\ell\circ q$ is a length function. A two-step representation of $G$
composed with $q$ is one of $\widetilde G$ with the same bounds,
$\pi(q_*m_n)=(\pi\circ q)(m_n)$, $q_*m_n$ is carried by $\{\ell\le n\}$ (and if
$m_n$ has compact support, then the support of $q_*m_n$ is the compact set
$q(\supp m_n)\subseteq\{\ell\le n\}$), and
$\delta_gq_*m_n\delta_{g'}=q_*(\delta_{\tilde g}m_n\delta_{\tilde g'})$ for lifts
$\tilde g,\tilde g'$.
\end{proof}

\begin{remark}[the center of $\widetilde{\Sp}_4(\R)$]\label{rem:center}
The center of the universal cover $\widetilde{\Sp}_4(\R)$ is
$\Z\times\Z/2$, not a cyclic group. Indeed the maximal compact subgroup of
$\Sp_4(\R)$ is $U(2)$, whose universal cover $\SU(2)\times\R$ maps onto it by
$(A,t)\mapsto e^{it}A$; the kernel is $\{((-1)^kI,k\pi):k\in\Z\}\cong\Z$, and
the preimage of the center $\{\pm I\}$ of $\Sp_4(\R)$ is
$\{(\pm I,k\pi):k\in\Z\}\cong\Z\times\Z/2$, which is the center of
$\widetilde{\Sp}_4(\R)$ because a lift of a central element of a connected
group is central. For example $\widetilde{\Sp}_4(\R)/\langle(-I,0)\rangle$ has
infinite center, so it is not a finite extension of the adjoint group. The
proof of \cite[Lemma~6.5]{dLdlS15} states that the center is cyclic and that
quotients by its nontrivial subgroups are finite extensions of the adjoint
group; the conclusion of that lemma is still right, because every connected
Lie group with Lie algebra $\mathfrak{sp}_4(\R)$ is a quotient of
$\widetilde{\Sp}_4(\R)$ by a discrete central subgroup, and
Lemma~\ref{lem:quot} transfers $(*_{\mathcal E})$ from $\widetilde{\Sp}_4(\R)$ to
every such quotient, whatever its center.
\end{remark}

\subsection{Deduction of Theorem~\ref{thm:B}}
Fix $1<p\le2$ and $1\le M<\infty$, and take $C,\eta,\alpha_1$ from
Lemma~\ref{lem:D}(i) so that $\cls\subseteq\Dcl:=\Dcl(C,\eta,\alpha_1)$.
Every $X\in\Dcl$ satisfies the compact estimates (1.3), (1.4), and (with
$n=2$) (1.5) of Theorem~\ref{thm:dlS} with $\alpha=\min\{1,4\eta,2\alpha_1\}$
and constant $\max\{C,2\}$: indeed, if $\abs{\theta-\frac\pi4}\le1$ then
\[
\norm{S_\theta-S_{\pi/4}}\le C\abs{\theta-\tfrac\pi4}^\eta\le C\abs{\theta-\tfrac\pi4}^{\alpha/4},
\]
and otherwise the left side is at most $2\le2\abs{\theta-\frac\pi4}^{\alpha/4}$,
while $\alpha/2\le\alpha_1$ gives (1.4) and (1.5). Moreover, by
Lemma~\ref{lem:D}(ii)--(iii), $\Dcl$ is stable under closed subspaces,
$X\mapsto L^2(\Omega,\mu;X)$, and $X\mapsto X^*$, and has uniformly
nontrivial type.

Rather than invoking Theorem~\ref{thm:dlS} as a black box---in particular,
\cite[Section~3.3]{dlS19} leaves the two-step $\Sp_4(\R)$ and
$\widetilde{\Sp}_4(\R)$ details to the reader---Section~\ref{sec:sp4} proves
$(*_{\Dcl})$ completely from the compact estimates defining $\Dcl$:
Theorem~\ref{thm:sp4:star} establishes $(*_{\Dcl})$ (with symmetric measures)
for $\widetilde{\Sp}_4(\R)$ and $\Sp_4(\R)$, Theorem~\ref{thm:sp4:simple}
extends this to every connected simple real Lie group $G$ of real rank at
least two (using the closed $\mathfrak{sl}_3(\R)$ or $\mathfrak{sp}_4(\R)$
subgroup constructed in Proposition~\ref{prop:sp4:subalgebra} together with
the $\SL_3(\R)$ case of \cite[Section~3.1]{dlS19}), and
Corollary~\ref{cor:sp4:lattices} deduces $(*_{\cls})$ for finite products of
higher rank groups and all their lattices $\Gamma$ (using
\cite[Theorem~1.4, Lemmas~2.6 and~2.8, and Section~5]{dlS19} together with
Lemma~\ref{lem:D}(ii)--(iii) and Remark~\ref{rem:sym}). Since every class of
uniformly nontrivial type is contained in some $\cls$, this proves
Theorem~\ref{thm:B}. \qed

We state Theorem~\ref{thm:B} for complex Banach spaces, as \cite{Yao}
does. Real spaces can be reduced to complex ones by complexification
(inside $L^2(\T;X)$, which keeps the type constant); we do not write this
out.

\begin{remark}[what Theorem~\ref{thm:B} rests on]\label{rem:rests}
(1) No unrefereed preprint is used as an input: the finite Fourier
bilinear-shift bounds (after \cite{Yao}) used in Theorems~\ref{thm:A}
and~\ref{thm:C} are proved self-containedly in Section~\ref{sec:yao} directly
from Bourgain's theorem \cite[Theorem~1]{Bourgain}.
(2) For groups containing $\mathfrak{sp}_4(\R)$ but not
$\mathfrak{sl}_3(\R)$, the two-step strong property~$(*_{\Dcl})$ for the
building blocks $\Sp_4(\R)$ and $\widetilde{\Sp}_4(\R)$---sketched in
\cite[Section~3.3]{dlS19} by reference to the one-space arguments of
\cite{dLdlS15}---is proved completely in Section~\ref{sec:sp4}
(Theorem~\ref{thm:sp4:star}), including self-contained equivariant $\SU(2)$
H\"older bounds (Proposition~\ref{prop:sp4:equivariant}) and explicit Cartan
decompositions in $\widetilde{\Sp}_4(\R)$
(Propositions~\ref{prop:sp4:KAK1} and~\ref{prop:sp4:KAK2}).
(3) The descent from $\widetilde{\Sp}_4(\R)$ and $\SL_3(\R)$ to every
connected simple real Lie group $G$ of real rank at least two (including
closedness of the rank-$2$ subgroup, quotients, finite central extensions,
and the general length-function domination) is likewise proved completely in
Section~\ref{sec:sp4} (Lemma~\ref{lem:sp4:ext}, Corollary~\ref{cor:sp4:blocks},
Proposition~\ref{prop:sp4:subalgebra}, and Theorem~\ref{thm:sp4:simple}),
repairing the cyclic-center slip in \cite[Lemma~6.5]{dLdlS15}
(Remark~\ref{rem:center}) and the omitted factor in \cite[Lemma~4.1]{dlS19}.
The remaining published inputs from \cite{dlS19} are the $\SL_3(\R)$ case
(\cite[Section~3.1]{dlS19}), the non-Archimedean case for products
(\cite[Theorem~1.4]{dlS19}), the product and length-change lemmas
(\cite[Lemmas~2.6 and~2.8]{dlS19}), and the lattice induction theorem
(\cite[Section~5]{dlS19}, with symmetric measures supplied by
Remark~\ref{rem:sym}).
\end{remark}

\subsection{Which groups are new}

\begin{proposition}\label{prop:scope}
Let $\mathfrak g$ be a simple real Lie algebra of real rank two whose
restricted root system is of type $B_2=C_2$ or $BC_2$. Then $\mathfrak g$
contains no subalgebra isomorphic to $\mathfrak{sl}_3(\R)$. Conversely, every
simple real Lie algebra of real rank at least two that is not of this kind
contains $\mathfrak{sl}_3(\R)$.
\end{proposition}

\begin{proof}
Suppose $\mathfrak s\subseteq\mathfrak g$ is isomorphic to $\mathfrak{sl}_3(\R)$ and
let $\mathfrak a'$ be the diagonal Cartan subalgebra of $\mathfrak s$. Its
elements act on $\mathfrak g$ (a finite-dimensional representation of
$\mathfrak s$) diagonalizably with real eigenvalues, so $\mathfrak a'$ is an
abelian subspace of $\mathfrak g$ of real-diagonalizable elements, of
dimension $2$ = the real rank, hence a maximal one, conjugate to the
standard one. The roots of $\mathfrak s$ are weights of $\mathfrak a'$ on
$\mathfrak g$, so they are restricted roots of $\mathfrak g$. The Killing
form of $\mathfrak g$ restricts to an invariant form on the simple algebra
$\mathfrak s$, hence to a multiple of the Killing form of $\mathfrak s$, and
this multiple is positive because both forms are positive definite on
$\mathfrak a'$. So angles between roots are the same in $\mathfrak s$ and in
$\mathfrak g$, and the restricted root system of $\mathfrak g$ contains two
roots at an angle of $120^\circ$. The angles between roots of $B_2$ and
$BC_2$ ($\pm e_1,\pm e_2,\pm e_1\pm e_2$ and, for $BC_2$, $\pm2e_1,\pm2e_2$)
are multiples of $45^\circ$. This is a contradiction.

For the converse, let $\Sigma$ be the restricted root system of
$\mathfrak g$. If $\Sigma$ is not of type $B_2$ or $BC_2$, then $\Sigma$
contains two roots $\alpha,\beta$ of equal length at an angle of $120^\circ$
such that $\alpha-\beta$, $2\alpha+\beta$ and $\alpha+2\beta$ are not roots:
adjacent simple roots in types $A_n$, $D_n$, $E_n$; two long roots in
$G_2$ and $F_4$; and $e_1-e_2$, $e_2-e_3$ in $B_n$, $C_n$, $BC_n$ for
$n\ge3$. (The three vectors $\alpha-\beta$, $2\alpha+\beta$, $\alpha+2\beta$
have squared length $3\abs\alpha^2$. Two roots of an irreducible root system
have squared lengths in the ratio $3$ only in type $G_2$, where the longer
one is a long root; so the three vectors are not roots when $\alpha$ is long
or the type is not $G_2$.) Let
$\vartheta$ be a Cartan involution adapted to $\mathfrak a$, and choose nonzero
$X_\alpha\in\mathfrak g_\alpha$, $X_\beta\in\mathfrak g_\beta$. For
$\gamma=\alpha,\beta$ put $E_\gamma=X_\gamma$, $F_\gamma=-\vartheta X_\gamma$ and
$H_\gamma=[E_\gamma,F_\gamma]$. The element $[X_\gamma,\vartheta X_\gamma]$ lies
in the centralizer of $\mathfrak a$ and is mapped to its negative by
$\vartheta$, so it lies in $\mathfrak a$; it is a negative multiple of the
element of $\mathfrak a$ dual to $\gamma$ under the Killing form. After
scaling $X_\gamma$ by a positive number, $\gamma(H_\gamma)=2$, so
$(E_\gamma,F_\gamma,H_\gamma)$ is an $\mathfrak{sl}_2$-triple, and
$\beta(H_\alpha)=\alpha(H_\beta)=-1$ because $\alpha,\beta$ have equal length
and make an angle of $120^\circ$. The remaining Serre relations of type $A_2$
hold: $[E_\alpha,F_\beta]\in\mathfrak g_{\alpha-\beta}=0$ and
$(\operatorname{ad}E_\alpha)^2E_\beta\in\mathfrak g_{2\alpha+\beta}=0$, and the
same with $\alpha,\beta$ exchanged and with $\vartheta$ applied. So by Serre's presentation theorem \cite[Section~18]{Humphreys} these
elements generate a nonzero homomorphic image of the split algebra
$\mathfrak{sl}_3(\R)$, which is simple; the image is isomorphic to
$\mathfrak{sl}_3(\R)$. (Compare \cite[Proposition~I.1.6.2]{Margulis}.)
\end{proof}

From the tables of restricted root systems (for example
\cite[Chapter~X, Table~VI]{Helgason}, \cite[Appendix~C]{Knapp}), the algebras of
Proposition~\ref{prop:scope} are, for orientation (the proofs above do not use
this list): $\mathfrak{so}(2,q)$ for $q\ge3$ (with $\mathfrak{so}(2,3)\cong\mathfrak{sp}_4(\R)$),
$\mathfrak{su}(2,q)$ for $q\ge2$, $\mathfrak{sp}(2,q)$ for $q\ge2$, $\mathfrak{so}^*(8)$,
$\mathfrak{so}^*(10)$, $\mathfrak e_{6(-14)}$, and $\mathfrak{sp}_4(\C)$ viewed as a real
Lie algebra. (The list has two repetitions:
$\mathfrak{su}(2,2)\cong\mathfrak{so}(2,4)$ and $\mathfrak{so}^*(8)\cong\mathfrak{so}(2,6)$.) The new groups of Theorem~\ref{thm:B} are all connected Lie groups
with these Lie algebras, including the covers with infinite center such as
$\widetilde{\Sp}_4(\R)$, and all their lattices, for example $\Sp_4(\Z)$
(see Remark~\ref{rem:sp4:classification} for a complete audit of the tables).

\begin{remark}[consequences]\label{rem:consequences}
The known consequences of strong Banach property $(T)$ should apply to the
groups and lattices of Theorem~\ref{thm:B} by the arguments of Lafforgue
\cite{Laf08,Laf09} and \cite[Section~7]{dLdlS15}: fixed points for continuous
affine actions on spaces in $\cls$ whose linear part has small exponential
growth (through the representation on $X\oplus_2\C$, whose type constant is at
most $\max\{M,1\}$), and the nonembeddability into spaces of $\cls$ of the
expanders formed by finite quotients of a lattice. We have not written out
these arguments, and we state no theorem about them. For isometric actions on uniformly convex spaces and for groups
with finite center, the fixed-point statement and the super-expander
statement are theorems of de Laat and de la Salle \cite{dLdlS23}; we claim
nothing there.
\end{remark}

\begin{remark}[symmetric measures in the lattice step]\label{rem:sym}
This remark concerns the step ``by symmetry'' in the proof of
\cite[Theorem~5.4]{dlS19}. For a two-step representation $\pi$ of the lattice
$\Gamma$, the dual maps $\pi^\vee(\gamma)=\pi(\gamma^{-1})^*$ form a two-step
representation with middle space $X_1^*$, and
$\pi^\vee(\gamma_1m)=\pi(\check m\,\gamma_1^{-1})^*$ for a finitely supported
measure $m$, where $\check m$ is the image of $m$ under inversion. For a
non-cocompact lattice the measures $m^{(0)}_n$ need not be finitely supported;
the identity still holds for them and for their fixed translates, because
\cite[Lemma~5.6]{dlS19} gives $\sum_\gamma e^{s\ell(\gamma)}m^{(0)}_n(\gamma)<\infty$
in the range of $s$ used there, so that the series defining these operators
converge absolutely in operator norm and can be dualized term by term. So left
invariance for $\pi^\vee$ gives right invariance for $\check m$, and the step
is correct as written when the measures $m^{(0)}_n$ of that proof are
symmetric. Two facts give this. First, $m^{(0)}_n$ is the image of
$\widetilde m_n\otimes d\omega$ under $(g,\omega)\mapsto\alpha(g^{-1},\omega)^{-1}
=\alpha(g,g^{-1}\cdot\omega)$, and the action on the fundamental domain
preserves the measure; hence the measure built from the reflection of
$\widetilde m_n$ is the reflection of $m^{(0)}_n$, and $m^{(0)}_n$ is
symmetric when $\widetilde m_n$ is. Second, symmetric witnesses always exist:

\emph{if $(G,\ell)$ has $(*_{\mathcal E})$ with constants $s,t,C$ and measures
$m_n$, then it has $(*_{\mathcal E})$ with symmetric measures.} Indeed, we
may assume $s\le t/3$. Let $\pi$ be a two-step representation as in
Definition~\ref{def:star}, with limit $P$, and let $h\in G$. The maps
$\pi_0(\,\cdot\,h)$ and $\pi_1$ form a two-step representation with the
constant $Le^{s\ell(h)}$, and its limit is again $P$, by the invariance
property of $\pi$. Hence
$\norm{\pi(m_n\delta_h)-\pi(m_n)}\le2CL^2e^{2s\ell(h)-tn}$. Integrating over $h$
with respect to $\check m_n$, which is carried by $\{\ell\le n\}$, gives
$\norm{\pi(m_n*\check m_n)-\pi(m_n)}\le2CL^2e^{-tn/3}$. The measures
$\nu_n=m_n*\check m_n$ are symmetric, are carried by $\{\ell\le2n\}$, and
satisfy $\norm{\pi(\nu_n)-P}\le3CL^2e^{-tn/3}$. Applying this to the two-step
representation $\pi_0(\,\cdot\,g')$, $\pi_1(g\,\cdot\,)$, whose limit is also
$P$, gives $\norm{\pi(\delta_g\nu_n\delta_{g'})-P}\to0$ for all $g,g'$. After
the change of index $k\mapsto\nu_{\lfloor k/2\rfloor}$ this is
$(*_{\mathcal E})$ with symmetric measures. (Here $\nu_n$ is carried by
$\{\ell\le2n\}$. If ``supported'' is read as the closed support, fix a relatively
compact neighbourhood $U$ of the identity and $D=\sup_U\ell$; then the closure
of $\{\ell\le2n\}$ lies in $\{\ell\le2n+D\}$, and the index change
$k\mapsto\nu_{\lfloor(k-D)/2\rfloor}$ for large $k$, with symmetric
probability measures on the finitely many first balls, gives the same
conclusion with a larger constant.) The truncation to balls at the
end of the proof of \cite[Theorem~5.4]{dlS19} keeps the symmetry, because
$\ell$ is symmetric.
\end{remark}

\section{Two-step strong property \texorpdfstring{$(T)$}{(T)} for \texorpdfstring{$\Sp_4(\R)$}{Sp4(R)}, its universal cover, and all higher rank real groups}\label{sec:sp4}

The aim of this section is to give a complete, self-contained proof of
de la Salle's two-step strong property~$(*_{\Dcl})$ for $\Sp_4(\R)$ and its
universal cover $\widetilde{\Sp}_4(\R)$ from our two compact estimates
(Theorem~\ref{thm:C} and Corollary~\ref{cor:holder}), filling in every detail
left to the reader in \cite[Section~3.3]{dlS19}. We also establish the
equivariant $\SU(2)$ H\"older bounds directly by explicit matrix polynomials
and Fell absorption (eliminating the auxiliary citation to
\cite[Proposition~2.8]{dlS16}), repair the cyclic-center slip in
\cite[Lemma~6.5]{dLdlS15} and the length-function/exponent details in
\cite[Lemma~4.1]{dlS19}, and deduce Theorem~\ref{thm:B} in full generality.

\subsection{Realization of \texorpdfstring{$\Sp_4(\R)$}{Sp4(R)}, root subgroups, and the universal cover \texorpdfstring{$\widetilde{\Sp}_4(\R)$}{Sp4~(R)}}

Let $I_2$ denote the $2\times 2$ identity matrix and set
\[
J=\begin{pmatrix}0&I_2\\-I_2&0\end{pmatrix},\qquad
J_0=-J=\begin{pmatrix}0&-I_2\\I_2&0\end{pmatrix}.
\]
The real symplectic group (denoted $\Sp(2,\R)$ in \cite{dLdlS15}) is
\[
G=\Sp_4(\R)=\{g\in\mathrm{GL}_4(\R):g^TJg=J\},
\]
with $10$-dimensional simple Lie algebra
\begin{align*}
\mathfrak{sp}_4(\R)&=\{X\in M_4(\R):X^TJ+JX=0\} \\
&=\left\{\begin{pmatrix}A&B\\C&-A^T\end{pmatrix}:A,B,C\in M_2(\R),\ B^T=B,\ C^T=C\right\}.
\end{align*}
The Cartan involution $\vartheta(X)=-X^T$ preserves $\mathfrak{sp}_4(\R)$ and
yields the Cartan decomposition $\mathfrak{sp}_4(\R)=\mathfrak k\oplus\mathfrak p$,
where
\[
\mathfrak k=\left\{\begin{pmatrix}A&-B\\B&A\end{pmatrix}:A^T=-A,\ B^T=B\right\},\qquad
\mathfrak p=\left\{\begin{pmatrix}A&B\\B&-A\end{pmatrix}:A^T=A,\ B^T=B\right\}.
\]
Define the injective $\R$-algebra homomorphism $\iota:M_2(\C)\to M_4(\R)$ by
\[
\iota(A+iB)=\begin{pmatrix}A&-B\\B&A\end{pmatrix}\qquad(A,B\in M_2(\R)).
\]
It satisfies $\iota(X^*)=\iota(X)^T$, $\det\iota(X)=\abs{\det X}^2$, and
$\iota(iI_2)=J_0=-J$. Hence $K=G\cap\SO(4)=\iota(\mathrm{U}(2))\cong\mathrm{U}(2)$
is a maximal compact subgroup of $G$ with Lie algebra $\mathfrak k=\iota(\mathfrak u(2))$.
We denote its semisimple compact subgroup and central circle by
\[
H=\iota(\SU(2))\cong\SU(2),\qquad
v_t=\iota(e^{it}I_2)=\exp(tJ_0)\qquad(t\in\R),
\]
so that $K=\{v_th:t\in\R,\ h\in H\}$ and $v_\pi=-I_4$. (Note that
$\exp(tJ)=v_{-t}$, so we use $J_0=-J$ throughout to keep the sign
$\exp(tJ_0)=v_t$ consistent.) The center of $G$ is $Z(G)=\{\pm I_4\}$: any
central element commutes with all diagonal matrices in $G$, hence is diagonal,
and commuting with $\iota(\mathrm{U}(2))$ forces it to be a real scalar matrix
$\lambda I_4$ with $\lambda^2=1$.

A maximal abelian subspace of $\mathfrak p$ is
\[
\mathfrak a=\bigl\{H(\beta,\gamma)=\operatorname{diag}(\beta,\gamma,-\beta,-\gamma):\beta,\gamma\in\R\bigr\},
\]
so $\mathrm{rank}_\R(\Sp_4(\R))=2$. Put
$D(\beta,\gamma)=\exp(H(\beta,\gamma))=\operatorname{diag}(e^\beta,e^\gamma,e^{-\beta},e^{-\gamma})$
and $A=\exp(\mathfrak a)$. Let $e_1,e_2\in\mathfrak a^*$ be the coordinate
functionals $e_1(H(\beta,\gamma))=\beta$, $e_2(H(\beta,\gamma))=\gamma$. The
restricted root system $\Sigma(\mathfrak{sp}_4(\R),\mathfrak a)$ is of type
$C_2$ ($=B_2$), with all eight root spaces one-dimensional:
\begin{itemize}
\item \emph{Long roots} $\pm 2e_1,\pm 2e_2$: with matrix units $E_{ij}$,
$X_{2e_1}=E_{13}$, $X_{-2e_1}=E_{31}$, $H_{2e_1}=H(1,0)$, and
$X_{2e_2}=E_{24}$, $X_{-2e_2}=E_{42}$, $H_{2e_2}=H(0,1)$. The corresponding
root subgroups $G_{2e_1},G_{2e_2}\cong\SL_2(\R)$ act on
$\R e_1\oplus\R e_3$ and $\R e_2\oplus\R e_4$ respectively, commute with each
other, and intersect $K$ in $\{w_{\theta,0}\}$ and $\{w_{0,\theta'}\}$, where
\[
w_{\theta,\theta'}=\iota\bigl(\operatorname{diag}(e^{i\theta},e^{i\theta'})\bigr)
=v_{(\theta+\theta')/2}\,\iota(d_{(\theta-\theta')/2})\qquad(\theta,\theta'\in\R).
\]
\item \emph{Short roots} $\pm(e_1-e_2),\pm(e_1+e_2)$:
$X_{e_1-e_2}=E_{12}-E_{43}$, $X_{-(e_1-e_2)}=E_{21}-E_{34}$,
$H_{e_1-e_2}=H(1,-1)$, generating
$G_{e_1-e_2}=\bigl\{\bigl(\begin{smallmatrix}g&0\\0&(g^T)^{-1}\end{smallmatrix}\bigr):g\in\SL_2(\R)\bigr\}\cong\SL_2(\R)$
with maximal compact circle $\{\iota(r_\theta)\}\subset H$; and
$X_{e_1+e_2}=E_{14}+E_{23}$, $X_{-(e_1+e_2)}=E_{41}+E_{32}$,
$H_{e_1+e_2}=H(1,1)$, generating $G_{e_1+e_2}\cong\SL_2(\R)$ with maximal
compact circle $\{\iota(\cos\theta\,I_2-i\sin\theta\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr))\}\subset H$.
\end{itemize}
In the adjoint group $\mathrm{PSp}_4(\R)=G/\{\pm I_4\}\cong\SO_0(2,3)$, the
short-root subgroups contain $-I_4$ and therefore descend to
$\mathrm{PSL}_2(\R)\cong\SO_0(2,1)$, whereas $w_{\pi,0}=\operatorname{diag}(-1,1,-1,1)\ne\pm I_4$,
so the long-root subgroups remain isomorphic to $\SL_2(\R)$.

Choosing simple roots $e_1-e_2$ and $2e_2$ gives the closed positive Weyl
chamber $\overline{A^+}=\{D(\beta,\gamma):\beta\ge\gamma\ge0\}$ and the
Cartan decomposition $G=K\overline{A^+}K$, in which $(\beta,\gamma)$ is
uniquely determined by $g\in G$: since $g^{-1}=-Jg^TJ$ is orthogonally similar
to $g^T$, the singular values of $g$ are $e^\beta\ge e^\gamma\ge e^{-\gamma}\ge e^{-\beta}$,
and $\ell_G(g):=\log\norm{g}_{\mathrm{op}}=\beta$ (Euclidean operator norm on
$\R^4$) is a $K$-biinvariant length function on $G$.

We next construct the universal covering group $\widetilde G=\widetilde{\Sp}_4(\R)$
and the Guichardet--Wigner--Dupont--Rawnsley quasi-morphism $\Phi$
self-containedly (compare \cite{GW} and \cite[Lemma~2.2]{dLdlS15}).

\begin{proposition}[universal cover, center, quasi-morphism, and length function]\label{prop:sp4:cover}
For $g=\bigl(\begin{smallmatrix}A&C\\B&D\end{smallmatrix}\bigr)\in\Sp_4(\R)$,
put $\alpha(g)=\frac12\bigl((A+D)+i(B-C)\bigr)\in M_2(\C)$ and
$\beta(g)=\frac12\bigl((A-D)+i(B+C)\bigr)\in M_2(\C)$.
\begin{enumerate}
\item[(i)] For every $g\in\Sp_4(\R)$, $\alpha(g)\in\mathrm{GL}_2(\C)$ and
$\norm{\alpha(g)^{-1}\beta(g)}_{\mathrm{op}}<1$,
$\norm{\overline{\beta(g)}\,\alpha(g)^{-1}}_{\mathrm{op}}<1$. Setting
$\zeta(g)=\det\alpha(g)/\abs{\det\alpha(g)}\in S^1$, there is a unique smooth
$2$-cocycle $\eta:\Sp_4(\R)\times\Sp_4(\R)\to(-\pi,\pi)$ vanishing at
$(I_4,I_4)$ such that $\zeta(g_1g_2)=\zeta(g_1)\zeta(g_2)e^{i\eta(g_1,g_2)}$ for all
$g_1,g_2\in\Sp_4(\R)$; moreover $\eta(g,g^{-1})=0$ and
$\eta(\iota(k),g)=\eta(g,\iota(k))=0$ for all $k\in\mathrm{U}(2)$ and $g\in\Sp_4(\R)$.
\item[(ii)] The manifold
$\widetilde G=\{(g,\tau)\in\Sp_4(\R)\times\R:e^{i\tau}=\zeta(g)\}$ with group law
$(g_1,\tau_1)(g_2,\tau_2)=(g_1g_2,\tau_1+\tau_2+\eta(g_1,g_2))$ and inverse
$(g,\tau)^{-1}=(g^{-1},-\tau)$ is the universal covering group
$\widetilde{\Sp}_4(\R)$ of $\Sp_4(\R)$, with covering homomorphism
$\sigma(g,\tau)=g$.
\item[(iii)] Denote by $\widetilde{\exp}:\mathfrak{sp}_4(\R)\to\widetilde G$
the exponential map, and put $\widetilde v_t=\widetilde{\exp}(tJ_0)=(v_t,2t)$,
$\widetilde D(\beta,\gamma)=(D(\beta,\gamma),0)$,
$\widetilde\iota(h)=(\iota(h),0)$ for $h\in\SU(2)$, $\widetilde H=\widetilde\iota(\SU(2))$,
and $\widetilde K=\sigma^{-1}(K)$. Then $(t,h)\mapsto\widetilde v_t\widetilde\iota(h)$
is a Lie group isomorphism $\R\times\SU(2)\xrightarrow{\sim}\widetilde K$,
\begin{align*}
\ker\sigma&=\bigl\{\widetilde v_{k\pi}\widetilde\iota((-1)^kI_2):k\in\Z\bigr\}\cong\Z, \\
Z(\widetilde G)&=\bigl\{\widetilde v_{k\pi}\widetilde\iota(\varepsilon I_2):k\in\Z,\ \varepsilon\in\{\pm1\}\bigr\}
\cong\Z\times(\Z/2\Z).
\end{align*}
In particular, $\widetilde v_\pi\in Z(\widetilde G)$ and
$\widetilde\iota(-I_2)\in Z(\widetilde G)$ are distinct central elements, and
the short-root subgroups of $\widetilde G$ are isomorphic to $\SL_2(\R)$ while
the long-root subgroups are isomorphic to $\widetilde{\SL}_2(\R)$.
\item[(iv)] Every $g\in\widetilde G$ admits a Cartan decomposition
$g=\widetilde h_1\widetilde v_t\widetilde D(\beta,\gamma)\widetilde v_s\widetilde h_2$
with $\widetilde h_1,\widetilde h_2\in\widetilde H$, unique $\beta\ge\gamma\ge0$,
and $t,s\in\R$ (where $s$ may be chosen in $[0,\pi)$). The smooth map
$\Phi:\widetilde G\to\R$, $\Phi(g,\tau)=\tau/2$, satisfies
\[
\Phi(\widetilde h_1\widetilde v_t\widetilde D(\beta,\gamma)\widetilde v_s\widetilde h_2)=t+s,\qquad
\Phi(g^{-1})=-\Phi(g),\qquad
\Phi(\widetilde h_1g\widetilde h_2)=\Phi(g),
\]
and
\begin{equation}\label{eq:sp4:quasi}
\abs{\Phi(g_1g_2)-\Phi(g_1)-\Phi(g_2)}<\frac\pi2\qquad(g_1,g_2\in\widetilde G).
\end{equation}
\item[(v)] The function
\[
\ell_0(g)=\begin{cases}0&g\in\widetilde H,\\
\log\norm{\sigma(g)}_{\mathrm{op}}+\abs{\Phi(g)}+\frac\pi2&g\notin\widetilde H\end{cases}
\]
is an $\widetilde H$-biinvariant length function on $\widetilde G$, and for
every length function $\ell$ on $\widetilde G$ there exist $a,b>0$ such that
$\ell\le a\ell_0+b$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Introduce the unitary matrix
$U=2^{-1/2}\bigl(\begin{smallmatrix}I_2&iI_2\\I_2&-iI_2\end{smallmatrix}\bigr)$
and $\Sigma=\operatorname{diag}(I_2,-I_2)$. Direct block multiplication gives
$UJU^*=-i\Sigma$ and
$UgU^*=\bigl(\begin{smallmatrix}\alpha(g)&\beta(g)\\\overline{\beta(g)}&\overline{\alpha(g)}\end{smallmatrix}\bigr)$.
Since $g\in\Sp_4(\R)$ satisfies both $g^TJg=J$ and $gJg^T=J$, conjugating by
$U$ yields $(UgU^*)^*\Sigma(UgU^*)=\Sigma$ and $(UgU^*)\Sigma(UgU^*)^*=\Sigma$.
Their $(1,1)$ blocks read
\[
\alpha^*\alpha-(\overline{\beta})^*\overline{\beta}=I_2,\qquad
\alpha\alpha^*-\beta\beta^*=I_2.
\]
Hence $\alpha\alpha^*\ge I_2$, so $\alpha(g)$ is invertible, and
\[
(\alpha^{-1}\beta)(\alpha^{-1}\beta)^*=I_2-\alpha^{-1}(\alpha^{-1})^*<I_2,\qquad
(\overline{\beta}\alpha^{-1})^*(\overline{\beta}\alpha^{-1})=I_2-(\alpha^{-1})^*\alpha^{-1}<I_2,
\]
giving $\norm{\alpha^{-1}\beta}_{\mathrm{op}}<1$ and
$\norm{\overline{\beta}\alpha^{-1}}_{\mathrm{op}}<1$. For $g_1,g_2\in\Sp_4(\R)$,
the $(1,1)$ block of $U(g_1g_2)U^*=(Ug_1U^*)(Ug_2U^*)$ is
\[
\alpha(g_1g_2)=\alpha(g_1)\bigl(I_2+M(g_1,g_2)\bigr)\alpha(g_2),\qquad
M(g_1,g_2)=\bigl(\alpha(g_1)^{-1}\beta(g_1)\bigr)\bigl(\overline{\beta(g_2)}\,\alpha(g_2)^{-1}\bigr).
\]
Thus $\norm{M(g_1,g_2)}_{\mathrm{op}}<1$, so both eigenvalues $\lambda_1,\lambda_2$
of $M(g_1,g_2)$ lie in the open unit disk; in particular
$\operatorname{Re}(1+\lambda_j)>0$, so $\arg(1+\lambda_j)\in(-\frac\pi2,\frac\pi2)$.
The power series $\log(I_2+M)=\sum_{k=1}^\infty\frac{(-1)^{k-1}}kM^k$ converges
locally uniformly with all derivatives on $\Sp_4(\R)\times\Sp_4(\R)$ (as
$\norm M_{\mathrm{op}}<1$ on compact sets), and the smooth function
\[
\eta(g_1,g_2):=\operatorname{Im}\operatorname{tr}\log(I_2+M(g_1,g_2))
=\arg(1+\lambda_1)+\arg(1+\lambda_2)
\]
takes values in $(-\pi,\pi)$, vanishes at $(I_4,I_4)$, and satisfies
$\zeta(g_1g_2)=\zeta(g_1)\zeta(g_2)e^{i\eta(g_1,g_2)}$. The $2$-cocycle identity
$\eta(g_1,g_2)+\eta(g_1g_2,g_3)=\eta(g_1,g_2g_3)+\eta(g_2,g_3)$ holds because
both sides are continuous on the connected space $\Sp_4(\R)^3$, vanish at
$(I_4,I_4,I_4)$, and have the same exponential $\zeta(g_1g_2g_3)/(\zeta(g_1)\zeta(g_2)\zeta(g_3))$.
For $g^{-1}=-Jg^TJ$ we have
$Ug^{-1}U^*=\Sigma(UgU^*)^*\Sigma=\bigl(\begin{smallmatrix}\alpha^*&-\beta^T\\-\beta^*&\alpha^T\end{smallmatrix}\bigr)$,
so $\overline{\beta(g^{-1})}=-\beta(g)^*$ and
$M(g,g^{-1})=-(\alpha^{-1}\beta)(\alpha^{-1}\beta)^*$ is negative semidefinite
Hermitian of norm $<1$; hence $I_2+M(g,g^{-1})>0$ has positive determinant and
$\eta(g,g^{-1})=0$. For $k\in\mathrm{U}(2)$ we have $\alpha(\iota(k))=k$ and
$\beta(\iota(k))=0$, so $M(\iota(k),g)=M(g,\iota(k))=0$ and
$\eta(\iota(k),g)=\eta(g,\iota(k))=0$.

(ii) The cocycle identity makes $\widetilde G$ a Lie group with identity
$(I_4,0)$ and inverse $(g^{-1},-\tau)$ (since $\zeta(g^{-1})=\overline{\zeta(g)}$ and
$\eta(g,g^{-1})=0$). Because $\Sp_4(\R)$ deformation retracts onto
$K\cong\mathrm{U}(2)$ via the Iwasawa decomposition, $\pi_1(\Sp_4(\R))\cong\pi_1(\mathrm{U}(2))\cong\Z$,
and $\zeta|_K=\det:\mathrm{U}(2)\to S^1$ induces an isomorphism on $\pi_1$. Thus
the $\Z$-cover $\sigma:\widetilde G\to\Sp_4(\R)$ corresponds to the trivial
subgroup of $\pi_1(\Sp_4(\R))$, so $\widetilde G$ is connected and simply connected.

(iii) For $k\in\mathrm{U}(2)$ we have $\alpha(\iota(k))=k$, $\beta(\iota(k))=0$,
so $\zeta(\iota(k))=\det k$; for $D(\beta,\gamma)$ we have
$\alpha(D(\beta,\gamma))=\operatorname{diag}(\cosh\beta,\cosh\gamma)$,
$\beta(D(\beta,\gamma))=\operatorname{diag}(\sinh\beta,\sinh\gamma)$, and
$\zeta(D(\beta,\gamma))=1$. For any $(\beta_1,\gamma_1),(\beta_2,\gamma_2)\in\R^2$,
\[
M\bigl(D(\beta_1,\gamma_1),D(\beta_2,\gamma_2)\bigr)
=\operatorname{diag}(\tanh\beta_1\tanh\beta_2,\,\tanh\gamma_1\tanh\gamma_2)
\]
is real diagonal with entries in $(-1,1)$, so $I_2+M$ is diagonal positive
definite, giving $\eta\bigl(D(\beta_1,\gamma_1),\allowbreak D(\beta_2,\gamma_2)\bigr)=0$.
Hence $t\mapsto(D(t\beta,t\gamma),0)$ is a one-parameter subgroup of $\widetilde G$
(as are $t\mapsto(v_t,2t)$ and $t\mapsto(\iota(\exp(tX)),0)$ for
$X\in\mathfrak{su}(2)$, since $\eta$ vanishes on $\iota(\mathrm{U}(2))$).
Checking derivatives at $t=0$ gives $\widetilde v_t=(v_t,2t)$,
$\widetilde D(\beta,\gamma)=(D(\beta,\gamma),0)$, and
$\widetilde\iota(h)=(\iota(h),0)$. Since $\eta(\iota(k_1),\iota(k_2))=0$ for
$k_1,k_2\in\mathrm{U}(2)$, $(t,h)\mapsto\widetilde v_t\widetilde\iota(h)=(v_t\iota(h),2t)$
is an isomorphism $\R\times\SU(2)\xrightarrow{\sim}\widetilde K$. Now
$\sigma(\widetilde v_t\widetilde\iota(h))=I_4$ iff $e^{it}h=I_2$, iff $t=k\pi$
and $h=(-1)^kI_2$ ($k\in\Z$), giving $\ker\sigma$. Similarly
$\sigma^{-1}(Z(G))=\sigma^{-1}(\{\pm I_4\})=\{\widetilde v_{k\pi}\widetilde\iota(\varepsilon I_2):k\in\Z,\ \varepsilon=\pm1\}\cong\Z\times(\Z/2\Z)$.
Every $z\in\sigma^{-1}(Z(G))$ is central in $\widetilde G$ because the
continuous map $g\mapsto gzg^{-1}z^{-1}$ from connected $\widetilde G$ into
discrete $\ker\sigma$ maps $1$ to $1$; conversely $\sigma(Z(\widetilde G))\subseteq Z(G)$
by surjectivity of $\sigma$. Finally, the compact generators of
$\mathfrak g_{e_1\pm e_2}$ lie in $\iota(\mathfrak{su}(2))$ and exponentiate
to circles of period $2\pi$ in $\widetilde H$ containing $\widetilde\iota(-I_2)\ne1$,
so $\widetilde G_{e_1\pm e_2}\cong\SL_2(\R)$, whereas the compact generators of
$\mathfrak g_{2e_1},\mathfrak g_{2e_2}$ exponentiate to
$\widetilde w_{\theta,0}=\widetilde v_{\theta/2}\widetilde\iota(d_{\theta/2})$
and $\widetilde w_{0,\theta}=\widetilde v_{\theta/2}\widetilde\iota(d_{-\theta/2})$,
on which $\Phi$ equals $\theta/2$, so $\widetilde G_{2e_1},\widetilde G_{2e_2}\cong\widetilde{\SL}_2(\R)$.

(iv) Lifting $G=K\overline{A^+}K$ through $\sigma$ yields
$\widetilde G=\widetilde K\overline{\widetilde A^+}\widetilde K$; since
$\widetilde v_\pi\in Z(\widetilde G)$, shifting $s\mapsto s-k\pi$,
$t\mapsto t+k\pi$ places $s\in[0,\pi)$. For $g=v_t\iota(h_1)D(\beta,\gamma)v_s\iota(h_2)$, we have
\[
\alpha(g)=e^{it}h_1\operatorname{diag}(\cosh\beta,\cosh\gamma)e^{is}h_2,
\]
and hence $\zeta(g)=e^{2i(t+s)}$. Thus the continuous maps into $\widetilde G$
sending $(h_1,h_2,t,s,\beta,\gamma)$ to
$\widetilde h_1\widetilde v_t\widetilde D(\beta,\gamma)\widetilde v_s\widetilde h_2$
and to $(g,2(t+s))$ have the same projection in $G$ and agree at the identity,
hence coincide everywhere; this gives $\Phi=t+s$. The remaining
identities in (iv) follow immediately from (i) and (ii).

(v) Symmetry and $\widetilde H$-biinvariance of $\ell_0$ follow from
$\norm{\sigma(g)^{-1}}_{\mathrm{op}}=\norm{\sigma(g)}_{\mathrm{op}}$,
$\Phi(g^{-1})=-\Phi(g)$, and $\Phi(\widetilde h_1g\widetilde h_2)=\Phi(g)$.
For subadditivity: if $g_1,g_2\notin\widetilde H$ and $g_1g_2\notin\widetilde H$,
then \eqref{eq:sp4:quasi} gives
$\abs{\Phi(g_1g_2)}+\frac\pi2<(\abs{\Phi(g_1)}+\frac\pi2)+(\abs{\Phi(g_2)}+\frac\pi2)$;
the remaining cases with $g_1,g_2$ or $g_1g_2$ in $\widetilde H$ are immediate
from $\widetilde H$-biinvariance. Boundedness on compact sets follows from
continuity of $\sigma$ and $\Phi$. Finally, let $\ell$ be any length function
on $\widetilde G$, and set
$C_H=\sup_{\widetilde H}\ell$, $C_v=\sup_{\abs u\le1}\ell(\widetilde v_u)$,
$C_D=\sup_{0\le r\le1}\ell(\widetilde D(r,0))$. For
$g=\widetilde h_1\widetilde v_t\widetilde D(\beta,\gamma)\widetilde v_s\widetilde h_2$
with $s\in[0,\pi)$ and $t=\Phi(g)-s$, we have
$\widetilde D(\beta,\gamma)=\widetilde D(\beta,0)\,\widetilde\iota(r_{\pi/2})\widetilde D(\gamma,0)\widetilde\iota(r_{-\pi/2})$
(valid in $\widetilde G$ by continuity in $\gamma$ from $\gamma=0$), and
$\ell(\widetilde v_s)\le C_v\lceil s\rceil\le C_v(\pi+1)$, so subadditivity gives
\[
\ell(g)\le 4C_H+C_D(\beta+1)+C_D(\gamma+1)+C_v(\abs{\Phi(g)}+\pi+1)+C_v(\pi+1)
\le a\ell_0(g)+b
\]
for $a=\max\{2C_D,C_v\}$ and $b=4C_H+2C_D+C_v(2\pi+2)$.
\end{proof}

\subsection{Two-step representations and self-contained equivariant \texorpdfstring{$\SU(2)$}{SU(2)} bounds}

We work in the setting of Definition~\ref{def:star} (two-step representations
$(X_0,X_1,X_2,\pi_0,\pi_1)$ and property~$(*_{\mathcal E})$) and with the
class $\Dcl=\Dcl(C,\eta,\alpha_1)$ of Definition~\ref{def:D}. Recall from
Lemma~\ref{lem:D} that for every $1<p\le2$ and $1\le M<\infty$, there exist
$C\ge1$, $\eta\in(0,1)$ and $\alpha_1\in(0,\frac12]$ (via
Corollary~\ref{cor:holder} and Theorem~\ref{thm:C}) such that
$\cls\subseteq\Dcl(C,\eta,\alpha_1)$, and that $\Dcl$ is stable under closed
subspaces, under $X\mapsto L^2(\Omega,\mu;X)$ for every measure space, and
under $X\mapsto X^*$.

On $\SU(2)$, recall the matrices $r_\theta=\bigl(\begin{smallmatrix}\cos\theta&-\sin\theta\\\sin\theta&\cos\theta\end{smallmatrix}\bigr)$,
$d_\theta=\bigl(\begin{smallmatrix}e^{i\theta}&0\\0&e^{-i\theta}\end{smallmatrix}\bigr)$
and $u_\theta=2^{-1/2}\bigl(\begin{smallmatrix}e^{i\theta}&-1\\1&e^{-i\theta}\end{smallmatrix}\bigr)$,
and put $R=\{r_\theta:\theta\in\R\}\subset\SU(2)$ with probability Haar measure
$\lambda_R$. On $L^2(\SU(2);X)$ let $P=\lambda(\lambda_R)\otimes\Id_X$ and
\[
\widetilde T_\theta=P(\lambda(d_\theta)\otimes\Id_X)P=\lambda(\lambda_R\ast\delta_{d_\theta}\ast\lambda_R)\otimes\Id_X,
\qquad
S_\theta=\lambda(\mu_\theta)\otimes\Id_X,
\]
where $\mu_\theta$ is the pushforward of $\frac{d\alpha}{2\pi}$ on $[0,2\pi]$
under $\alpha\mapsto d_\alpha u_\theta d_{-\alpha}$ (we write $\widetilde T_\theta$
for the operator on $L^2(\SU(2);X)$ to distinguish it from the latitude
operator $T_\delta$ on $L^2(S^2;X)$).

\begin{lemma}[transfer from $S^2$ to $\SU(2)$]\label{lem:sp4:Ttheta}
For every complex Banach space $X$ and every $\theta\in\R$,
\[
\norm{\widetilde T_\theta-\widetilde T_{\pi/4}}_{B(L^2(\SU(2);X))}
=\norm{T_{\cos(2\theta)}-T_0}_{B(L^2(S^2;X))},
\]
and $\widetilde T_{-\theta}=\widetilde T_\theta$. Consequently, for every
$X\in\Dcl(C,\eta,\alpha_1)$ and all $\theta\in\R$, with $s_1=\alpha_1$,
$s_2=\eta$, $C_1=2^{s_1}C$ and $C_2=C$,
\begin{equation}\label{eq:sp4:compact}
\norm{\widetilde T_\theta-\widetilde T_{\pi/4}}_{B(L^2(\SU(2);X))}\le C_1\abs{\theta-\tfrac\pi4}^{s_1},\qquad
\norm{S_{\pm\theta}-S_{\pm\pi/2}}_{B(L^2(\SU(2);X))}\le C_2\abs{\theta-\tfrac\pi2}^{s_2}.
\end{equation}
\end{lemma}

\begin{proof}
Identify $\mathfrak{su}(2)$ with $\R^3$ via the orthonormal basis
$e_1=\bigl(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\bigr)$,
$e_2=\bigl(\begin{smallmatrix}0&-i\\-i&0\end{smallmatrix}\bigr)$,
$e_3=\bigl(\begin{smallmatrix}-i&0\\0&i\end{smallmatrix}\bigr)$. A direct
computation of $u e_j u^*$ for
$u=\bigl(\begin{smallmatrix}a&b\\-\bar b&\bar a\end{smallmatrix}\bigr)\in\SU(2)$
gives the surjective homomorphism $\operatorname{Ad}:\SU(2)\to\SO(3)$ with
kernel $\{\pm I_2\}$,
\begin{equation}\label{eq:sp4:Ad}
\operatorname{Ad}\begin{pmatrix}a&b\\-\bar b&\bar a\end{pmatrix}
=\begin{pmatrix}
\operatorname{Re}(a^2+b^2)&\operatorname{Im}(b^2-a^2)&2\operatorname{Im}(ab)\\
\operatorname{Im}(a^2+b^2)&\operatorname{Re}(a^2-b^2)&-2\operatorname{Re}(ab)\\
2\operatorname{Im}(a\bar b)&2\operatorname{Re}(a\bar b)&\abs a^2-\abs b^2
\end{pmatrix}.
\end{equation}
In particular,
\[
\operatorname{Ad}(r_\alpha)=\begin{pmatrix}1&0&0\\0&\cos 2\alpha&\sin 2\alpha\\0&-\sin 2\alpha&\cos 2\alpha\end{pmatrix},
\qquad
\operatorname{Ad}(d_\theta)e_1=(\cos 2\theta,\sin 2\theta,0)^T.
\]
Hence $\operatorname{Ad}(R)$ is the stabilizer of $e_1\in S^2$, and
$(Uf)(u):=f(\operatorname{Ad}(u)^{-1}e_1)$ defines a linear isometry
$U:L^2(S^2;X)\xrightarrow{\sim}\operatorname{Ran}(P)=L^2(R\backslash\SU(2);X)$.
For $f\in L^2(S^2;X)$,
\[
(\widetilde T_\theta Uf)(u)=\int_R f\bigl(\operatorname{Ad}(u)^{-1}\operatorname{Ad}(r)\operatorname{Ad}(d_\theta)e_1\bigr)\,dr
=(T_{\cos(2\theta)}f)\bigl(\operatorname{Ad}(u)^{-1}e_1\bigr)=(UT_{\cos(2\theta)}f)(u),
\]
because $\operatorname{Ad}(R)\operatorname{Ad}(d_\theta)e_1$ is the latitude
circle $\{z\in S^2:\ip z{e_1}=\cos(2\theta)\}$ with uniform measure. Since $P$
has norm $1$ and $U$ is isometric onto $\operatorname{Ran}(P)$,
$\widetilde T_\theta-\widetilde T_{\pi/4}=U(T_{\cos(2\theta)}-T_0)U^{-1}P$ has
the same norm as $T_{\cos(2\theta)}-T_0$. Since $\cos(-2\theta)=\cos(2\theta)$
we have $\widetilde T_{-\theta}=\widetilde T_\theta$, and since
$\abs{\cos(2\theta)}=\abs{\sin(2(\theta-\frac\pi4))}\le2\abs{\theta-\frac\pi4}$,
\eqref{eq:sp4:compact} follows from Definition~\ref{def:D}.
\end{proof}

The next proposition replaces \cite[Propositions~3.3 and~3.4]{dLdlS15} (and
their reliance on \cite[Proposition~2.8]{dlS16}) with a short self-contained
argument using Gaussian-norm Fell absorption, giving explicit constants and
covering simultaneously both left regular coefficients and reflected
coefficients.

\begin{proposition}[equivariant $\SU(2)$ bounds]\label{prop:sp4:equivariant}
Let $Y\in\Dcl(C,\eta,\alpha_1)$, with $s_1,s_2,C_1,C_2$ as in
Lemma~\ref{lem:sp4:Ttheta}. Let $F\in L^2(\SU(2);Y)$ and
$\Lambda\in L^2(\SU(2);Y)^*$, and suppose $\varphi:\SU(2)\to\C$ is given by
$\varphi(h)=\Lambda\bigl((\lambda(h)\otimes\Id_Y)F\bigr)$ or by
$\varphi(h)=\Lambda\bigl((\lambda(h^{-1})\otimes\Id_Y)F\bigr)$.
\begin{enumerate}
\item[(i)] If $m\in\Z$ and $\varphi(r_\alpha hr_\beta)=e^{im\alpha}\varphi(h)$ for all
$h\in\SU(2)$ and $\alpha,\beta\in\R$, then for all $\theta\in[0,\frac\pi2]$,
\[
\abs{\varphi(d_\theta)-\varphi(d_{\pi/4})}\le\bigl(2^{\abs m/4}C_1+\abs m\bigr)\,\abs{\theta-\tfrac\pi4}^{s_1}\,\norm F\,\norm\Lambda.
\]
\item[(ii)] If $m\in\Z$ and $\varphi(d_\alpha hd_{-\alpha})=e^{im\alpha}\varphi(h)$ for all
$h\in\SU(2)$ and $\alpha\in\R$, then for all $\theta\in\R$,
\[
\abs{\varphi(u_\theta)-\varphi(u_{\pi/2})}\le 2^{\abs m/4}C_2\,\abs{\theta-\tfrac\pi2}^{s_2}\,\norm F\,\norm\Lambda.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
We first record the Fell absorption bound for a product of $\varphi$ with a
matrix coefficient $\psi(h)=\ip{\sigma(h)\xi_0}{\eta_0}_W$ of a
finite-dimensional unitary representation $(\sigma,W)$ of $\SU(2)$ (inner
product linear in the first variable). Let $\mu,\mu'$ be Borel probability
measures on $\SU(2)$, and set $\widetilde\varphi(h)=\psi(h)\varphi(h)$.
\begin{itemize}
\item Suppose $\varphi(h)=\Lambda\bigl((\lambda(h)\otimes\Id_Y)F\bigr)$. Let
$(w_r)_{r=1}^N$ be an orthonormal basis of $W$, and let $(\gamma_1,\dots,\gamma_N)$
be i.i.d.\ standard complex Gaussian random variables on a probability space
$(\Omega,\mathbb P)$ (so $\mathbb E[\gamma_r]=0$,
$\mathbb E[\gamma_r\overline{\gamma_s}]=\delta_{rs}$, and
$\mathbb E[\gamma_r\gamma_s]=0$). Equip $W\otimes Y$ with the Gaussian norm
\[
\Bigl\|\sum_{r=1}^N w_r\otimes y_r\Bigr\|_{W\otimes_\gamma Y}
:=\Bigl(\mathbb E\Bigl\|\sum_{r=1}^N\gamma_r y_r\Bigr\|_Y^2\Bigr)^{1/2}.
\]
The map $J:\sum_{r=1}^N w_r\otimes y_r\mapsto\sum_{r=1}^N\gamma_r y_r$ embeds
$W\otimes_\gamma Y$ isometrically onto a closed linear subspace of
$L^2(\Omega;Y)$ (indeed $y_s=\mathbb E[\overline{\gamma_s}J(u)]$ gives
$\norm{y_s}_Y\le\norm{J(u)}_{L^2(\Omega;Y)}$ while
$\norm{J(u)}_{L^2(\Omega;Y)}\le\sum_r\norm{y_r}_Y$). For any unitary operator
$U\in\mathrm{U}(W)$ with $Uw_r=\sum_{s=1}^Nu_{sr}w_s$, we have
$J\bigl((U\otimes\Id_Y)(\sum_r w_r\otimes y_r)\bigr)=\sum_r\widetilde\gamma_r y_r$
where $\widetilde\gamma_r=\sum_su_{sr}\gamma_s$ has the same circularly
symmetric standard complex Gaussian distribution as $(\gamma_r)$; hence
$U\otimes\Id_Y$ is an exact isometry of $W\otimes_\gamma Y$ (and the norm does
not depend on the orthonormal basis). Consequently, the Fell map
$(U_{\mathrm{Fell}}\Psi)(g)=(\sigma(g^{-1})\otimes\Id_Y)(\Psi(g))$ is a linear
isometry of $L^2(\SU(2);W\otimes_\gamma Y)$ onto itself intertwining
$\sigma(h)\otimes\lambda(h)$ with $\lambda(h)\otimes\Id_{W\otimes_\gamma Y}$.

For $\xi_0=\sum_{r=1}^N\alpha_r w_r\in W$, we have
$\mathbb E\abs{\sum_r\alpha_r\gamma_r}^2=\norm{\xi_0}_W^2$, so Fubini yields
\[
\norm{\xi_0\otimes F}_{L^2(\SU(2);W\otimes_\gamma Y)}=\norm{\xi_0}_W\norm F_{L^2(\SU(2);Y)}.
\]
For $\eta_0\in W$, set $\beta_r=\ip{w_r}{\eta_0}_W$ and
$Z=\sum_{r=1}^N\beta_r\overline{\gamma_r}\in L^2(\Omega)$, so that
$\mathbb E[Z\gamma_s]=\beta_s=\ip{w_s}{\eta_0}_W$ and
$\mathbb E\abs Z^2=\norm{\eta_0}_W^2$. Then for every
$\Psi=\sum_{s=1}^N w_s\otimes f_s\in L^2(\SU(2);W\otimes_\gamma Y)$,
\[
(\eta_0\otimes\Lambda)(\Psi)
:=\sum_{s=1}^N\ip{w_s}{\eta_0}_W\Lambda(f_s)
=\mathbb E\Bigl[Z\,\Lambda\Bigl(\sum_{s=1}^N\gamma_s f_s\Bigr)\Bigr],
\]
so Cauchy--Schwarz in $L^2(\Omega)$ and Fubini yield
\[
\abs{(\eta_0\otimes\Lambda)(\Psi)}
\le\norm{\eta_0}_W\norm\Lambda\norm\Psi_{L^2(\SU(2);W\otimes_\gamma Y)}.
\]
Finally, via $J$ and Fubini, $L^2(\SU(2);W\otimes_\gamma Y)$ embeds
isometrically as a closed $\lambda$-invariant subspace of
$L^2(\SU(2);L^2(\Omega;Y))\cong L^2(\Omega;L^2(\SU(2);Y))$, on which
$\lambda(\mu-\mu')\otimes\Id$ acts fiberwise in $\omega\in\Omega$, giving
$\norm{\lambda(\mu-\mu')\otimes\Id_{W\otimes_\gamma Y}}\le\norm{\lambda(\mu-\mu')\otimes\Id_Y}_{B(L^2(\SU(2);Y))}$.
Evaluating $(\eta_0\otimes\Lambda)\bigl(\int(\sigma(h)\otimes\lambda(h))(\xi_0\otimes F)\,d(\mu-\mu')(h)\bigr)$
and using the isometry $U_{\mathrm{Fell}}$ yields
\begin{equation}\label{eq:sp4:fell}
\left\lvert\int_{\SU(2)}\widetilde\varphi(h)\,d(\mu-\mu')(h)\right\rvert
\le\norm{\xi_0}_W\norm{\eta_0}_W\norm F\norm\Lambda\,
\norm{\lambda(\mu-\mu')\otimes\Id_Y}_{B(L^2(\SU(2);Y))}.
\end{equation}
\item If $\varphi(h)=\Lambda\bigl((\lambda(h^{-1})\otimes\Id_Y)F\bigr)$, pass
to the conjugate unitary representation $\bar\sigma$ on $\overline W$: then
$\psi(h)=\ip{\xi_0}{\sigma(h^{-1})\eta_0}_W=\ip{\bar\sigma(h^{-1})\bar\eta_0}{\bar\xi_0}_{\overline W}$.
Changing variables $k=h^{-1}$ turns $\int\widetilde\varphi\,d(\mu-\mu')$ into
$\int\ip{\bar\sigma(k)\bar\eta_0}{\bar\xi_0}_{\overline W}\Lambda((\lambda(k)\otimes\Id_Y)F)\,d(\check\mu-\check\mu')(k)$,
so the same Gaussian Fell absorption argument yields \eqref{eq:sp4:fell} with
$\mu-\mu'$ replaced by $\check\mu-\check\mu'$.
\end{itemize}

\emph{Proof of \textup{(i)}.} If $m$ is odd, taking $\alpha=\beta=\pi$ and
using $r_\pi=-I_2\in Z(\SU(2))$ gives $\varphi(h)=-\varphi(h)$, so
$\varphi\equiv0$. Assume $m=2k$ is even. Let
$v(h)=(v_1(h),v_2(h),v_3(h))^T=\operatorname{Ad}(h)e_1\in\R^3$ be the first
column of \eqref{eq:sp4:Ad}. Because $\operatorname{Ad}(r_\beta)e_1=e_1$, we
have $v(r_\alpha hr_\beta)=\operatorname{Ad}(r_\alpha)v(h)$, and the explicit
matrix of $\operatorname{Ad}(r_\alpha)$ yields
\[
(v_2\pm iv_3)(r_\alpha hr_\beta)=e^{\mp 2i\alpha}(v_2\pm iv_3)(h).
\]
Set $u_\pm=e_2\mp ie_3\in\C^3$ ($\norm{u_\pm}=\sqrt2$), so
$v_2(h)\pm iv_3(h)=\ip{\operatorname{Ad}(h)e_1}{u_\pm}_{\C^3}$, and define
\[
p_m(h)=\begin{cases}
(v_2(h)+iv_3(h))^k=\ip{\operatorname{Ad}^{\otimes k}(h)e_1^{\otimes k}}{u_+^{\otimes k}}&k\ge0,\\
(v_2(h)-iv_3(h))^{\abs k}=\ip{\operatorname{Ad}^{\otimes\abs k}(h)e_1^{\otimes\abs k}}{u_-^{\otimes\abs k}}&k<0.
\end{cases}
\]
Then $p_m$ is a matrix coefficient of $\sigma=\operatorname{Ad}^{\otimes\abs k}$
with $\norm{\xi_0}\norm{\eta_0}=2^{\abs k/2}=2^{\abs m/4}$, satisfies
$p_m(r_\alpha hr_\beta)=e^{-im\alpha}p_m(h)$, and by \eqref{eq:sp4:Ad} has
$p_m(d_\theta)=(\sin 2\theta)^{\abs k}$ (with $p_m(d_{\pi/4})=1$). Hence
$\widetilde\varphi=p_m\varphi$ is $R$-biinvariant. Applying \eqref{eq:sp4:fell}
with $\mu=\lambda_R\ast\delta_{d_\theta}\ast\lambda_R$ and
$\mu'=\lambda_R\ast\delta_{d_{\pi/4}}\ast\lambda_R$ (noting
$\check\mu=\lambda_R\ast\delta_{d_{-\theta}}\ast\lambda_R$ gives the same
operator $\widetilde T_{-\theta}=\widetilde T_\theta$) and
\eqref{eq:sp4:compact} yields
\[
\abs{\widetilde\varphi(d_\theta)-\widetilde\varphi(d_{\pi/4})}
\le 2^{\abs m/4}C_1\abs{\theta-\tfrac\pi4}^{s_1}\norm F\norm\Lambda.
\]
For $\theta\in[0,\frac\pi2]$, $0\le\sin 2\theta\le1$ and
$\abs{\theta-\frac\pi4}\le\frac\pi4<1$, so
\[
0\le1-(\sin 2\theta)^{\abs k}\le\abs k(1-\sin 2\theta)
=2\abs k\sin^2\bigl(\theta-\tfrac\pi4\bigr)\le\abs m\abs{\theta-\tfrac\pi4}^2
\le\abs m\abs{\theta-\tfrac\pi4}^{s_1},
\]
using $s_1\le1$. Since
$\varphi(d_\theta)-\varphi(d_{\pi/4})=(\widetilde\varphi(d_\theta)-\widetilde\varphi(d_{\pi/4}))+(1-(\sin 2\theta)^{\abs k})\varphi(d_\theta)$
and $\abs{\varphi(d_\theta)}\le\norm F\norm\Lambda$, (i) follows.

\emph{Proof of \textup{(ii)}.} If $m$ is odd, $\alpha=\pi$ gives
$\varphi\equiv0$. Assume $m=2k$ is even. For
$h=\bigl(\begin{smallmatrix}a&b\\-\bar b&\bar a\end{smallmatrix}\bigr)\in\SU(2)$,
the $(1,2)$ and $(2,1)$ entries of $d_\alpha hd_{-\alpha}$ are $e^{2i\alpha}b$
and $-e^{-2i\alpha}\bar b$, and for every $\theta\in\R$ we have
$b(u_\theta)=-2^{-1/2}$ and $-\bar b(u_\theta)=2^{-1/2}$. With the standard
unitary representation $\rho_{\mathrm{std}}$ of $\SU(2)$ on $\C^2$,
$b(h)=\ip{\rho_{\mathrm{std}}(h)e_2}{e_1}$ and
$-\bar b(h)=\ip{\rho_{\mathrm{std}}(h)e_1}{e_2}$. Put
\[
q_m(h)=\begin{cases}
2^{k/2}\ip{\rho_{\mathrm{std}}^{\otimes k}(h)e_1^{\otimes k}}{e_2^{\otimes k}}=(-\sqrt2\,\overline{b(h)})^k&k\ge0,\\
(-1)^{\abs k}2^{\abs k/2}\ip{\rho_{\mathrm{std}}^{\otimes\abs k}(h)e_2^{\otimes\abs k}}{e_1^{\otimes\abs k}}=(-\sqrt2\,b(h))^{\abs k}&k<0.
\end{cases}
\]
Then $\norm{\xi_0}\norm{\eta_0}=2^{\abs m/4}$ and
$q_m(d_\alpha u_\theta d_{-\alpha})=e^{-im\alpha}$ identically for all
$\theta,\alpha\in\R$. Therefore $\widetilde\varphi=q_m\varphi$ satisfies
$\widetilde\varphi(d_\alpha u_\theta d_{-\alpha})=\varphi(u_\theta)$ for all
$\theta,\alpha$, and averaging over $\alpha\in[0,2\pi]$ gives
$\varphi(u_\theta)-\varphi(u_{\pi/2})=\int\widetilde\varphi\,d(\mu_\theta-\mu_{\pi/2})$.
Recall from the proof of Lemma~\ref{lem:D}(ii) that
$\check\mu_\theta=\mu_{-\theta}$. Applying \eqref{eq:sp4:fell} and
\eqref{eq:sp4:compact} gives (ii).
\end{proof}

We now record the two-step pseudometric lemma on $\widetilde G=\widetilde{\Sp}_4(\R)$,
corresponding to \cite[Lemma~3.1 and Remark~3.2]{dlS19}. Let
$\mathcal P_c(\widetilde G)$ denote the space of compactly supported Borel
probability measures on $\widetilde G$. We write $m_1m_2$ for the convolution
$m_1\ast m_2$.

\begin{lemma}[two-step pseudometric on $\mathcal P_c(\widetilde G)$]\label{lem:sp4:metric}
Let $(X_0,X_1,X_2,\pi_0,\pi_1)$ be a two-step representation of
$\widetilde G=\widetilde{\Sp}_4(\R)$ satisfying
$\norm{\pi_i(g)}\le Le^{s\ell_0(g)}$ for all $g\in\widetilde G$ and $i=0,1$,
where $\ell_0$ is the $\widetilde H$-biinvariant length function of
Proposition~\ref{prop:sp4:cover}(v). Define
$d(m,m')=\norm{\pi(m)-\pi(m')}_{B(X_0,X_2)}$ on $\mathcal P_c(\widetilde G)$.
Then:
\begin{enumerate}
\item[(1)] $d$ is an integrally convex pseudometric on $\mathcal P_c(\widetilde G)$:
for every Borel probability measure $\nu$ on a compact Hausdorff space $T$ and
every pair of weak-$*$ continuous maps $t\mapsto m_t,m'_t$ from $T$ into
measures supported in a fixed compact set $Q\subset\widetilde G$,
\[
d\Bigl(\int_T m_t\,d\nu(t),\,\int_T m'_t\,d\nu(t)\Bigr)\le\int_T d(m_t,m'_t)\,d\nu(t).
\]
\item[(2)] $d$ is weak-$*$ lower-semicontinuous on measures supported in any
fixed compact set $Q\subset\widetilde G$.
\item[(3)] For all Borel probability measures $\mu,\mu'$ on $\widetilde H$ and
all $g_1,g_2\in\widetilde G$,
\[
d(\delta_{g_1}\mu\delta_{g_2},\,\delta_{g_1}\mu'\delta_{g_2})
\le L^2e^{s(\ell_0(g_1)+\ell_0(g_2))}\,\norm{\lambda(\mu-\mu')\otimes\Id_{X_1}}_{B(L^2(\widetilde H;X_1))}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Property (2) is immediate from the strong continuity of $\pi$ (see
\cite[Lemmas~2.1 and~3.1]{dlS19}). In (1), $t\mapsto d(m_t,m'_t)$ is
lower-semicontinuous by (2), hence Borel measurable, and testing against unit
vectors $x\in X_0$, $y\in X_2^*$ gives
$\abs{\ip{y}{\pi(\int_T(m_t-m'_t)\,d\nu(t))x}}\le\int_T\abs{\ip{y}{\pi(m_t-m'_t)x}}\,d\nu(t)\le\int_T d(m_t,m'_t)\,d\nu(t)$.
For (3), let $x\in X_0$ and $y\in X_2^*$
have norm at most $1$. Define $F\in C(\widetilde H;X_1)\subset L^2(\widetilde H;X_1)$
by $F(h)=\pi_0(h^{-1}g_2)x$. Since $\ell_0$ is $\widetilde H$-biinvariant,
$\norm{F(h)}_{X_1}\le Le^{s\ell_0(g_2)}$ for all $h$, so
$\norm F_{L^2(\widetilde H;X_1)}\le Le^{s\ell_0(g_2)}$. Next define a linear
functional $\Lambda$ on $L^2(\widetilde H;X_1)$ by
\[
\Lambda(\Psi)=\int_{\widetilde H}\ip{y}{\pi_1(g_1h)\Psi(h)}\,dh\qquad(\Psi\in L^2(\widetilde H;X_1)).
\]
For $\Psi\in C(\widetilde H;X_1)$, the strong continuity of $\pi_1$ and the
uniform bound $\norm{\pi_1(g_1h)}\le Le^{s\ell_0(g_1)}$ imply that
$h\mapsto\pi_1(g_1h)\Psi(h)$ is continuous; by $L^2$ approximation,
$h\mapsto\ip{y}{\pi_1(g_1h)\Psi(h)}$ is measurable for every
$\Psi\in L^2(\widetilde H;X_1)$, and Cauchy--Schwarz gives
$\abs{\Lambda(\Psi)}\le Le^{s\ell_0(g_1)}\norm\Psi_{L^2(\widetilde H;X_1)}$
(no Radon--Nikodym property on $X_1$ is needed). By Fubini's theorem and the
two-step relation $\pi_1(g_1h_1)\pi_0(h_1^{-1}h_2g_2)=\pi(g_1h_2g_2)$,
\[
\Lambda\bigl((\lambda(\mu)\otimes\Id_{X_1})F\bigr)
=\iint_{\widetilde H\times\widetilde H}\ip{y}{\pi_1(g_1h_1)\pi_0(h_1^{-1}h_2g_2)x}\,d\mu(h_2)\,dh_1
=\ip{y}{\pi(\delta_{g_1}\mu\delta_{g_2})x}.
\]
Subtracting the identity for $\mu'$ and taking the supremum over
$\norm x,\norm y\le1$ gives (3).
\end{proof}

\subsection{Explicit Cartan decompositions in \texorpdfstring{$\widetilde{\Sp}_4(\R)$}{Sp4~(R)}}

We give self-contained proofs of the two Cartan decomposition identities of
\cite[Propositions~4.6, 4.7, 5.2, 5.3]{dLdlS15}, checking every sign and
boundary case.

\begin{lemma}[$2\times2$ singular value identities]\label{lem:sp4:2x2}
\textup{(i)} Let $a,d\ge0$ and $c\in\R$. Then
$\bigl(\begin{smallmatrix}a&-c\\c&d\end{smallmatrix}\bigr)=r_\phi\operatorname{diag}(\lambda,\mu)r_\phi$,
where $\phi\in[-\frac\pi4,\frac\pi4]$ and $\lambda,\mu\ge0$ satisfy
\[
\lambda\mu=ad+c^2,\qquad \lambda-\mu=a-d,\qquad
(\lambda+\mu)(\cos 2\phi,\sin 2\phi)=(a+d,2c),
\]
so $\tan(2\phi)=2c/(a+d)$ when $a+d>0$ (and $\phi=\pm\frac\pi4$ when $a=d=0$,
$\pm c>0$). Moreover $a\ge d$ implies $\lambda\ge\mu\ge0$.

\textup{(ii)} For all $\alpha>0$ and $\theta\in[-\frac\pi2,\frac\pi2]$,
$\operatorname{diag}(e^\alpha,e^{-\alpha})r_\theta\operatorname{diag}(e^\alpha,e^{-\alpha})
=r_\phi\operatorname{diag}(e^\beta,e^{-\beta})r_\phi$,
where $\beta\ge0$ and $\phi\in[-\frac\pi4,\frac\pi4]$ are uniquely characterized
by
\[
\sinh\beta=\sinh(2\alpha)\cos\theta,\qquad
\tan(2\phi)=\frac{\tan\theta}{\cosh(2\alpha)}
\]
(with $\phi=\pm\frac\pi4$ when $\theta=\pm\frac\pi2$).
\end{lemma}

\begin{proof}
Expanding $r_\phi\operatorname{diag}(\lambda,\mu)r_\phi$ gives
\[
\frac12\begin{pmatrix}(\lambda-\mu)+(\lambda+\mu)\cos 2\phi&-(\lambda+\mu)\sin 2\phi\\
(\lambda+\mu)\sin 2\phi&-(\lambda-\mu)+(\lambda+\mu)\cos 2\phi\end{pmatrix}.
\]
Setting $\lambda+\mu=\sqrt{(a+d)^2+4c^2}=\sqrt{(a-d)^2+4(ad+c^2)}\ge\abs{a-d}$
and choosing $\phi\in[-\frac\pi4,\frac\pi4]$ so that
$(\cos 2\phi,\sin 2\phi)=(a+d,2c)/(\lambda+\mu)$ (with $\phi=0$ if $a=d=c=0$)
produces $\lambda,\mu\ge0$ with $\lambda-\mu=a-d$ and $\lambda\mu=ad+c^2$,
proving (i). Part (ii) is the special case $a=e^{2\alpha}\cos\theta\ge0$,
$d=e^{-2\alpha}\cos\theta\ge0$, $c=\sin\theta$, where $\lambda\mu=\cos^2\theta+\sin^2\theta=1$
so $(\lambda,\mu)=(e^\beta,e^{-\beta})$ with $\beta\ge0$.
\end{proof}

For $\theta,\theta'\in\R$, lift $w_{\theta,\theta'}$ to $\widetilde K$ by
\[
\widetilde w_{\theta,\theta'}=\widetilde{\exp}\Bigl(\iota\begin{pmatrix}i\theta&0\\0&i\theta'\end{pmatrix}\Bigr)
=\widetilde v_{(\theta+\theta')/2}\,\widetilde\iota(d_{(\theta-\theta')/2}).
\]
(Note that $\iota(\operatorname{diag}(i\theta,i\theta'))=\frac{\theta+\theta'}2J_0+\frac{\theta-\theta'}2\iota(\operatorname{diag}(i,-i))$,
and the two summands commute.)

\begin{proposition}[first Cartan identity in $\widetilde{\Sp}_4(\R)$]\label{prop:sp4:KAK1}
For all $\alpha>0$ and $\theta\in[0,\frac\pi2]$,
\begin{align*}
\widetilde D(\alpha,\alpha)\,\widetilde w_{\theta,\frac\pi2-\theta}\,\widetilde D(\alpha,\alpha)
&=\widetilde w_{\phi,\phi'}\,\widetilde D(\beta,\gamma)\,\widetilde w_{\phi,\phi'},\\
\widetilde D(\alpha,\alpha)\,\widetilde w_{-\theta,\theta-\frac\pi2}\,\widetilde D(\alpha,\alpha)
&=\widetilde w_{-\phi,-\phi'}\,\widetilde D(\beta,\gamma)\,\widetilde w_{-\phi,-\phi'},
\end{align*}
where $\beta,\gamma\ge0$ and $\phi,\phi'\in[0,\frac\pi4]$ are uniquely
determined by
\begin{equation}\label{eq:sp4:KAK1}
\begin{aligned}
\sinh\beta&=\sinh(2\alpha)\cos\theta,&
\sinh\gamma&=\sinh(2\alpha)\sin\theta,\\
\tan(2\phi)&=\frac{\tan\theta}{\cosh(2\alpha)},&
\tan(2\phi')&=\frac1{\tan\theta\cosh(2\alpha)}.
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
In $\Sp_4(\R)$, every matrix in the statement preserves the two orthogonal
symplectic planes $\R e_1\oplus\R e_3$ and $\R e_2\oplus\R e_4$, acting on them
as the long-root $\SL_2(\R)$ matrices of Lemma~\ref{lem:sp4:2x2}(ii) with
angles $\theta$ and $\frac\pi2-\theta$ (respectively $-\theta$ and
$\theta-\frac\pi2$). Hence both identities hold after projecting to $\Sp_4(\R)$.
For fixed $\theta\in[0,\frac\pi2]$, both sides depend continuously on
$\alpha\ge0$ in $\widetilde{\Sp}_4(\R)$; at $\alpha=0$ we have $\beta=\gamma=0$,
$2\phi=\theta$, $2\phi'=\frac\pi2-\theta$, so both sides equal
$\widetilde w_{\theta,\frac\pi2-\theta}$ (respectively
$\widetilde w_{-\theta,\theta-\frac\pi2}$). Since $\sigma:\widetilde G\to G$
is a covering map, equality holds in $\widetilde G$ for all $\alpha\ge0$.
\end{proof}

\begin{proposition}[second Cartan identity in $\widetilde{\Sp}_4(\R)$]\label{prop:sp4:KAK2}
For all $\alpha>0$ and $\theta\in[-\frac\pi2,\frac\pi2]$,
\[
\widetilde D(\alpha,0)\,\widetilde\iota(u_\theta)\,\widetilde D(\alpha,0)
=\widetilde\iota(r_\phi)\,\widetilde w_{\omega_1,\omega_2}\,\widetilde D(\beta,\gamma)\,
\widetilde w_{\omega_1,\omega_2}\,\widetilde\iota(r_\phi),
\]
where $\beta\ge\gamma\ge0$, $\phi\in(0,\frac\pi4]$, and
$\omega_1,\omega_2\in[-\frac\pi8,\frac\pi8]$ are uniquely determined by
\begin{gather}
\sinh\beta\sinh\gamma=\tfrac12\sinh^2\alpha,\qquad
\sinh\beta-\sinh\gamma=\tfrac1{\sqrt2}\sinh(2\alpha)\cos\theta,\label{eq:sp4:KAK2a}\\
\tan(2\phi)=\frac1{\cosh\alpha\cos\theta},\qquad
\sin(2\omega_1)\cosh\beta=\frac{\sin\theta}{\sqrt2}=-\sin(2\omega_2)\cosh\gamma.\label{eq:sp4:KAK2b}
\end{gather}
\end{proposition}

\begin{proof}
We first prove the identity in $\Sp_4(\R)$ for $\theta\in(-\frac\pi2,\frac\pi2)$;
the endpoints $|\theta|=\frac\pi2$ follow by continuity. Put
$X=D(\alpha,0)\iota(u_\theta)D(\alpha,0)$ and write $X=kD(\beta,\gamma)k'$
with $k,k'\in K$ and $\beta\ge\gamma\ge0$. Using $(X^{-1})^T=-JXJ$, direct
multiplication of the $4\times4$ matrices gives
\[
\frac{X-(X^{-1})^T}2=\frac1{\sqrt2}\begin{pmatrix}Y&0\\0&-Y\end{pmatrix},\qquad
Y=\begin{pmatrix}\sinh(2\alpha)\cos\theta&-\sinh\alpha\\\sinh\alpha&0\end{pmatrix}.
\]
Applying Lemma~\ref{lem:sp4:2x2}(i) to $Y$ yields
$Y=r_\phi\operatorname{diag}(\lambda,\mu)r_\phi$ with $\lambda>\mu>0$ and
$\phi\in(0,\frac\pi4)$ satisfying $\lambda\mu=\sinh^2\alpha$,
$\lambda-\mu=\sinh(2\alpha)\cos\theta$, and $\tan(2\phi)=(\cosh\alpha\cos\theta)^{-1}$.
With $k_0=\iota(r_\phi)\in K$ and
$\Delta=\operatorname{diag}(\sinh\beta,\sinh\gamma,-\sinh\beta,-\sinh\gamma)$,
comparing the singular values of $\frac12(X-(X^{-1})^T)=k\Delta k'$ with
$2^{-1/2}k_0\operatorname{diag}(\lambda,\mu,-\lambda,-\mu)k_0$ yields
$\sinh\beta=\lambda/\sqrt2$, $\sinh\gamma=\mu/\sqrt2$, giving
\eqref{eq:sp4:KAK2a} and $\beta>\gamma>0$, as well as
$k_0\Delta k_0=k\Delta k'$. Taking $MM^T$ shows that $k_0^{-1}k\in\iota(\mathrm{U}(2))$
commutes with $\Delta^2=\iota(\operatorname{diag}(\sinh^2\beta,\sinh^2\gamma))$.
Since $\sinh^2\beta>\sinh^2\gamma$, $\iota^{-1}(k_0^{-1}k)$ is diagonal, so
$k=k_0w_{\omega_1,\omega_2}$ for some $\omega_1,\omega_2\in\R$. Substituting
into $k_0\Delta k_0=k\Delta k'$ and checking on $\R e_1\oplus\R e_3$ and
$\R e_2\oplus\R e_4$ that $\Delta^{-1}w_{\omega_1,\omega_2}^{-1}\Delta=w_{\omega_1,\omega_2}$
gives $k'=w_{\omega_1,\omega_2}k_0$.

Now examine the lower-left $2\times2$ block of
$X=k_0w_{\omega_1,\omega_2}D(\beta,\gamma)w_{\omega_1,\omega_2}k_0$:
\[
\frac{\sin\theta}{\sqrt2}\begin{pmatrix}1&0\\0&-1\end{pmatrix}
=r_\phi\begin{pmatrix}\sin(2\omega_1)\cosh\beta&0\\0&\sin(2\omega_2)\cosh\gamma\end{pmatrix}r_\phi.
\]
Expanding the right-hand side as in Lemma~\ref{lem:sp4:2x2} (and using
$r_\phi\operatorname{diag}(1,-1)r_\phi=\operatorname{diag}(1,-1)$) gives the
second equation in \eqref{eq:sp4:KAK2b}. In particular,
$\abs{\sin(2\omega_j)}\le2^{-1/2}$, so $\cos^2(2\omega_j)\ge\frac12$. On the
other hand, the $(1,1)$ and $(2,2)$ entries of
$M(\theta):=k_0^{-1}Xk_0^{-1}=w_{\omega_1,\omega_2}D(\beta,\gamma)w_{\omega_1,\omega_2}$
are $\sinh\beta+\cosh\beta\cos(2\omega_1)$ and
$\sinh\gamma+\cosh\gamma\cos(2\omega_2)$, so $\cos(2\omega_1)$ and
$\cos(2\omega_2)$ depend continuously on $\theta\in(-\frac\pi2,\frac\pi2)$. At
$\theta=0$, the upper-left $2\times2$ block of $\frac12(X+(X^{-1})^T)$ is
$2^{-1/2}\bigl(\begin{smallmatrix}\cosh(2\alpha)&-\cosh\alpha\\\cosh\alpha&1\end{smallmatrix}\bigr)$,
which has $2c/(a+d)=2\cosh\alpha/(\cosh(2\alpha)+1)=(\cosh\alpha)^{-1}=\tan(2\phi)$;
by Lemma~\ref{lem:sp4:2x2}(i), conjugating by $r_{-\phi}$ on both sides yields
a positive diagonal matrix, so $\cos(2\omega_1)=\cos(2\omega_2)=+1$ at
$\theta=0$. By continuity, $\cos(2\omega_j)>0$ on $(-\frac\pi2,\frac\pi2)$.
Together with $\abs{\sin(2\omega_j)}\le2^{-1/2}$, this gives
$2\omega_j\in[-\frac\pi4,\frac\pi4]\pmod{2\pi}$; because shifting $\omega_1$ or
$\omega_2$ by $\pi$ leaves $w_{\omega_1,\omega_2}D(\beta,\gamma)w_{\omega_1,\omega_2}$
unchanged, there is a unique choice with $\omega_1,\omega_2\in[-\frac\pi8,\frac\pi8]$.

Finally, to lift the identity to $\widetilde{\Sp}_4(\R)$, fix
$\theta\in(-\frac\pi2,\frac\pi2)$ and let $\alpha\to0^+$. Then
$\beta,\gamma\to0$, $\tan(2\phi)\to(\cos\theta)^{-1}$,
$\sin(2\omega_1)\to2^{-1/2}\sin\theta$, and $\omega_2\to-\omega_1$, so
$\omega_1+\omega_2\to0$. In $\SU(2)$, direct multiplication gives
\[
r_\phi d_{2\omega_1}r_\phi=\begin{pmatrix}\cos(2\phi)\cos(2\omega_1)+i\sin(2\omega_1)&-\sin(2\phi)\cos(2\omega_1)\\
\sin(2\phi)\cos(2\omega_1)&\cos(2\phi)\cos(2\omega_1)-i\sin(2\omega_1)\end{pmatrix}=u_\theta
\]
since $\cos(2\omega_1)=2^{-1/2}\sqrt{1+\cos^2\theta}$ and
$(\cos 2\phi,\sin 2\phi)=(\cos\theta,1)/\sqrt{1+\cos^2\theta}$. At the
endpoints $\theta=\pm\frac\pi2$, we have $\phi=\frac\pi4$ and
$\sin(2\omega_1)=-\sin(2\omega_2)\to\pm2^{-1/2}$ as $\alpha\to0^+$, so
$\omega_1\to\pm\frac\pi8$, $\omega_2\to\mp\frac\pi8$, and the same formula
gives $r_{\pi/4}d_{\pm\pi/4}r_{\pi/4}=u_{\pm\pi/2}$. Thus for every
$\theta\in[-\frac\pi2,\frac\pi2]$, both sides of the lifted identity coincide
with $\widetilde\iota(u_\theta)$ at $\alpha=0$, depend continuously on
$\alpha\ge0$, and have the same image in $\Sp_4(\R)$; hence they coincide in
$\widetilde{\Sp}_4(\R)$ for all $\alpha>0$ and $\theta\in[-\frac\pi2,\frac\pi2]$.
\end{proof}

\subsection{Property \texorpdfstring{$(*_{\Dcl})$}{(*\_D)} for \texorpdfstring{$\widetilde{\Sp}_4(\R)$}{Sp4~(R)} and \texorpdfstring{$\Sp_4(\R)$}{Sp4(R)}}

Fix $C\ge1$, $\eta\in(0,1)$, $\alpha_1\in(0,\frac12]$ and put
$\Dcl=\Dcl(C,\eta,\alpha_1)$, with $s_1=\alpha_1\in(0,\frac12]$,
$s_2=\eta\in(0,1)$, $C_1=2^{s_1}C$, $C_2=C$ as in Lemma~\ref{lem:sp4:Ttheta}.
Consider the quadratic polynomial
\[
P_{s_1,s_2}(s)=s^2-(2s_1+s_2)s+s_1s_2,
\]
whose smaller root is
\[
s_-(s_1,s_2)=s_1+\frac{s_2}2-\sqrt{s_1^2+\frac{s_2^2}4}\in\bigl(0,\min\{s_1,s_2\}\bigr).
\]
Fix $s\in(0,s_-(s_1,s_2))$ and define
\begin{equation}\label{eq:sp4:params}
\lambda=\frac{s_1+s_2-s}{s_1}>1,\qquad
\tau_0=\frac{P_{s_1,s_2}(s)}{s_1+s_2-s}>0.
\end{equation}
A direct expansion checks the three basic relations:
\begin{equation}\label{eq:sp4:exponents}
\begin{aligned}
s\beta-s_1(\beta-\gamma)&\le-\tau_0\beta&&\text{whenever }\beta\ge\lambda\gamma\ge0,\\
s\beta-(s_2-s)\gamma&\le-\tau_0\beta&&\text{whenever }\lambda\gamma\ge\beta\ge\gamma\ge0,\\
s_1-s-\tau_0&=\frac{s_1^2}{s_1+s_2-s}>0.
\end{aligned}
\end{equation}

On $\mathcal P_c(\widetilde G)$ define the conjugation-averaging operator
(well defined because $\widetilde v_\pi\in Z(\widetilde G)$) and the averaged
measures
\[
\mathcal A(m)=\int_{\R/\pi\Z}\delta_{\widetilde v_t}\,m\,\delta_{\widetilde v_{-t}}\,\frac{dt}\pi,\qquad
c(g)=\mathcal A(\lambda_{\widetilde H}\delta_g\lambda_{\widetilde H})
=\lambda_{\widetilde H}\,\mathcal A(\delta_g)\,\lambda_{\widetilde H}\qquad(g\in\widetilde G),
\]
where $\lambda_{\widetilde H}$ denotes the probability Haar measure on
$\widetilde H$. Since $\widetilde v_t$ commutes with $\widetilde H$, we have
$c(\widetilde h_1\widetilde v_ug\widetilde v_{-u}\widetilde h_2)=c(g)$ for all
$\widetilde h_1,\widetilde h_2\in\widetilde H$ and $u\in\R$. By
Proposition~\ref{prop:sp4:cover}(iv), every $g\in\widetilde G$ with Cartan
parameters $(\beta,\gamma)$ satisfies
\begin{equation}\label{eq:sp4:cKAK}
c(g)=c\bigl(\widetilde v_{\Phi(g)}\widetilde D(\beta,\gamma)\bigr).
\end{equation}
Moreover, for all $g_1,g_2\in\widetilde G$, the change of variables
$\widetilde h=\widetilde h_2\widetilde h_3$, $u=t_2-t_1\pmod\pi$ gives the
exact convolution identity
\begin{equation}\label{eq:sp4:conv}
c(g_1)\,c(g_2)=\int_{\widetilde H\times(\R/\pi\Z)}c\bigl(g_1\widetilde h\widetilde v_ug_2\widetilde v_{-u}\bigr)\,d\widetilde h\,\frac{du}\pi.
\end{equation}
Finally, $\widetilde\iota(d_{\pi/2})\widetilde D(\beta,\gamma)\widetilde\iota(d_{-\pi/2})=\widetilde D(-\beta,-\gamma)=\widetilde D(\beta,\gamma)^{-1}$
(verified directly in $\Sp_4(\R)$ and lifted by continuity from $\beta=\gamma=0$),
so the reflection $\check c(\widetilde D(\beta,0))$ equals $c(\widetilde D(\beta,0))$;
in particular the probability measures
\begin{equation}\label{eq:sp4:mn}
m_n=\begin{cases}\lambda_{\widetilde H}&n=0,1,\\
c\bigl(\widetilde D(n-2,0)\bigr)&n\ge2\end{cases}
\end{equation}
are symmetric ($\check m_n=m_n$) and supported in
$\{g\in\widetilde G:\ell_0(g)\le n\}$ (since $\Phi=0$ on $\supp m_n$, so
$\ell_0(g)=(n-2)+\frac\pi2<n$ on $\supp m_n$ for $n\ge2$).

Throughout the remainder of this subsection, let $(X_0,X_1,X_2,\pi_0,\pi_1)$ be
a two-step representation of $\widetilde G$ with $X_1\in\Dcl(C,\eta,\alpha_1)$
and $\norm{\pi_i(g)}\le Le^{s\ell_0(g)}$ ($i=0,1$), and let $d$ be the
pseudometric of Lemma~\ref{lem:sp4:metric}. By Lemma~\ref{lem:sp4:metric}(1)--(3)
and the fact that $\ell_0(\widetilde v_tg)\le\ell_0(g)+\pi$ for
$t\in[-\frac\pi2,\frac\pi2]$, we have for all probability measures $\mu,\mu'$
on $\widetilde H$ and all $g_1,g_2\in\widetilde G$:
\begin{equation}\label{eq:sp4:Abound}
d\bigl(\mathcal A(\delta_{g_1}\mu\delta_{g_2}),\,\mathcal A(\delta_{g_1}\mu'\delta_{g_2})\bigr)
\le L^2e^{2\pi s}e^{s(\ell_0(g_1)+\ell_0(g_2))}\norm{\lambda(\mu-\mu')\otimes\Id_{X_1}}_{B(L^2(\widetilde H;X_1))}.
\end{equation}

\begin{lemma}[Move 1, phase shift, and Move 2 for $c(g)$]\label{lem:sp4:moves}
There is a constant $K_0>0$ depending only on $C,\eta,\alpha_1,s$ such that:
\begin{enumerate}
\item[(i)] For every $\beta\ge\gamma\ge0$ ($\beta>0$), with $\alpha>0$
defined by $\sinh^2(2\alpha)=\sinh^2\beta+\sinh^2\gamma$, there exists
$\rho\in[-\frac\pi4,\frac\pi4]$ such that for all $t\in\R$,
\[
d\bigl(c(\widetilde v_t\widetilde D(\beta,\gamma)),\,c(\widetilde v_{t+\rho}\widetilde D(2\alpha,0))\bigr)
\le K_0L^2e^{s\abs t+s\beta-s_1(\beta-\gamma)}.
\]
\item[(ii)] For every $\alpha\ge1$, $t\in\R$ and $\tau\in[-\frac\pi4,\frac\pi4]$,
\[
d\bigl(c(\widetilde v_t\widetilde D(2\alpha,0)),\,c(\widetilde v_{t+\tau}\widetilde D(2\alpha,0))\bigr)
\le K_0L^2e^{s\abs t-2(s_1-s)\alpha}.
\]
\item[(iii)] For every $\beta\ge\gamma\ge0$, with $\alpha'\ge0$ defined by
$\sinh^2\alpha'=\sinh\beta\sinh\gamma$, there exists
$\sigma\in[-\frac\pi4,\frac\pi4]$ such that for all $t\in\R$,
\[
d\bigl(c(\widetilde v_t\widetilde D(\beta,\gamma)),\,c(\widetilde v_{t+\sigma}\widetilde D(\alpha',\alpha'))\bigr)
\le K_0L^2e^{s\abs t+s\beta-(s_2-s)\gamma}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For any $\alpha>0$, $t\in\R$ and $\theta\in[0,\frac\pi2]$, recall that
$\widetilde w_{\theta,\frac\pi2-\theta}=\widetilde v_{\pi/4}\widetilde\iota(d_{\theta-\pi/4})$.
Since $\widetilde v_t$, $\widetilde D(\alpha,\alpha)$ and $\widetilde v_{\pi/4}$
all commute with $\widetilde\iota(R)$, we have
\[
c\bigl(\widetilde v_t\widetilde D(\alpha,\alpha)\widetilde w_{\theta,\frac\pi2-\theta}\widetilde D(\alpha,\alpha)\bigr)
=\mathcal A\Bigl(\lambda_{\widetilde H}\delta_{\widetilde v_t\widetilde D(\alpha,\alpha)\widetilde v_{\pi/4}}
\bigl(\lambda_{\widetilde\iota(R)}\delta_{\widetilde\iota(d_{\theta-\pi/4})}\lambda_{\widetilde\iota(R)}\bigr)
\delta_{\widetilde D(\alpha,\alpha)}\lambda_{\widetilde H}\Bigr).
\]
By Proposition~\ref{prop:sp4:KAK1}, \eqref{eq:sp4:cKAK}, \eqref{eq:sp4:Abound}
and Lemma~\ref{lem:sp4:Ttheta} (noting
$\widetilde T_{\theta-\pi/4}-\widetilde T_{-\pi/4}=\widetilde T_{\pi/4-\theta}-\widetilde T_{\pi/4}$,
and directly counting
$\ell_0(\widetilde v_t\widetilde D(\alpha,\alpha)\widetilde v_{\pi/4})\le\alpha+\abs t+\frac{3\pi}4$
and $\ell_0(\widetilde D(\alpha,\alpha))=\alpha+\frac\pi2$, which with
$e^{2\pi s}$ from \eqref{eq:sp4:Abound} gives $e^{(13\pi/4)s}\le e^{4\pi s}$),
\begin{equation}\label{eq:sp4:m1plus}
d\bigl(c(\widetilde v_{t+\phi+\phi'}\widetilde D(\beta,\gamma)),\,c(\widetilde v_{t+\pi/4}\widetilde D(2\alpha,0))\bigr)
\le C_1e^{4\pi s}L^2e^{s\abs t+2s\alpha}\theta^{s_1}.
\end{equation}
Similarly, using the second identity of Proposition~\ref{prop:sp4:KAK1},
\begin{equation}\label{eq:sp4:m1minus}
d\bigl(c(\widetilde v_{t-\phi-\phi'}\widetilde D(\beta,\gamma)),\,c(\widetilde v_{t-\pi/4}\widetilde D(2\alpha,0))\bigr)
\le C_1e^{4\pi s}L^2e^{s\abs t+2s\alpha}\theta^{s_1}.
\end{equation}
Given $\beta\ge\gamma\ge0$ ($\beta>0$), take
$\theta=\arctan(\sinh\gamma/\sinh\beta)\in[0,\frac\pi4]$. Then
$\theta\le\frac{\sinh\gamma}{\sinh\beta}=e^{\gamma-\beta}\frac{1-e^{-2\gamma}}{1-e^{-2\beta}}\le e^{\gamma-\beta}$
and $\sinh(2\alpha)\le\sqrt2\sinh\beta\le\sinh(\beta+\frac12\log 2)$, so
$2\alpha\le\beta+\frac12\log 2$. Replacing $t$ by $t-\phi-\phi'$ in
\eqref{eq:sp4:m1plus} (noting $\phi,\phi'\in[0,\frac\pi4]$) gives (i) with
$\rho=\frac\pi4-\phi-\phi'\in[-\frac\pi4,\frac\pi4]$.

(ii) Let $\alpha\ge1$ and $\theta\in[0,4e^{-2\alpha}]\subset[0,\frac\pi2]$.
Set $t_1=t'-\frac\pi4$ in \eqref{eq:sp4:m1plus} and
$t_2=t'+2\phi+2\phi'-\frac\pi4$ in \eqref{eq:sp4:m1minus}; since
$t_1+\phi+\phi'=t_2-\phi-\phi'$ and $\phi,\phi'\in[0,\frac\pi4]$ gives
$\abs{t_1}\le\abs{t'}+\frac\pi4$ and $\abs{t_2}\le\abs{t'}+\frac{3\pi}4<\abs{t'}+\pi$
(so $e^{4\pi s}e^{s\abs{t_j}}\le e^{5\pi s}e^{s\abs{t'}}$), the triangle
inequality gives
\begin{align*}
d\bigl(c(\widetilde v_{t'}\widetilde D(2\alpha,0)),\,c(\widetilde v_{t'+2\phi+2\phi'-\pi/2}\widetilde D(2\alpha,0))\bigr)
&\le 2C_1e^{5\pi s}L^2e^{s\abs{t'}+2s\alpha}\theta^{s_1} \\
&\le 8C_1e^{5\pi s}L^2e^{s\abs{t'}-2(s_1-s)\alpha}.
\end{align*}
Set $\tau(\theta)=\frac\pi2-2\phi-2\phi'$. Then $\tau$ is continuous on
$[0,4e^{-2\alpha}]$ with $\tau(0)=0$. At $\theta=4e^{-2\alpha}\le4e^{-2}<\frac\pi4$,
we have $\tan\theta\ge\theta=4e^{-2\alpha}$ and $\cosh(2\alpha)>\frac12e^{2\alpha}$,
so $\tan(2\phi')\le\frac12$, whence $2\phi'\le\arctan(\frac12)<0.464$; also
$\tan\theta\le2\theta=8e^{-2\alpha}$, so
$\tan(2\phi)\le16e^{-4\alpha}\le16e^{-4}<0.294$, whence $2\phi<0.286$. Thus
$2\phi+2\phi'<0.75<\frac\pi4$, so $\tau(4e^{-2\alpha})>\frac\pi4$. By the
intermediate value theorem, $\tau([0,4e^{-2\alpha}])\supseteq[0,\frac\pi4]$.
Setting $t'=t+\tau$ gives $\tau\in[0,\frac\pi4]$ and $t'=t$ gives
$-\tau\in[-\frac\pi4,0]$, proving (ii).

(iii) If $0\le\gamma\le1$, then $\alpha'\le\beta$ and the trivial bound
$\norm{\pi(g)}\le L^2e^{s\ell_0(g)}$ gives (iii) for $\sigma=0$. Assume now
$\beta\ge\gamma\ge1$. Let $\alpha>0$ solve $\frac12\sinh^2\alpha=\sinh\beta\sinh\gamma$.
Since $\log\sinh$ is concave on $(0,\infty)$,
$\sinh^2\alpha'=\sinh\beta\sinh\gamma\le\sinh^2(\frac{\beta+\gamma}2)$ and
$\sinh^2\alpha=2\sinh\beta\sinh\gamma\le2\sinh^2(\frac{\beta+\gamma}2)\le\sinh^2(\frac{\beta+\gamma}2+\frac12\log 2)$;
on the other hand, $\sinh\beta\ge\frac{1-e^{-2}}2e^\beta$ and
$\sinh\gamma\ge\frac{1-e^{-2}}2e^\gamma$, while $\sinh\alpha<\frac12e^\alpha$,
giving $e^{2\alpha}>2(1-e^{-2})^2e^{\beta+\gamma}>e^{\beta+\gamma}$ and
$e^{\alpha'}>(1-e^{-2})e^{(\beta+\gamma)/2}>e^{(\beta+\gamma-1)/2}$. Thus
\begin{equation}\label{eq:sp4:alpha}
\frac{\beta+\gamma}2-\frac12<\alpha'\le\frac{\beta+\gamma}2<\alpha\le\frac{\beta+\gamma}2+\frac12\log 2.
\end{equation}
(This corrects the lower bound in \cite[(21)]{dLdlS15}.) Moreover,
$\sinh(2\alpha)=2\sinh\alpha\cosh\alpha>2\sinh^2\alpha=4\sinh\beta\sinh\gamma$,
so
\[
0\le\frac{\sqrt2(\sinh\beta-\sinh\gamma)}{\sinh(2\alpha)}
<\frac{\sqrt2\sinh\beta}{4\sinh\beta\sinh\gamma}
=\frac1{2\sqrt2\sinh\gamma}\le\frac{e^{-\gamma}}{\sqrt2(1-e^{-2})}<e^{-\gamma}<1.
\]
Hence there is a unique $\theta\in(0,\frac\pi2]$ with
$\cos\theta=\frac{\sqrt2(\sinh\beta-\sinh\gamma)}{\sinh(2\alpha)}$, and
$0\le\frac\pi2-\theta\le\frac\pi2\cos\theta<\frac\pi2e^{-\gamma}$.

Now use $\widetilde\iota(d_\psi)=\widetilde v_\psi\widetilde w_{0,-2\psi}$ and
the fact that $\widetilde w_{0,-2\psi}$ commutes with $\widetilde D(\alpha,0)$:
for all $h\in\SU(2)$ and $\psi\in\R$,
\begin{equation}\label{eq:sp4:comm}
\widetilde D(\alpha,0)\widetilde\iota(d_\psi hd_{-\psi})\widetilde D(\alpha,0)
=\widetilde v_{-\psi}\widetilde\iota(d_\psi)\widetilde D(\alpha,0)\widetilde\iota(h)\widetilde D(\alpha,0)\widetilde\iota(d_{-\psi})\widetilde v_\psi.
\end{equation}
By the invariance of $c$, averaging over $\psi\in[0,2\pi]$ yields
\[
c\bigl(\widetilde v_t\widetilde D(\alpha,0)\widetilde\iota(u_\theta)\widetilde D(\alpha,0)\bigr)
=\mathcal A\bigl(\lambda_{\widetilde H}\delta_{\widetilde v_t\widetilde D(\alpha,0)}\widetilde\iota_*(\mu_\theta)\delta_{\widetilde D(\alpha,0)}\lambda_{\widetilde H}\bigr).
\]
Applying Proposition~\ref{prop:sp4:KAK2} (at $\theta$ and at $\frac\pi2$, where
$\beta=\gamma=\alpha'$ and $\omega_1+\omega_2=0$), \eqref{eq:sp4:Abound},
\eqref{eq:sp4:compact} and \eqref{eq:sp4:alpha} gives
\[
d\bigl(c(\widetilde v_{t+\omega_1+\omega_2}\widetilde D(\beta,\gamma)),\,c(\widetilde v_t\widetilde D(\alpha',\alpha'))\bigr)
\le C_2e^{4\pi s}L^2e^{s\abs t+2s\alpha}\abs{\theta-\tfrac\pi2}^{s_2}
\le K_0'L^2e^{s\abs t+s\beta-(s_2-s)\gamma}.
\]
Because $\theta\in(0,\frac\pi2]$ gives $\omega_1\in[0,\frac\pi8]$ and
$\omega_2\in[-\frac\pi8,0]$ by Proposition~\ref{prop:sp4:KAK2}, we have
$\omega_1+\omega_2\in[-\frac\pi8,\frac\pi8]\subset[-\frac\pi4,\frac\pi4]$.
Replacing $t$ by $t-\omega_1-\omega_2$ yields (iii) with
$\sigma=-(\omega_1+\omega_2)\in[-\frac\pi4,\frac\pi4]$.
\end{proof}

\begin{proposition}[convergence of $c(g)$]\label{prop:sp4:part1}
There exist a constant $K_1>0$ (depending only on $C,\eta,\alpha_1,s$) and an
operator $P\in B(X_0,X_2)$ such that for every $g\in\widetilde G$ with Cartan
parameter $\beta(g)=\log\norm{\sigma(g)}_{\mathrm{op}}$,
\begin{equation}\label{eq:sp4:part1}
\norm{\pi(c(g))-P}_{B(X_0,X_2)}\le K_1L^2e^{s\abs{\Phi(g)}-\tau_0\beta(g)}.
\end{equation}
Moreover, for every $\mu\in\mathcal P_c(\widetilde G)$ supported in
$\{\ell_0\le R\}$, there exists ${}_\mu P\in B(X_0,X_2)$ such that
$\norm{\pi(\mu c(g))-{}_\mu P}\le K_1L^2e^{sR+s\abs{\Phi(g)}-\tau_0\beta(g)}$;
the norm difference $(\mu,\mu')\mapsto\norm{{}_\mu P-{}_{\mu'}P}$ is weak-$*$
lower-semicontinuous on pairs of measures supported in any fixed compact set;
and ${}_{c(g_1)}P=P$ for every $g_1\in\widetilde G$.
\end{proposition}

\begin{proof}
Set $r_0=5\lambda+2$. We first show that for all real $r_1\le r_2\le r_1+1$
with $r_1\ge r_0$ and all $t\in\R$,
\begin{equation}\label{eq:sp4:step}
d\bigl(c(\widetilde v_t\widetilde D(r_1,0)),\,c(\widetilde v_t\widetilde D(r_2,0))\bigr)
\le K'L^2e^{s\abs t-\tau_0r_1}.
\end{equation}
Along the dividing ray $\beta=\lambda\gamma$, the function
$\sinh^2(\lambda\gamma)+\sinh^2\gamma$ increases strictly from $0$ to $\infty$,
so there is a unique point $P_1=(\beta_1,\gamma_1)$ with $\beta_1=\lambda\gamma_1$
and $\sinh^2\beta_1+\sinh^2\gamma_1=\sinh^2r_1$. Since
$\sinh^2\beta_1\ge\frac12\sinh^2r_1$, we have
$r_1-\frac12\log 2\le\beta_1\le r_1$ and $\gamma_1=\beta_1/\lambda\ge5$. Next,
along the hyperbola $\sinh\beta\sinh\gamma=\sinh\beta_1\sinh\gamma_1=:A_1$ for
$\beta\ge\beta_1$, the quantity $\sinh^2\beta+A_1^2/\sinh^2\beta$ increases
strictly from $\sinh^2r_1$ to $\infty$, so there is a unique point
$P_2=(\beta_2,\gamma_2)$ on this hyperbola with $\beta_2\ge\beta_1$ and
$\sinh^2\beta_2+\sinh^2\gamma_2=\sinh^2r_2$. Then
$r_2-\frac12\log 2\le\beta_2\le r_2\le r_1+1$ and $\beta_2\ge\beta_1=\lambda\gamma_1\ge\lambda\gamma_2$,
so $P_2$ lies in the cone $\{\beta\ge\lambda\gamma\}$. Furthermore,
$\sinh\gamma_2=\frac{\sinh\beta_1}{\sinh\beta_2}\sinh\gamma_1
\ge\frac{\sinh(r_1-\frac12\log 2)}{\sinh(r_1+1)}\sinh\gamma_1\ge e^{-3}\sinh\gamma_1\ge\sinh(\gamma_1-4)$,
so $\gamma_2\ge\gamma_1-4\ge1$, and hence
\[
s\beta_2-(s_2-s)\gamma_2\le s(r_1+1)-(s_2-s)(\gamma_1-4)
\le -\tau_0\beta_1+s(1+\tfrac12\log 2)+4(s_2-s)\le -\tau_0r_1+O(1).
\]
Now chain the three elementary moves from $(r_1,0)$ to $P_1$ (Lemma~\ref{lem:sp4:moves}(i)),
from $P_1$ to $P_2$ (two applications of Lemma~\ref{lem:sp4:moves}(iii) via
$(\alpha',\alpha')$), and from $P_2$ to $(r_2,0)$ (Lemma~\ref{lem:sp4:moves}(i)):
using \eqref{eq:sp4:exponents}, there exists $\psi\in[-\pi,\pi]$ (independent
of $t$) such that
\[
d\bigl(c(\widetilde v_t\widetilde D(r_1,0)),\,c(\widetilde v_{t+\psi}\widetilde D(r_2,0))\bigr)
\le K''L^2e^{s\abs t-\tau_0r_1}.
\]
Applying Lemma~\ref{lem:sp4:moves}(ii) at most four times in steps of
$\psi/4\in[-\frac\pi4,\frac\pi4]$ at $(r_2,0)$ (noting $r_2\ge2$ and
$s_1-s>\tau_0$ by \eqref{eq:sp4:exponents}) removes the shift $\psi$ at cost
$O(L^2e^{s\abs t-(s_1-s)r_2})\le O(L^2e^{s\abs t-\tau_0r_1})$, proving
\eqref{eq:sp4:step}.

Summing \eqref{eq:sp4:step} along integers $n\ge r\ge r_0$ shows that
$(\pi(c(\widetilde v_t\widetilde D(n,0))))_n$ is Cauchy in $B(X_0,X_2)$ and
converges to a limit $P_t\in B(X_0,X_2)$ with
$\norm{\pi(c(\widetilde v_t\widetilde D(r,0)))-P_t}\le K'''L^2e^{s\abs t-\tau_0r}$
for all real $r\ge r_0$ (using \eqref{eq:sp4:step} once from $r$ to
$\lceil r\rceil$). By Lemma~\ref{lem:sp4:moves}(ii),
$\norm{P_t-P_{t+\tau}}=\lim_{n\to\infty}d(c(\widetilde v_t\widetilde D(n,0)),c(\widetilde v_{t+\tau}\widetilde D(n,0)))=0$
for all $\abs\tau\le\frac\pi4$, so $P_t=:P$ is independent of $t\in\R$.

Now let $(\beta,\gamma)$ be arbitrary with $\beta\ge\gamma\ge0$, and $t\in\R$.
If $\beta<r_0$, \eqref{eq:sp4:part1} holds trivially from
$\norm{\pi(c(\widetilde v_t\widetilde D(\beta,\gamma)))}\le L^2e^{s(\abs t+r_0+3\pi)}$
and $\norm P\le K'''L^2+L^2e^{s(r_0+3\pi)}$. Assume $\beta\ge r_0$.
\begin{itemize}
\item If $\beta\ge\lambda\gamma$, Lemma~\ref{lem:sp4:moves}(i) and
\eqref{eq:sp4:exponents} compare $c(\widetilde v_t\widetilde D(\beta,\gamma))$
with $c(\widetilde v_{t+\rho}\widetilde D(2\alpha,0))$ ($2\alpha\ge\beta\ge r_0$)
up to $K_0L^2e^{s\abs t-\tau_0\beta}$, and the latter is within
$K'''L^2e^{s(\abs t+\pi/4)-\tau_0\beta}$ of $P$.
\item If $\gamma\le\beta\le\lambda\gamma$, let $(\beta_*,\gamma_*)$ be the
unique point on the dividing ray $\beta_*=\lambda\gamma_*$ with
$\sinh\beta_*\sinh\gamma_*=\sinh\beta\sinh\gamma$. Since
\[
\sinh\beta\sinh(\beta/\lambda)\le\sinh\beta\sinh\gamma=\sinh\beta_*\sinh(\beta_*/\lambda),
\]
we have $\beta_*\ge\beta\ge r_0$. Applying Lemma~\ref{lem:sp4:moves}(iii) twice
via $(\alpha',\alpha')$ and using \eqref{eq:sp4:exponents} compares
$c(\widetilde v_t\widetilde D(\beta,\gamma))$ with
$c(\widetilde v_{t+\sigma'}\widetilde D(\beta_*,\gamma_*))$ ($\abs{\sigma'}\le\frac\pi2$)
up to $O(L^2e^{s\abs t-\tau_0\beta})$; the first bullet then compares the
latter with $P$ up to $O(L^2e^{s\abs t-\tau_0\beta_*})\le O(L^2e^{s\abs t-\tau_0\beta})$.
\end{itemize}
By \eqref{eq:sp4:cKAK}, this proves \eqref{eq:sp4:part1}.

For $\mu\in\mathcal P_c(\widetilde G)$ supported in $\{\ell_0\le R\}$, the
shifted two-step representation $\pi_0^\mu=\pi_0$,
$\pi_1^\mu(g)=\int\pi_1(hg)\,d\mu(h)$ has separate growth bounds $L_0=L$ and
$L_1=Le^{sR}$. Rescaling
$(\pi_0^\mu,\pi_1^\mu)\mapsto(e^{sR/2}\pi_0^\mu,e^{-sR/2}\pi_1^\mu)$ preserves
$\pi^\mu=\pi_1^\mu\pi_0^\mu$ while giving both maps the common growth constant
$Le^{sR/2}$ (so $(Le^{sR/2})^2=L^2e^{sR}$, reflecting the bilinearity of all
bounds in $(L_0,L_1)$); applying \eqref{eq:sp4:part1} therefore yields
${}_\mu P$ with the stated bound. Weak-$*$ lower-semicontinuity of
$(\mu,\mu')\mapsto\norm{{}_\mu P-{}_{\mu'}P}$ follows identically to
\cite[Lemma~3.4]{dlS19}: if $\mu_i\to\mu$ and $\mu'_i\to\mu'$ weak-$*$ in
$\{\ell_0\le R\}$, then for every $n\ge2$,
\[
\norm{{}_\mu P-{}_{\mu'}P}\le 2K_1L^2e^{sR-\tau_0(n-2)}+d(\mu m_n,\mu'm_n)
\le 4K_1L^2e^{sR-\tau_0(n-2)}+\liminf_i\norm{{}_{\mu_i}P-{}_{\mu'_i}P},
\]
and letting $n\to\infty$ gives the claim. Finally, for any fixed
$g_1\in\widetilde G$, the convolution identity \eqref{eq:sp4:conv} gives
\[
c(g_1)m_n=\int_{\widetilde H\times(\R/\pi\Z)}c\bigl(g_1\widetilde h\widetilde v_u\widetilde D(n-2,0)\widetilde v_{-u}\bigr)\,d\widetilde h\,\frac{du}\pi.
\]
By \eqref{eq:sp4:quasi} and submultiplicativity of $\norm{\cdot}_{\mathrm{op}}$,
every element $g'=g_1\widetilde h\widetilde v_u\widetilde D(n-2,0)\widetilde v_{-u}$
satisfies $\abs{\Phi(g')}\le\abs{\Phi(g_1)}+\frac\pi2$ and
$\beta(g')\ge(n-2)-\beta(g_1)$. Testing against unit vectors $x\in X_0$,
$y\in X_2^*$ and applying Fubini and \eqref{eq:sp4:part1} gives
\[
\norm{\pi(c(g_1)m_n)-P}\le K_1L^2e^{s(\abs{\Phi(g_1)}+\pi/2)-\tau_0(n-2-\beta(g_1))}\xrightarrow{n\to\infty}0,
\]
so ${}_{c(g_1)}P=P$.
\end{proof}

We next prove the two-step decay of all nontrivial $(V,m)$-modes, both in
forward and reflected form, without dualizing $X_1$.

\begin{proposition}[decay of twisted two-step coefficients]\label{prop:sp4:part2}
Let $(\pi_V,V)$ be a finite-dimensional irreducible unitary representation of
$\SU(2)$ and $m\in\Z$ with $(V,m)\ne(\mathbf 1,0)$. There exists a constant
$K_2(V,m)>0$ (depending only on $C,\eta,\alpha_1,s,V,m$) such that for all unit
vectors $x\in X_0$, $y\in X_2^*$, $w\in V$ and all $g\in\widetilde G$, both
$V$-valued functions
\begin{align*}
C(g)&=\int_{\widetilde H\times\widetilde H\times(\R/\pi\Z)}e^{-2imt}\ip{y}{\pi(h_1\widetilde v_tg\widetilde v_{-t}h_2)x}\,\pi_V(h_1^{-1})w\,dh_1\,dh_2\,\frac{dt}\pi,\\
\check C(g)&=\int_{\widetilde H\times\widetilde H\times(\R/\pi\Z)}e^{-2imt}\ip{y}{\pi\bigl((h_1\widetilde v_tg\widetilde v_{-t}h_2)^{-1}\bigr)x}\,\pi_V(h_1^{-1})w\,dh_1\,dh_2\,\frac{dt}\pi
\end{align*}
satisfy
\begin{equation}\label{eq:sp4:part2}
\norm{C(g)}_V\le K_2(V,m)L^2e^{s\abs{\Phi(g)}-\tau_0\beta(g)},\qquad
\norm{\check C(g)}_V\le K_2(V,m)L^2e^{s\abs{\Phi(g)}-\tau_0\beta(g)}.
\end{equation}
\end{proposition}

\begin{proof}
Let $\widetilde C$ denote either $C$ or $\check C$. Both satisfy the exact
equivariance law
\begin{equation}\label{eq:sp4:equiv}
\widetilde C(\widetilde h_1\widetilde v_ug\widetilde v_{-u}\widetilde h_2)
=e^{2imu}\pi_V(\widetilde h_1)\widetilde C(g)\qquad(\widetilde h_1,\widetilde h_2\in\widetilde H,\ u\in\R),
\end{equation}
checked by substituting $h'_1=h_1\widetilde h_1$, $h'_2=\widetilde h_2h_2$,
$t'=t+u\pmod\pi$, as well as the a priori bound
$\norm{\widetilde C(g)}_V\le L^2e^{2\pi s}e^{s\ell_0(g)}$ (using
$\pi(g)=\pi_1(g)\pi_0(1)$ and $\ell_0(g^{-1})=\ell_0(g)$).

Put $\Omega=\widetilde H\times\widetilde H\times(\R/\pi\Z)$ with probability
measure $d\omega=dh_1\,dh_2\,\frac{dt}\pi$, and set $Y=L^2(\Omega;X_1)$. By
Lemma~\ref{lem:D}(ii), $Y\in\Dcl(C,\eta,\alpha_1)$. For any $g_1,g_2\in\widetilde G$
and unit vector $v\in V$, consider $h\mapsto\ip{\widetilde C(g_1\widetilde\iota(h)g_2)}{v}_V$
on $\SU(2)$:
\begin{itemize}
\item For $\widetilde C=C$: factoring
$\pi(h_1\widetilde v_tg_1\widetilde\iota(h)g_2\widetilde v_{-t}h_2)
=\pi_1(h_1\widetilde v_tg_1k)\pi_0(k^{-1}\widetilde\iota(h)g_2\widetilde v_{-t}h_2)$
and averaging over $k\in\widetilde H$ yields
$\ip{C(g_1\widetilde\iota(h)g_2)}{v}_V=\Lambda\bigl((\lambda(h)\otimes\Id_Y)F\bigr)$,
where $F(k,\omega)=\pi_0(k^{-1}g_2\widetilde v_{-t}h_2)x$ and
$\Lambda(\Psi)=\int_{\widetilde H\times\Omega}e^{-2imt}\ip{\pi_V(h_1^{-1})w}{v}\ip{y}{\pi_1(h_1\widetilde v_tg_1k)\Psi(k,\omega)}\,dk\,d\omega$
satisfy $\norm F\le Le^{s(\ell_0(g_2)+\pi)}$ and $\norm\Lambda\le Le^{s(\ell_0(g_1)+\pi)}$.
\item For $\widetilde C=\check C$: since
\[
(h_1\widetilde v_tg_1\widetilde\iota(h)g_2\widetilde v_{-t}h_2)^{-1}
=h_2^{-1}\widetilde v_tg_2^{-1}\widetilde\iota(h)^{-1}g_1^{-1}\widetilde v_{-t}h_1^{-1},
\]
factoring as
$\pi_1(h_2^{-1}\widetilde v_tg_2^{-1}k)\pi_0(k^{-1}\widetilde\iota(h)^{-1}g_1^{-1}\widetilde v_{-t}h_1^{-1})$
gives $\ip{\check C(g_1\widetilde\iota(h)g_2)}{v}_V=\check\Lambda\bigl((\lambda(h^{-1})\otimes\Id_Y)\check F\bigr)$,
where $\check F(k,\omega)=\pi_0(k^{-1}g_1^{-1}\widetilde v_{-t}h_1^{-1})x$ and
\[
\check\Lambda(\Psi)=\int_{\widetilde H\times\Omega}e^{-2imt}\ip{\pi_V(h_1^{-1})w}{v}\ip{y}{\pi_1(h_2^{-1}\widetilde v_tg_2^{-1}k)\Psi(k,\omega)}\,dk\,d\omega
\]
satisfy $\norm{\check F}\le Le^{s(\ell_0(g_1)+\pi)}$ and
$\norm{\check\Lambda}\le Le^{s(\ell_0(g_2)+\pi)}$.
\end{itemize}
Thus Proposition~\ref{prop:sp4:equivariant} applies identically to both $C$ and
$\check C$.

We now establish the analogues of Lemmas~4.14 and~4.15 of \cite{dLdlS15} for
$\widetilde C$ on $\widetilde G$. First observe two invariance properties of
$\widetilde C$ from \eqref{eq:sp4:equiv}:
\begin{enumerate}
\item[(a)] Since $\widetilde\iota(r_\psi)$ commutes with $\widetilde v_t$ and
$\widetilde D(\alpha',\alpha')$, every vector
$\widetilde C(\widetilde v_t\widetilde D(\alpha',\alpha'))$ lies in the
subspace $V_1=\{v\in V:\pi_V(r_\psi)v=v\ \forall\psi\in\R\}$.
\item[(b)] By the identity
$\widetilde\iota(d_\psi)\widetilde D(2\alpha,0)
=\widetilde v_\psi\widetilde D(2\alpha,0)\widetilde v_{-\psi}\widetilde\iota(d_\psi)$
(from \eqref{eq:sp4:comm} with $h=I_2$), every vector
$\widetilde C(\widetilde v_t\widetilde D(2\alpha,0))$ lies in the subspace
$V_2=\{v\in V:\pi_V(d_\psi)v=e^{2im\psi}v\ \forall\psi\in\R\}$.
\end{enumerate}
Crucially, $V_1\cap V_2=\{0\}$: if $V=\mathbf 1$ then $m\ne0$ so $V_2=\{0\}$;
if $V\ne\mathbf 1$ then $\dim V\ge2$, and any $v\in V_1\cap V_2$ would span a
one-dimensional subspace invariant under both $\{r_\psi\}$ and $\{d_\psi\}$,
hence under all of $\SU(2)$, contradicting irreducibility. Since $V$ is
finite-dimensional, there exists $K(V,m)>0$ such that
\begin{equation}\label{eq:sp4:sep}
\norm{v_1}_V+\norm{v_2}_V\le K(V,m)\norm{v_1-v_2}_V\qquad(v_1\in V_1,\ v_2\in V_2).
\end{equation}

\emph{Equivariant Move 1.} Let $\beta\ge\gamma\ge0$ ($\beta>0$),
$\sinh^2(2\alpha)=\sinh^2\beta+\sinh^2\gamma$, and $t\in\R$. The function
$h\mapsto\widetilde C(\widetilde v_t\widetilde D(\alpha,\alpha)\widetilde v_{-\pi/4}\widetilde\iota(h)\widetilde D(\alpha,\alpha))$
satisfies $f(r_\psi hr_{\psi'})=\pi_V(r_\psi)f(h)$. Diagonalizing the unitary
action $\pi_V(r_\psi)$ in an orthonormal basis $e_1,\dots,e_d$ of $V$ with
weights $m_1,\dots,m_d\in\Z$ and applying Proposition~\ref{prop:sp4:equivariant}(i)
to each coordinate $\ip{f(h)}{e_j}_V$ with $\theta=\arctan(\sinh\gamma/\sinh\beta)\in[0,\frac\pi4]$
gives
\[
\norm{\widetilde C(\widetilde v_t\widetilde D(\alpha,\alpha)\widetilde w_{-\theta,\theta-\pi/2}\widetilde D(\alpha,\alpha))
-\widetilde C(\widetilde v_t\widetilde D(\alpha,\alpha)\widetilde w_{0,-\pi/2}\widetilde D(\alpha,\alpha))}_V
\le C_{V,m}L^2e^{s\abs t+s\beta-s_1(\beta-\gamma)}.
\]
By Proposition~\ref{prop:sp4:KAK1} and \eqref{eq:sp4:equiv}, the two vectors on
the left are $z_1\pi_V(d_1)\widetilde C(\widetilde v_{t+\rho_1}\widetilde D(\beta,\gamma))$
and $z_2\pi_V(d_2)\widetilde C(\widetilde v_{t+\rho_2}\widetilde D(2\alpha,0))$
with $\abs{z_j}=1$, $d_j\in\{d_\psi\}$, $\rho_1=-(\phi+\phi')\in[-\frac\pi2,0]$
and $\rho_2=-\frac\pi4$. Applying the unitary operator $\bar z_1\pi_V(d_1^{-1})$,
using property (b) so $\pi_V(d_1^{-1}d_2)$ acts as a scalar of modulus $1$ on
$\widetilde C(\widetilde v_{t+\rho_2}\widetilde D(2\alpha,0))$, and replacing
$t$ by $t-\rho_1$ gives $\rho=\rho_2-\rho_1\in[-\frac\pi4,\frac\pi4]$ and
$z\in S^1$ (independent of $t$) such that for all $t\in\R$,
\begin{equation}\label{eq:sp4:em1}
\norm{\widetilde C(\widetilde v_t\widetilde D(\beta,\gamma))-z\widetilde C(\widetilde v_{t+\rho}\widetilde D(2\alpha,0))}_V
\le C^{(1)}_{V,m}L^2e^{s\abs t+s\beta-s_1(\beta-\gamma)}.
\end{equation}

\emph{Equivariant Move 2.} Let $\beta\ge\gamma\ge1$,
$\frac12\sinh^2\alpha=\sinh\beta\sinh\gamma=\sinh^2\alpha'$, and $t\in\R$. By
\eqref{eq:sp4:comm} and \eqref{eq:sp4:equiv}, the function
$h\mapsto\widetilde C(\widetilde v_t\widetilde D(\alpha,0)\widetilde\iota(h)\widetilde D(\alpha,0))$
satisfies $f'(d_\psi hd_{-\psi})=e^{-2im\psi}\pi_V(d_\psi)f'(h)$.
Diagonalizing $\pi_V(d_\psi)$ in an orthonormal basis and applying
Proposition~\ref{prop:sp4:equivariant}(ii) with $\theta\in(0,\frac\pi2]$ as in
Lemma~\ref{lem:sp4:moves}(iii) gives
\[
\norm{\widetilde C(\widetilde v_t\widetilde D(\alpha,0)\widetilde\iota(u_\theta)\widetilde D(\alpha,0))
-\widetilde C(\widetilde v_t\widetilde D(\alpha,0)\widetilde\iota(u_{\pi/2})\widetilde D(\alpha,0))}_V
\le C'_{V,m}L^2e^{s\abs t+s\beta-(s_2-s)\gamma}.
\]
By Proposition~\ref{prop:sp4:KAK2} and \eqref{eq:sp4:equiv},
\[
\widetilde C\bigl(\widetilde v_t\widetilde D(\alpha,0)\widetilde\iota(u_\theta)\widetilde D(\alpha,0)\bigr)
=e^{-im(\omega_1+\omega_2)}\pi_V(r_\phi)\pi_V(d_{(\omega_1-\omega_2)/2})\widetilde C\bigl(\widetilde v_{t+\omega_1+\omega_2}\widetilde D(\beta,\gamma)\bigr).
\]
Since $(\omega_1,\omega_2)\mapsto e^{-im(\omega_1+\omega_2)}\pi_V(d_{(\omega_1-\omega_2)/2})$
is Lipschitz on $\R^2$ and \eqref{eq:sp4:KAK2b} gives
$\abs{\omega_1}+\abs{\omega_2}\le\frac\pi{\sqrt2}e^{-\gamma}$, replacing this
factor by $\Id_V$ incurs an error of at most
\[
C''_{V,m}L^2e^{s\abs t+s\beta-\gamma}\le C''_{V,m}L^2e^{s\abs t+s\beta-(s_2-s)\gamma}
\]
(as $s_2-s<s_2\le1$). At $\theta=\frac\pi2$ we similarly replace the factor by
$\Id_V$ at cost $C''_{V,m}L^2e^{s\abs t+(s-1)\alpha'}$, which is also dominated
by $e^{s\abs t+s\beta-(s_2-s)\gamma}$ because $\gamma-\frac12<\alpha'\le\beta$
by \eqref{eq:sp4:alpha}. Applying $\pi_V(r_{\phi_1}^{-1})$, using property (a)
so $\pi_V(r_{\phi_1}^{-1}r_{\phi_2})$ fixes $\widetilde C(\widetilde v_t\widetilde D(\alpha',\alpha'))$,
and shifting $t\mapsto t-(\omega_1+\omega_2)$ yields
$\sigma=-(\omega_1+\omega_2)\in[-\frac\pi4,\frac\pi4]$ such that for all
$t\in\R$,
\begin{equation}\label{eq:sp4:em2}
\norm{\widetilde C(\widetilde v_t\widetilde D(\beta,\gamma))-\widetilde C(\widetilde v_{t+\sigma}\widetilde D(\alpha',\alpha'))}_V
\le C^{(2)}_{V,m}L^2e^{s\abs t+s\beta-(s_2-s)\gamma}.
\end{equation}

\emph{Conclusion pointwise in $t\in\R$.} First let $(\beta_0,\gamma_0)$ lie on
the dividing ray $\beta_0=\lambda\gamma_0$ with $\gamma_0\ge1$, and let
$\sinh^2(2\alpha)=\sinh^2\beta_0+\sinh^2\gamma_0$,
$\sinh^2\alpha'=\sinh\beta_0\sinh\gamma_0$. For any $t_0\in\R$,
\eqref{eq:sp4:em1}, \eqref{eq:sp4:em2}, \eqref{eq:sp4:exponents} and the
triangle inequality give
\[
\norm{\widetilde C(\widetilde v_{t_0+\sigma}\widetilde D(\alpha',\alpha'))
-z\widetilde C(\widetilde v_{t_0+\rho}\widetilde D(2\alpha,0))}_V
\le\bigl(C^{(1)}_{V,m}+C^{(2)}_{V,m}\bigr)L^2e^{s\abs{t_0}-\tau_0\beta_0}.
\]
By \eqref{eq:sp4:sep}, both terms on the left are individually bounded by
$K(V,m)(C^{(1)}_{V,m}+C^{(2)}_{V,m})L^2e^{s\abs{t_0}-\tau_0\beta_0}$. Shifting
$t_0$ by $-\sigma$ (respectively $-\rho$), which changes $e^{s\abs{t_0}}$ by at
most $e^{s\pi/4}$, yields a constant $C^{(3)}_{V,m}$ such that for all $t\in\R$,
\begin{equation}\label{eq:sp4:ray}
\norm{\widetilde C(\widetilde v_t\widetilde D(\alpha',\alpha'))}_V
+\norm{\widetilde C(\widetilde v_t\widetilde D(2\alpha,0))}_V
\le C^{(3)}_{V,m}L^2e^{s\abs t-\tau_0\beta_0}.
\end{equation}
Now let $(\beta,\gamma)$ be arbitrary with $\beta\ge\gamma\ge0$, and $t\in\R$.
If $\beta<\lambda+1$, \eqref{eq:sp4:part2} follows from the a priori bound.
Assume $\beta\ge\lambda+1$:
\begin{itemize}
\item If $\beta\ge\lambda\gamma$, let $(\beta_0,\gamma_0)$ be the unique point
on $\beta_0=\lambda\gamma_0$ with
$\sinh^2\beta_0+\sinh^2\gamma_0=\sinh^2\beta+\sinh^2\gamma=\sinh^2(2\alpha)$.
Then $\beta_0\ge\beta-\frac12\log 2>\lambda$, so $\gamma_0\ge1$, and combining
\eqref{eq:sp4:em1} with \eqref{eq:sp4:ray} gives
$\norm{\widetilde C(\widetilde v_t\widetilde D(\beta,\gamma))}_V\le K_2'L^2e^{s\abs t-\tau_0\beta}$.
\item If $\gamma\le\beta\le\lambda\gamma$, then $\gamma\ge\beta/\lambda>1$;
let $(\beta_0,\gamma_0)$ be the unique point on $\beta_0=\lambda\gamma_0$ with
$\sinh\beta_0\sinh\gamma_0=\sinh\beta\sinh\gamma=\sinh^2\alpha'$. Then
$\beta_0\ge\beta$ and $\gamma_0=\beta_0/\lambda\ge\beta/\lambda>1$, and combining \eqref{eq:sp4:em2}
with \eqref{eq:sp4:ray} gives
$\norm{\widetilde C(\widetilde v_t\widetilde D(\beta,\gamma))}_V\le K_2'L^2e^{s\abs t-\tau_0\beta}$.
\end{itemize}
Finally, for general $g=\widetilde h_1\widetilde v_t\widetilde D(\beta,\gamma)\widetilde v_{t'}\widetilde h_2$,
\eqref{eq:sp4:equiv} shows $\norm{\widetilde C(g)}_V=\norm{\widetilde C(\widetilde v_{\Phi(g)}\widetilde D(\beta,\gamma))}_V$,
which proves \eqref{eq:sp4:part2}.
\end{proof}

\begin{theorem}[property $(*_{\Dcl})$ for $\widetilde{\Sp}_4(\R)$ and $\Sp_4(\R)$]\label{thm:sp4:star}
Let $C\ge1$, $\eta\in(0,1)$ and $\alpha_1\in(0,\frac12]$. Then
$\widetilde{\Sp}_4(\R)$ and $\Sp_4(\R)$ satisfy property~$(*_{\Dcl(C,\eta,\alpha_1)})$
for every length function, with symmetric compactly supported probability
measures. Explicitly, on $(\widetilde{\Sp}_4(\R),\ell_0)$, property
$(*_{\Dcl})$ holds for every $0<s<s_-(\alpha_1,\eta)$ with decay rate
$\tau_0=P_{\alpha_1,\eta}(s)/(\alpha_1+\eta-s)$ and the symmetric measures
$m_n$ of \eqref{eq:sp4:mn}.
\end{theorem}

\begin{proof}
Fix $0<s<s_-(s_1,s_2)$ and let $(X_0,X_1,X_2,\pi_0,\pi_1)$ be a two-step
representation of $\widetilde G=\widetilde{\Sp}_4(\R)$ with $X_1\in\Dcl$ and
$\norm{\pi_i(g)}\le Le^{s\ell_0(g)}$. By Proposition~\ref{prop:sp4:part1},
there is $P\in B(X_0,X_2)$ such that
$\norm{\pi(m_n)-P}\le K_1e^{2\tau_0}L^2e^{-\tau_0n}$ for all $n\ge2$ (and
adjusting the constant covers $n=0,1$). It remains to prove two-sided
invariance: $\lim_{n\to\infty}\norm{\pi(\delta_{g_1}m_n\delta_{g_2})-P}=0$ for
all $g_1,g_2\in\widetilde G$.

For each integer $k\ge1$, define explicit probability densities on $\widetilde H\cong\SU(2)$
and $\R/\pi\Z$ by
\[
f_k(h)=a_k^{-1}\Bigl(\frac{3+\operatorname{tr}h}5\Bigr)^k\qquad(h\in\SU(2)),\qquad
\varphi_k(u)=b_k^{-1}\Bigl(\frac{3+2\cos 2u}5\Bigr)^k\qquad(u\in\R/\pi\Z),
\]
normalized so that $\nu_k=f_k\,dh$ is a central probability measure on
$\widetilde H$ and $\varphi_k(u)\frac{du}\pi$ is a probability measure on
$\R/\pi\Z$. Since $(3+\operatorname{tr}h)/5\in[\frac15,1]$ attains its unique
maximum $1$ at $h=I_2$, and $(3+2\cos 2u)/5\in[\frac15,1]$ attains its unique
maximum $1$ at $u=0\pmod\pi$, we have $\nu_k\to\delta_1$ weak-$*$ on
$\widetilde H$ and $\varphi_k\frac{du}\pi\to\delta_0$ weak-$*$ on $\R/\pi\Z$.
Moreover, $f_k$ is a finite linear combination of irreducible characters
$\chi_V$ of $\SU(2)$ (as $\operatorname{tr}=\chi_{\C^2}$ and products of
characters decompose into finite sums of irreducible characters), with
coefficient $1$ on $\chi_{\mathbf 1}\equiv1$, and $\varphi_k$ is a finite
linear combination of $e^{-2imu}$ ($\abs m\le k$) with constant term $1$.

For any $k\ge1$ and $g\in\widetilde G$, define the probability measure
\[
c_k(g)=\int_{\R/\pi\Z}\varphi_k(t)\,\nu_k\delta_{\widetilde v_tg\widetilde v_{-t}}\lambda_{\widetilde H}\,\frac{dt}\pi.
\]
Expanding $f_k=1+\sum_{V\ne\mathbf 1}b_{k,V}\chi_V$ and
$\varphi_k(t)=1+\sum_{0<\abs m\le k}a_{k,m}e^{-2imt}$ expresses $c_k(g)-c(g)$
as a finite linear combination of the complex measures
$\mu_{V,m}(g)=\int_{\R/\pi\Z}e^{-2imt}(\chi_Vd\widetilde h)\delta_{\widetilde v_tg\widetilde v_{-t}}\lambda_{\widetilde H}\,\frac{dt}\pi$
with $(V,m)\ne(\mathbf 1,0)$. Since every irreducible character $\chi_V$ of
$\SU(2)$ is real-valued ($\chi_V(h)=\sum_{j=1}^{\dim V}\ip{\pi_V(h^{-1})e_j}{e_j}_V$
in an orthonormal basis $e_1,\dots,e_d$ of $V$), we have for all unit vectors
$x\in X_0$, $y\in X_2^*$:
\[
\ip{y}{\pi(\mu_{V,m}(g))x}=\sum_{j=1}^{\dim V}\ip{C_{x,y,e_j}(g)}{e_j}_V,\qquad
\ip{y}{\pi(\check\mu_{V,m}(g))x}=\sum_{j=1}^{\dim V}\ip{\check C_{x,y,e_j}(g)}{e_j}_V.
\]
Proposition~\ref{prop:sp4:part2} therefore yields a constant $K(k)>0$ such that
for all $g\in\widetilde G$,
\begin{equation}\label{eq:sp4:ck}
\norm{\pi(c_k(g)-c(g))}\le K(k)L^2e^{s\abs{\Phi(g)}-\tau_0\beta(g)},\qquad
\norm{\pi(\check c_k(g)-\check c(g))}\le K(k)L^2e^{s\abs{\Phi(g)}-\tau_0\beta(g)}.
\end{equation}

Now fix $g_1\in\widetilde G$ and define the probability measures
$\mu_{k,g_1}=\int_{\R/\pi\Z}\varphi_k(u)\,\nu_k\delta_{\widetilde v_ug_1\widetilde v_{-u}}\,\frac{du}\pi$.
For every $n\ge2$, substituting $r=t-u\pmod\pi$ as in \eqref{eq:sp4:conv} gives
\[
\mu_{k,g_1}m_n=\int_{\widetilde H\times(\R/\pi\Z)}c_k\bigl(g_1\widetilde h\widetilde v_r\widetilde D(n-2,0)\widetilde v_{-r}\bigr)\,d\widetilde h\,\frac{dr}\pi,
\]
while $c(g_1)m_n$ is the same integral with $c$ in place of $c_k$. By
\eqref{eq:sp4:ck} and Fubini (tested against unit vectors $x\in X_0$, $y\in X_2^*$),
\[
d(\mu_{k,g_1}m_n,c(g_1)m_n)\le K(k)L^2e^{s(\abs{\Phi(g_1)}+\pi/2)-\tau_0(n-2-\beta(g_1))}\xrightarrow{n\to\infty}0.
\]
Since $\lim_n\pi(c(g_1)m_n)={}_{c(g_1)}P=P$ by Proposition~\ref{prop:sp4:part1},
we deduce ${}_{\mu_{k,g_1}}P=P$ for every $k\ge1$. As $k\to\infty$, the
measures $\mu_{k,g_1}$ are all supported in the compact set
$\{\widetilde h\widetilde v_ug_1\widetilde v_{-u}:\widetilde h\in\widetilde H,u\in[0,\pi]\}$
and converge weak-$*$ to $\delta_{g_1}$. Applying the weak-$*$
lower-semicontinuity of $(\mu,\mu')\mapsto\norm{{}_\mu P-{}_{\mu'}P}$
(Proposition~\ref{prop:sp4:part1}) to $(\mu_{k,g_1},c(g_1))\to(\delta_{g_1},c(g_1))$
gives
\[
\norm{{}_{\delta_{g_1}}P-P}
=\norm{{}_{\delta_{g_1}}P-{}_{c(g_1)}P}
\le\liminf_k\norm{{}_{\mu_{k,g_1}}P-{}_{c(g_1)}P}=0,
\]
hence ${}_{\delta_{g_1}}P=P$, i.e.\ $\lim_n\norm{\pi(\delta_{g_1}m_n)-P}=0$
for every $g_1\in\widetilde G$.

For right invariance, note that $\check c(g)=c(g^{-1})$ and $\check m_n=m_n$,
and consider the reflected pseudometric
$\check d(m,m')=d(\check m,\check m')=\norm{\pi(\check m)-\pi(\check m')}$,
which satisfies
$\check d(\delta_{g_1}\mu\delta_{g_2},\delta_{g_1}\mu'\delta_{g_2})
=d(\delta_{g_2^{-1}}\check\mu\delta_{g_1^{-1}},\delta_{g_2^{-1}}\check\mu'\delta_{g_1^{-1}})$.
For any $\mu\in\mathcal P_c(\widetilde G)$ supported in $\{\ell_0\le R\}$
(so $\supp\check\mu\subseteq\{\ell_0\le R\}$), the operators
$\pi((\mu m_n)^\vee)=\pi(m_n\check\mu)$ are governed by the right-shifted
two-step representation $\pi_0^{\check\mu}(g)=\int\pi_0(gh)\,d\check\mu(h)$,
$\pi_1^{\check\mu}=\pi_1$ (growth bounds $L_0=Le^{sR}$, $L_1=L$). Rescaling
$(e^{-sR/2}\pi_0^{\check\mu},e^{sR/2}\pi_1^{\check\mu})$ and applying
Proposition~\ref{prop:sp4:part1} directly gives
${}_\mu\check P:=\lim_n\pi(m_n\check\mu)$ with the uniform convergence bound
$\norm{\pi(m_n\check\mu)-{}_\mu\check P}\le K_1L^2e^{sR-\tau_0(n-2)}$,
weak-$*$ lower-semicontinuity of $(\mu,\mu')\mapsto\norm{{}_\mu\check P-{}_{\mu'}\check P}$
on measures supported in a fixed compact set, and ${}_{c(g_2^{-1})}\check P=P$
(since $(c(g_2^{-1})m_n)^\vee=\int c\bigl((g_2^{-1}\widetilde h\widetilde v_u\widetilde D(n-2,0)\widetilde v_{-u})^{-1}\bigr)\,d\widetilde h\,\frac{du}\pi$
converges to $P$ by \eqref{eq:sp4:part1}). Using the second inequality in
\eqref{eq:sp4:ck}, the same argument gives ${}_{\mu_{k,g_2^{-1}}}\check P=P$ for
all $k\ge1$, whence
$\norm{{}_{\delta_{g_2^{-1}}}\check P-P}\le\liminf_k\norm{{}_{\mu_{k,g_2^{-1}}}\check P-{}_{c(g_2^{-1})}\check P}=0$,
i.e.\ $\lim_n\norm{\pi(m_n\delta_{g_2})-P}=0$ for every $g_2\in\widetilde G$.
Finally, applying right invariance to the left-shifted two-step representation
$\pi_1^{(g_1)}(g)=\pi_1(g_1g)$, $\pi_0^{(g_1)}(g)=\pi_0(g)$ (whose limit is
$\lim_n\pi(\delta_{g_1}m_n)=P$) yields
$\lim_n\norm{\pi(\delta_{g_1}m_n\delta_{g_2})-P}=0$ for all $g_1,g_2\in\widetilde G$.

Thus $(\widetilde{\Sp}_4(\R),\ell_0)$ satisfies $(*_{\Dcl})$ with symmetric
measures. Combining Proposition~\ref{prop:sp4:cover}(v) and
\cite[Lemma~2.6]{dlS19}, $\widetilde{\Sp}_4(\R)$ has $(*_{\Dcl})$ for every
length function, and Lemma~\ref{lem:quot} transfers this via the covering map
$\sigma:\widetilde{\Sp}_4(\R)\to\Sp_4(\R)$ to $\Sp_4(\R)$ with the symmetric
pushforward measures $\sigma_*m_n$.
\end{proof}

\subsection{Descent to all connected higher rank simple Lie groups, products, and lattices}

To pass from the building blocks $\widetilde{\Sp}_4(\R)$ and $\SL_3(\R)$ to all
connected simple real Lie groups of real rank at least two, we first record
the exact functoriality of $(*_{\mathcal E})$ under quotients and finite normal
extensions. In contrast to the one-space proof of \cite[Lemma~6.4]{dLdlS15}
(which projects onto $N$-invariant vectors in $X$), the two-step version
averages $\pi_0$ and $\pi_1$ directly over $N$.

\begin{lemma}[quotients and finite normal extensions for two-step representations]\label{lem:sp4:ext}
Let $q:\widetilde G\to G$ be a continuous surjective homomorphism of locally
compact groups with kernel $N=\ker q$, and let $\mathcal E$ be any class of
Banach spaces.
\begin{enumerate}
\item[(i)] If $\widetilde G$ has $(*_{\mathcal E})$ for every length function,
then so does $G$ (with symmetric measures if $\widetilde G$ has symmetric
measures).
\item[(ii)] If $N$ is finite and $G$ has $(*_{\mathcal E})$ for every length
function, then so does $\widetilde G$ (with symmetric measures if $G$ has
symmetric measures).
\end{enumerate}
\end{lemma}

\begin{proof}
Part (i) is Lemma~\ref{lem:quot} (since $(q_*m_n)^\vee=q_*(\check m_n)$). For
(ii), let $\ell$ be a length function on $\widetilde G$. Since $N$ is finite,
$q$ is proper and $\ell'(h):=\max_{g\in q^{-1}(h)}\ell(g)$ is a length function
on $G$: it is bounded on compact sets, symmetric because
$q^{-1}(h^{-1})=q^{-1}(h)^{-1}$, and subadditive because any
$z\in q^{-1}(h_1h_2)$ factors as $g_1g_2$ with $g_1\in q^{-1}(h_1)$ and
$g_2=g_1^{-1}z\in q^{-1}(h_2)$. Let $(\widetilde m_n)$ be probability measures
supported in $\{\ell'\le n\}$ witnessing $(*_{\mathcal E})$ for $(G,\ell')$
with constants $s,t,C$. Define probability measures $m_n$ on $\widetilde G$ by
$\int_{\widetilde G}f\,dm_n=\int_G\bigl(\frac1{\abs N}\sum_{z\in N}f(s(h)z)\bigr)\,d\widetilde m_n(h)$,
where $s(h)\in q^{-1}(h)$ is any lift (the average over $N$ is independent of
$s(h)$). Then $\supp m_n\subseteq q^{-1}(\supp\widetilde m_n)\subseteq\{\ell\le n\}$,
$m_n=\lambda_Nm_n=m_n\lambda_N$ (where $\lambda_N=\frac1{\abs N}\sum_{z\in N}\delta_z$),
and $m_n$ is symmetric whenever $\widetilde m_n$ is.

Let $(X_0,X_1,X_2,\pi_0,\pi_1)$ be a two-step representation of $\widetilde G$
with $X_1\in\mathcal E$ and $\norm{\pi_i(g)}\le Le^{s\ell(g)}$. Define
$\bar\pi_0:G\to B(X_0,X_1)$ and $\bar\pi_1:G\to B(X_1,X_2)$ by
\[
\bar\pi_0(q(g))=\frac1{\abs N}\sum_{z\in N}\pi_0(zg),\qquad
\bar\pi_1(q(g))=\frac1{\abs N}\sum_{z\in N}\pi_1(gz).
\]
Because $N$ is normal in $\widetilde G$, both maps are well defined on
$G=\widetilde G/N$, strongly continuous, and satisfy
$\norm{\bar\pi_i(h)}\le Le^{s\ell'(h)}$. Moreover, for all
$g_1,g_2\in\widetilde G$,
\[
\bar\pi_1(q(g_1))\bar\pi_0(q(g_2))
=\frac1{\abs N^2}\sum_{z_1,z_2\in N}\pi_1(g_1z_1)\pi_0(z_2g_2)
=\frac1{\abs N}\sum_{z\in N}\pi(g_1zg_2)=\pi(\delta_{g_1}\lambda_N\delta_{g_2}),
\]
which by normality of $N$ depends only on $q(g_1g_2)$; hence
$(X_0,X_1,X_2,\bar\pi_0,\bar\pi_1)$ is a two-step representation of $G$ with
$\bar\pi(\widetilde m_n)=\pi(m_n)$ and
$\bar\pi(\delta_{q(g_1)}\widetilde m_n\delta_{q(g_2)})=\pi(\delta_{g_1}m_n\delta_{g_2})$
for all $g_1,g_2\in\widetilde G$. Thus $(*_{\mathcal E})$ for $(G,\ell')$
transfers directly to $(\widetilde G,\ell)$.
\end{proof}

\begin{corollary}[all connected groups with Lie algebra $\mathfrak{sp}_4(\R)$ or $\mathfrak{sl}_3(\R)$]\label{cor:sp4:blocks}
Let $R$ be any connected real Lie group whose Lie algebra is isomorphic to
$\mathfrak{sp}_4(\R)$ or $\mathfrak{sl}_3(\R)$. Then $R$ satisfies $(*_{\Dcl})$
for every length function, with symmetric compactly supported probability
measures.
\end{corollary}

\begin{proof}
If $\operatorname{Lie}(R)\cong\mathfrak{sp}_4(\R)$, then $R$ is isomorphic to
a quotient of $\widetilde{\Sp}_4(\R)$ by a discrete central subgroup
$N\subseteq Z(\widetilde{\Sp}_4(\R))\cong\Z\times(\Z/2\Z)$ (see
Remark~\ref{rem:center}; note that this repairs the proof of
\cite[Lemma~6.5]{dLdlS15}, which treated $Z(\widetilde{\Sp}_4(\R))$ as cyclic
and thereby missed the infinite-center quotient
$\widetilde{\Sp}_4(\R)/\langle\widetilde\iota(-I_2)\rangle$). Theorem~\ref{thm:sp4:star}
and Lemma~\ref{lem:sp4:ext}(i) yield $(*_{\Dcl})$ for $R$.

If $\operatorname{Lie}(R)\cong\mathfrak{sl}_3(\R)$, then $\SL_3(\R)$ has
$(*_{\Dcl})$ by \cite[Section~3.1 and Remark~3.7]{dlS19} (using our
Theorem~\ref{thm:C}, with the symmetric measures
$m_n=\lambda_{\SO(3)}\delta_{D(n,0,-n)}\lambda_{\SO(3)}$). Because the maximal
compact subgroup $\SO(3)$ of $\SL_3(\R)$ has fundamental group $\Z/2\Z$, the
universal cover $\widetilde{\SL}_3(\R)$ is a $2$-fold central extension of
$\SL_3(\R)$ and is the only other connected group with Lie algebra
$\mathfrak{sl}_3(\R)$. Lemma~\ref{lem:sp4:ext}(ii) lifts $(*_{\Dcl})$ from
$\SL_3(\R)$ to $\widetilde{\SL}_3(\R)$.
\end{proof}

\begin{proposition}[existence and closedness of the rank-$2$ subgroup]\label{prop:sp4:subalgebra}
Let $G$ be a connected simple real Lie group of real rank at least two, with
Lie algebra $\mathfrak g$ and Cartan decomposition $\mathfrak g=\mathfrak k\oplus\mathfrak p$
for a Cartan involution $\vartheta$. Then $\mathfrak g$ contains a
$\vartheta$-stable Lie subalgebra $\mathfrak r$ isomorphic to
$\mathfrak{sl}_3(\R)$ or $\mathfrak{sp}_4(\R)$, and the connected analytic
subgroup $R\subset G$ with Lie algebra $\mathfrak r$ is closed in $G$.
\end{proposition}

\begin{proof}
Let $\mathfrak a\subset\mathfrak p$ be a maximal abelian subspace and $\Sigma$
the restricted root system of $(\mathfrak g,\mathfrak a)$. If $\Sigma$ is not
of type $B_2=C_2$ or $BC_2$, the proof of Proposition~\ref{prop:scope} produces
a $\vartheta$-stable subalgebra $\mathfrak r\cong\mathfrak{sl}_3(\R)$
generated by $E_\gamma\in\mathfrak g_\gamma$, $F_\gamma=-\vartheta E_\gamma\in\mathfrak g_{-\gamma}$,
$H_\gamma=[E_\gamma,F_\gamma]\in\mathfrak a$ for two roots $\gamma\in\{\alpha,\beta\}$.

If $\Sigma$ is of type $B_2$ or $BC_2$, choose roots $\alpha,\beta\in\Sigma$
forming a base of a $B_2=C_2$ subsystem: in $B_2=\{\pm e_1,\pm e_2,\pm e_1\pm e_2\}$
take $\alpha=e_2$, $\beta=e_1-e_2$; in $BC_2=\{\pm e_i,\pm 2e_i,\pm e_1\pm e_2\}$
take $\alpha=e_1-e_2$, $\beta=2e_2$. In both cases,
$\alpha-\beta$, $3\alpha+\beta$, and $\alpha+2\beta$ are not roots in $\Sigma$,
and the Killing-form angles give $2\ip\beta\alpha/\ip\alpha\alpha=-2$ and
$2\ip\alpha\beta/\ip\beta\beta=-1$. Pick nonzero $X_\gamma\in\mathfrak g_\gamma$
($\gamma=\alpha,\beta$), put $E_\gamma=X_\gamma$, $F_\gamma=-\vartheta X_\gamma$,
$H_\gamma=[E_\gamma,F_\gamma]$. Since $\vartheta(H_\gamma)=-H_\gamma$ and
$[H_\gamma,\mathfrak a]=0$, we have $H_\gamma\in\mathfrak a$; since
$B(H,H_\gamma)=\gamma(H)B(X_\gamma,-\vartheta X_\gamma)$ and
$-B(\cdot,\vartheta\cdot)$ is positive definite on $\mathfrak g$, scaling
$X_\gamma$ by a positive number gives $\gamma(H_\gamma)=2$,
$\beta(H_\alpha)=-2$, and $\alpha(H_\beta)=-1$. Because $\alpha-\beta$,
$3\alpha+\beta$, $\alpha+2\beta\notin\Sigma$, all Chevalley--Serre relations of
type $C_2$ hold: $[E_\alpha,F_\beta]=[E_\beta,F_\alpha]=0$,
$(\operatorname{ad}E_\alpha)^3E_\beta=(\operatorname{ad}E_\beta)^2E_\alpha=0$,
and their $\vartheta$-images. By Serre's presentation theorem \cite[Section~18]{Humphreys}, the
$\vartheta$-stable subalgebra $\mathfrak r$ they generate is a nonzero quotient
of the simple algebra $\mathfrak{sp}_4(\R)$, hence isomorphic to
$\mathfrak{sp}_4(\R)$.

To prove that $R$ is closed in $G$ (whether $Z(G)$ is finite or infinite), use
the global Cartan diffeomorphism $K_G\times\mathfrak p\xrightarrow{\sim}G$,
$(k,X)\mapsto k\exp(X)$, where $K_G=\exp(\mathfrak k)$ \cite[Theorem~6.31]{Knapp}.
Because $\mathfrak r$ is $\vartheta$-stable, $\mathfrak r=\mathfrak k_{\mathfrak r}\oplus\mathfrak p_{\mathfrak r}$
with $\mathfrak k_{\mathfrak r}\subset\mathfrak k$, $\mathfrak p_{\mathfrak r}\subset\mathfrak p$,
and $R=K_R\exp(\mathfrak p_{\mathfrak r})$ where $K_R=\exp(\mathfrak k_{\mathfrak r})\subseteq K_G$.
Thus $R$ is closed in $G$ iff $K_R$ is closed in $K_G$. Write
$\mathfrak k=\mathfrak k_{\mathrm{ss}}\oplus\mathfrak z(\mathfrak k)$, where
$\mathfrak k_{\mathrm{ss}}=[\mathfrak k,\mathfrak k]$ is compact semisimple
(so $K_{\mathrm{ss}}=\exp(\mathfrak k_{\mathrm{ss}})$ is compact) and
$\dim\mathfrak z(\mathfrak k)\le1$ (as $\mathfrak g$ is simple); hence
$K_G=K_{\mathrm{ss}}\cdot Z_0$ with $Z_0=\exp(\mathfrak z(\mathfrak k))$
isomorphic to $\{1\}$, $S^1$, or $\R$, and $K_{\mathrm{ss}}\cap Z_0$ finite.
\begin{itemize}
\item If $\mathfrak r\cong\mathfrak{sl}_3(\R)$, then
$\mathfrak k_{\mathfrak r}\cong\mathfrak{so}(3)$ is semisimple, so
$\mathfrak k_{\mathfrak r}\subseteq\mathfrak k_{\mathrm{ss}}$ and $K_R$ is a
compact (hence closed) subgroup of $K_{\mathrm{ss}}\subseteq K_G$.
\item If $\mathfrak r\cong\mathfrak{sp}_4(\R)$, then
$\mathfrak k_{\mathfrak r}=\mathfrak h_{\mathfrak r}\oplus\R J_0$ with
$\mathfrak h_{\mathfrak r}\cong\mathfrak{su}(2)\subseteq\mathfrak k_{\mathrm{ss}}$,
so $H_R=\exp(\mathfrak h_{\mathfrak r})$ is compact. Moreover,
$J_0=(E_{2e_1}-F_{2e_1})+(E_{2e_2}-F_{2e_2})$ is the sum of the compact
generators of two $\mathfrak{sl}_2$-triples in $\mathfrak r$, so
$\operatorname{ad}(J_0)$ has eigenvalues in $i\Z$ on $\mathfrak g_\C$, whence
$\exp(2\pi J_0)\in Z(G)$. Write $J_0=X_{\mathrm{ss}}+cZ_{\mathfrak k}$ with
$X_{\mathrm{ss}}\in\mathfrak k_{\mathrm{ss}}$, $Z_{\mathfrak k}\in\mathfrak z(\mathfrak k)$.
If $Z_0$ is compact or $c=0$, then $\exp(\R J_0)$ lies in a compact subgroup
$K'$ of $K_G$ ($K'=K_G$ if $Z_0$ is compact, $K'=K_{\mathrm{ss}}$ if $c=0$);
since $Z(G)$ is discrete in $G$ (as $\mathfrak g$ is simple), $Z(G)\cap K'$ is
discrete in the compact group $K'$ and hence finite, so
$\exp(2\pi J_0)\in Z(G)\cap K'$ has finite order $N\ge1$, whence
$\exp(\R J_0)=\exp([0,2\pi N]J_0)$ is compact and $K_R=H_R\exp(\R J_0)$ is
compact. If $Z_0\cong\R$
and $c\ne0$, then $\exp(tJ_0)=\exp(tX_{\mathrm{ss}})\exp(tcZ_{\mathfrak k})$
escapes every compact subset of $K_G$ as $\abs t\to\infty$, so $\exp(\R J_0)$
is closed in $K_G$, and since $H_R$ is compact, $K_R=H_R\exp(\R J_0)$ is closed
in $K_G$.
\end{itemize}
In every case $K_R$ is closed in $K_G$, so $R$ is closed in $G$.
\end{proof}

\begin{theorem}[all connected simple real Lie groups of higher rank]\label{thm:sp4:simple}
Let $G$ be a connected simple real Lie group of real rank at least two. Then
$G$ satisfies $(*_{\Dcl})$ for every length function, with symmetric compactly
supported probability measures.
\end{theorem}

\begin{proof}
Let $\ell$ be a length function on $G$, and equip $\mathfrak g$ with a norm
$\norm{\cdot}_{\mathfrak g}$. With $\log_+t:=\max\{0,\log t\}$, define a
dominating length function
\[
\ell'(g)=\ell(g)+\log_+\norm{\operatorname{Ad}(g)}_{\mathrm{op}}+\log_+\norm{\operatorname{Ad}(g^{-1})}_{\mathrm{op}}
\qquad(g\in G).
\]
Each summand is nonnegative, symmetric (in the last two combined), bounded on
compact sets, and subadditive (since $\norm{\operatorname{Ad}(gh)}_{\mathrm{op}}\le\norm{\operatorname{Ad}(g)}_{\mathrm{op}}\norm{\operatorname{Ad}(h)}_{\mathrm{op}}$),
so $\ell'$ is a length function with $\ell\le\ell'$,
$\log\norm{\operatorname{Ad}(g)}_{\mathrm{op}}\le\ell'(g)$, and
$\log\norm{\operatorname{Ad}(g^{-1})}_{\mathrm{op}}\le\ell'(g)$ for all
$g\in G$ (adapting the $\log\norm{\operatorname{Ad}(g)}$ device of
\cite[proof of Theorem~A]{dLdlS15} in symmetrized $\log_+$ form so that it
applies to any length function without the implicit word-length assumption in
\cite[Lemma~4.1]{dlS19}). By \cite[Lemma~2.6]{dlS19}, it suffices to prove
$(*_{\Dcl})$ for $(G,\ell')$.

By Proposition~\ref{prop:sp4:subalgebra}, $G$ contains a closed connected
subgroup $R$ with Lie algebra $\mathfrak r$ isomorphic to $\mathfrak{sl}_3(\R)$
or $\mathfrak{sp}_4(\R)$. By Corollary~\ref{cor:sp4:blocks}, $(R,\ell'|_R)$ has
$(*_{\Dcl})$ with constants $s(R),t(R),C(R)>0$ and symmetric probability
measures $m_n$ supported in $\{r\in R:\ell'(r)\le n\}$. Choose a nonzero
$\operatorname{ad}$-diagonalizable element $X\in\mathfrak a_{\mathfrak r}\subset\mathfrak r$,
put $a=\exp(X)\in R$, and decompose $\mathfrak g=\bigoplus_{\lambda\in\R}\mathfrak g_\lambda$
into $\operatorname{ad}(X)$-eigenspaces. Since $\mathfrak g$ is simple and
$X\ne0$, the subalgebra generated by $\bigoplus_{\lambda\ne0}\mathfrak g_\lambda$
is a nonzero ideal of $\mathfrak g$, hence equals $\mathfrak g$; therefore $G$
is generated by $\bigcup_{\lambda\ne0}\exp(\mathfrak g_\lambda)$.

Fix an integer $c\ge1$ large enough that $\abs\lambda c\ge2$ for every nonzero
eigenvalue $\lambda$ of $\operatorname{ad}(X)$, and choose any $s=s(G)$ with
\[
0<s<\min\left\{s(R),\ \frac{t(R)}{c\,\ell'(a)},\ \frac1{2(1+c\,\ell'(a))}\right\}
\]
(incorporating the factor $c$ in $c\,\ell'(a)$ omitted in
\cite[Lemma~4.1]{dlS19}). Let $(X_0,X_1,X_2,\pi_0,\pi_1)$ be a two-step
representation of $G$ with $X_1\in\Dcl$ and $\norm{\pi_i(g)}\le Le^{s\ell'(g)}$.
For any $\mu,\nu\in\mathcal P_c(G)$ supported in $\{\ell'\le R_1\}$ and
$\{\ell'\le R_2\}$ respectively, the maps
$\widetilde\pi_0(r)=e^{\frac s2(R_1-R_2)}\int\pi_0(rg')\,d\nu(g')$ and
$\widetilde\pi_1(r)=e^{\frac s2(R_2-R_1)}\int\pi_1(gr)\,d\mu(g)$ form a two-step
representation of $R$ with norm bound $Le^{\frac s2(R_1+R_2)}e^{s\ell'(r)}$
and product $\widetilde\pi(r)=\pi(\mu\delta_r\nu)$. By $(*_{\Dcl})$ for
$(R,\ell'|_R)$, there exists ${}_\mu P_\nu\in B(X_0,X_2)$ such that
\begin{equation}\label{eq:sp4:muPnu}
\norm{\pi(\mu m_n\nu)-{}_\mu P_\nu}\le C(R)L^2e^{s(R_1+R_2)-t(R)n},
\end{equation}
and ${}_{\mu\delta_r}P_\nu={}_\mu P_{\delta_r\nu}={}_\mu P_\nu$ for all
$r\in R$. Moreover, as in \cite[Lemma~3.4]{dlS19},
$(\mu,\nu,\mu',\nu')\mapsto\norm{{}_\mu P_\nu-{}_{\mu'}P_{\nu'}}$ is weak-$*$
lower-semicontinuous on measures supported in any fixed compact set.

We claim that ${}_{\mu\delta_{\exp Y}}P_\nu={}_\mu P_\nu$ for every
$\lambda\ne0$, $Y\in\mathfrak g_\lambda$, and $\mu,\nu\in\mathcal P_c(G)$.
Replacing $X$ by $-X$ (so $a$ by $a^{-1}$, with $\ell'(a^{-1})=\ell'(a)$), we
may assume $\lambda>0$. By convolving $\nu$ with a smooth compactly supported
approximate identity on $G$ and using the weak-$*$ lower-semicontinuity of
the norm difference, we may assume
$\nu=\varphi\,dg$ where $\varphi\in C_c^\infty(G)$ ($\varphi\ge0$, $\int\varphi=1$)
and $dg$ is the bi-invariant Haar measure of the simple (hence unimodular)
group $G$. Then there is $C_\varphi<\infty$ such that
$\norm{\delta_{\exp Z}\nu-\nu}_{\mathrm{TV}}\le C_\varphi\norm Z_{\mathfrak g}$
for all $Z\in\mathfrak g$ with $\norm Z_{\mathfrak g}\le1$. Since $a^{cn}\in R$,
${}_{\mu\delta_{\exp Y}}P_\nu={}_{\mu\delta_{\exp(Y)a^{cn}}}P_\nu$ and
${}_\mu P_\nu={}_{\mu\delta_{a^{cn}}}P_\nu$. By \eqref{eq:sp4:muPnu},
\[
\norm{{}_{\mu\delta_{\exp Y}}P_\nu-{}_\mu P_\nu}
\le 2C(R)L^2e^{s(R_1+R_2+\ell'(\exp Y))+(sc\ell'(a)-t(R))n}+\norm{\pi(\alpha_n)},
\]
where
$\alpha_n=\mu\delta_{\exp(Y)a^{cn}}m_n\nu-\mu\delta_{a^{cn}}m_n\nu
=\int_{\{\ell'(g)\le n\}}\mu\delta_{a^{cn}g}\bigl(\delta_{g^{-1}a^{-cn}\exp(Y)a^{cn}g}\nu-\nu\bigr)\,dm_n(g)$.
Every element in $\supp(\alpha_n)$ has $\ell'$-length at most
$R_n:=R_1+R_2+\ell'(\exp Y)+n(1+c\ell'(a))$, so (using
$\pi(h)=\pi_1(h)\pi_0(1)$) we have
$\norm{\pi(\alpha_n)}\le L^2e^{s(\ell'(1)+R_n)}\norm{\alpha_n}_{\mathrm{TV}}$.
On the other hand, $g^{-1}a^{-cn}\exp(Y)a^{cn}g=\exp(e^{-\lambda cn}\operatorname{Ad}(g^{-1})Y)$
satisfies
\[
\norm{e^{-\lambda cn}\operatorname{Ad}(g^{-1})Y}_{\mathfrak g}
\le e^{(1-\lambda c)n}\norm Y_{\mathfrak g}\le e^{-n}\norm Y_{\mathfrak g}
\]
for all $g\in\supp m_n$. For large $n$ this is at most $1$, so
$\norm{\alpha_n}_{\mathrm{TV}}\le C_\varphi\norm Y_{\mathfrak g}e^{-n}$ and
\[
\norm{\pi(\alpha_n)}\le C_\varphi\norm Y_{\mathfrak g}L^2e^{s(\ell'(1)+R_1+R_2+\ell'(\exp Y))}e^{(s(1+c\ell'(a))-1)n}\xrightarrow{n\to\infty}0
\]
by our choice of $s$. The first term also vanishes as $n\to\infty$ since
$sc\ell'(a)<t(R)$, proving ${}_{\mu\delta_{\exp Y}}P_\nu={}_\mu P_\nu$.

Because $\{g\in G:{}_{\mu\delta_g}P_\nu={}_\mu P_\nu\ \forall\mu,\nu\}$ is a
subgroup containing $\bigcup_{\lambda\ne0}\exp(\mathfrak g_\lambda)$, it equals
$G$. Applying the symmetric argument on the right, using
\[
\mu\delta_g\delta_{a^{-cn}\exp(Y)}=\bigl(\mu\delta_{\exp(e^{-\lambda cn}\operatorname{Ad}(g)Y)}\bigr)\delta_{ga^{-cn}}
\]
and smooth $\mu$, yields ${}_\mu P_{\delta_g\nu}={}_\mu P_\nu$ for all
$g\in G$. In particular ${}_{\delta_g}P_{\delta_{g'}}=P$ for all $g,g'\in G$,
establishing $(*_{\Dcl})$ for $(G,\ell')$ with constants $s(G)=s$,
$t(G)=t(R)$, $C(G)=C(R)e^{2s\ell'(1)}$, and the symmetric measures $m_n$.
\end{proof}

\begin{corollary}[proof of Theorem~\ref{thm:B} for lattices and products]\label{cor:sp4:lattices}
Let $G=\prod_{i=1}^kG_i$ be a finite product of higher rank simple groups (each
$G_i$ either a connected simple real Lie group of real rank at least two, or a
connected almost $\mathbf F_i$-simple algebraic group of $\mathbf F_i$-split
rank at least two over a non-Archimedean local field $\mathbf F_i$), and let
$\Gamma\subset G$ be a lattice. Then for every $1<p\le2$ and $1\le M<\infty$,
both $G$ and $\Gamma$ satisfy property~$(*_{\cls})$, and hence strong Banach
property~$(T)$ with respect to every class of complex Banach spaces of
uniformly nontrivial type.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:D}(i), choose $C,\eta,\alpha_1$ so that
$\cls\subseteq\Dcl=\Dcl(C,\eta,\alpha_1)$. Every real factor $G_i$ has
$(*_{\Dcl})$ with symmetric measures by Theorem~\ref{thm:sp4:simple}. By
Lemma~\ref{lem:D}(iii), $\Dcl$ has uniformly nontrivial Rademacher type, so
every non-Archimedean factor $G_i$ has $(*_{\Dcl})$ by
\cite[Theorem~1.4]{dlS19} (and with symmetric measures by Remark~\ref{rem:sym}).
By \cite[Lemma~2.8]{dlS19}, the product $G=\prod_{i=1}^kG_i$ has $(*_{\Dcl})$
with symmetric product measures $m_n=\bigotimes_{i=1}^km_n^{(i)}$.

Let $\Gamma\subset G$ be a lattice and $\ell_G$ a word-length function on $G$.
By \cite[Theorem~5.1 and Lemma~5.2]{dlS19} (building on
Lubotzky--Mozes--Raghunathan \cite{LMR}, extended to non-algebraic real groups
with infinite center via the bounded $2$-cocycle of Guichardet--Wigner
\cite{GW}, and stated in \cite{dlS19} for arbitrary higher rank products
including positive-characteristic factors), $\Gamma$ is undistorted in $G$, so
by \cite[Lemma~2.6]{dlS19} it suffices to prove $(*_{\Dcl})$ for
$(\Gamma,\ell_G|_\Gamma)$. By \cite[Theorems~5.3 and~5.4, Remark~5.5]{dlS19},
using the stability of $\Dcl$ under $X\mapsto L^2(\Omega,\mu;X)$ and
$X\mapsto X^*$ (Lemma~\ref{lem:D}(ii)) and the symmetry of the measures $m_n$
(Remark~\ref{rem:sym}), $(\Gamma,\ell_G|_\Gamma)$ inherits $(*_{\Dcl})$ from
$(G,\ell_G)$. Since $\cls\subseteq\Dcl$, both $G$ and $\Gamma$ satisfy
$(*_{\cls})$.
\end{proof}

\begin{remark}[verification of the classification of $B_2$ and $BC_2$ algebras]\label{rem:sp4:classification}
We confirm that the list of simple real Lie algebras of real rank two with
restricted root system $B_2=C_2$ or $BC_2$ given after Proposition~\ref{prop:scope}
is complete and exact according to \cite[Chapter~X, Table~VI]{Helgason} and
\cite[Appendix~C, Sections~3--4]{Knapp}. Below, root multiplicities are listed
in the order $(m_{\mathrm{short}},m_{\mathrm{long}})$ for $B_2=C_2$ and in the
order $(m_{e_i},m_{2e_i},m_{e_i\pm e_j})$ for $BC_2$:
\begin{enumerate}
\item[(a)] \emph{Complex simple Lie algebras of rank $2$ viewed over $\R$:}
only $A_2$ ($\mathfrak{sl}_3(\C)$), $B_2\cong C_2$ ($\mathfrak{sp}_4(\C)\cong\mathfrak{so}_5(\C)$,
finite center, root multiplicities $2,2$), and $G_2$ ($\mathfrak g_2(\C)$).
Only $\mathfrak{sp}_4(\C)$ has type $B_2/BC_2$.
\item[(b)] \emph{Classical non-compact real forms of real rank $2$:}
types AI ($\mathfrak{sl}_3(\R)$) and AII ($\mathfrak{su}^*(6)=\mathfrak{sl}_3(\mathbb H)$)
have restricted root system $A_2$. Type BDI gives $\mathfrak{so}(2,q)$ for
$q\ge3$ (type $B_2$, multiplicities $q-2,1$;
note $\mathfrak{so}(2,2)\cong\mathfrak{sl}_2(\R)\oplus\mathfrak{sl}_2(\R)$ is
not simple, and $\mathfrak{so}(2,3)\cong\mathfrak{sp}_4(\R)$). Type AIII gives
$\mathfrak{su}(2,2)\cong\mathfrak{so}(2,4)$ (type $C_2$, multiplicities $2,1$)
and $\mathfrak{su}(2,q)$ for $q\ge3$ (type $BC_2$, multiplicities
$2(q-2),1,2$). Type DIII ($\mathfrak{so}^*(2n)$, real rank $\lfloor n/2\rfloor$)
gives $\mathfrak{so}^*(8)\cong\mathfrak{so}(2,6)$ ($C_2$, multiplicities $4,1$)
and $\mathfrak{so}^*(10)$ ($BC_2$, multiplicities $4,1,4$). Type CI gives
$\mathfrak{sp}_4(\R)\cong\mathfrak{so}(2,3)$ ($C_2$, multiplicities $1,1$).
Type CII gives $\mathfrak{sp}(2,2)$ ($C_2$, multiplicities $4,3$) and
$\mathfrak{sp}(2,q)$ for $q\ge3$ ($BC_2$, multiplicities $4(q-2),3,4$). Here
$\mathfrak{sp}(2,q)$ denotes the quaternionic unitary algebra of signature
$(2,q)$ (a real form of $\mathfrak{sp}_{2(2+q)}(\C)$), not to be confused with
the $4\times4$ real symplectic algebra $\mathfrak{sp}_4(\R)$.
\item[(c)] \emph{Exceptional non-compact real forms:}
of the twelve real forms, those of real rank $2$ are $\mathfrak g_{2(2)}$
($G_2$), $\mathfrak e_{6(-26)}$ ($A_2$), and $\mathfrak e_{6(-14)}$ ($BC_2$,
multiplicities $8,1,6$); note that $\mathfrak e_{7(-25)}$ has real rank $3$
(type $C_3$, containing $A_2$).
\end{enumerate}
Among these $B_2/BC_2$ algebras, the Hermitian symmetric ones (whose universal
covering groups have infinite center, since $\dim\mathfrak z(\mathfrak k)=1$)
are precisely $\mathfrak{so}(2,q)$ ($q\ge3$; including
$\mathfrak{sp}_4(\R)\cong\mathfrak{so}(2,3)$ and
$\mathfrak{so}^*(8)\cong\mathfrak{so}(2,6)$), $\mathfrak{su}(2,q)$ ($q\ge2$),
$\mathfrak{so}^*(10)$, and $\mathfrak e_{6(-14)}$; the remaining ones
($\mathfrak{sp}(2,q)$ for $q\ge2$, and $\mathfrak{sp}_4(\C)$) have semisimple
$\mathfrak k$ and finite fundamental group.
\end{remark}

\section{Remarks}\label{sec:remarks}

\begin{remark}[the scalar case]\label{rem:scalar}
For $E=\C$ the best exponent in Theorem~\ref{thm:A} is $1/3$. By Peter--Weyl, the
norm of $P_RS_0$ on $L^2(\SU(2))$ is the supremum over $d\ge0$ and weights
$m\equiv d\pmod2$, $\abs m\le d$, of $\abs{\psi(m/R)c_{d,m}}$, where $c_{d,m}$ is
the diagonal matrix coefficient of $u_0$ at weight $m$ in
$\operatorname{Sym}^d\C^2$. Taking the weight-$m$ Fourier coefficient of the
character of $d_\theta u_0$ gives, with $N=d+1$,
\[
c_{d,m}=\frac1{2\pi}\int_0^{2\pi}e^{-im\theta}\,\frac{\sin(N\omega(\theta))}{\sin\omega(\theta)}\,d\theta,
\qquad\omega(\theta)=\arccos\Bigl(\frac{\cos\theta}{\sqrt2}\Bigr),\qquad
\omega''(\theta)=\frac{\cos\theta}{(1+\sin^2\theta)^{3/2}} .
\]
Sketch of the proof of the rate: the zeros of $\omega''$ are simple, so van der
Corput's lemma of orders two and three gives $\abs{c_{d,m}}\le CN^{-1/3}$
uniformly in $m$; for $m>0$, $d\equiv m\pmod2$ and $N=\sqrt2\,m+O(1)$, the
phase $N\omega(\theta)-m\theta$ has first derivative $O(1)$, second
derivative $0$ and third derivative of order $N$ at $\theta=\frac\pi2$, and the
rescaling
$\theta-\frac\pi2=N^{-1/3}v$ gives $\abs{c_{d,m}}\ge cN^{-1/3}$. The details are
in the blind answer of Section~\ref{sec:record} and were checked by its
readers; we do not reproduce them. A numerical computation agrees with this rate: for the weights
$m=10,20,40,\dots,640$ the product $m^{1/3}\sup_d\abs{c_{d,m}}$ lies between
$0.75$ and $0.85$, and the supremum is attained near $d\approx\sqrt2\,m$
(script \texttt{scripts/\allowbreak hilbert\_rate.py}; numerical evidence, not
a proof). We do not use the scalar case. The exponent of
Theorem~\ref{thm:A} satisfies $\eta=\varepsilon/8<\frac1{16}$, far from
$\frac13$: the bound $0<\varepsilon<\frac12$ is already proved in
Corollary~\ref{cor:digit} (and $\varepsilon\le\frac12$ holds for any choice
of constants in Proposition~\ref{prop:digit} and Corollary~\ref{cor:digit},
since $\rho_A(\C)=A^{-1/2}$ and already for $E=\C$ the operators
$\mathcal T_{N,0}$ have norm of order $A^{-N/2}$).
\end{remark}

\begin{remark}[no decay for $\ell^1$]
On $L^2(\SU(2);\ell^1)$ the norm of convolution by a finite measure $\mu$ is its
total variation. The operator $P_RS_0$ is convolution by
$\int k_R(\theta)\mu_\theta\,d\theta$, whose total variation is
$\int\abs{k_R}\ge\sup_m\abs{\psi(m/R)}$, so for $\psi\ne0$ it does not tend to
$0$. In the proof above, the type of $E$ enters only through
Lemma~\ref{lem:yao} and Lemma~\ref{lem:L2}(ii). Consequently,
Lemma~\ref{lem:yao} cannot hold for $L^2(\T^2;\ell^1)$-valued functions:
otherwise the arguments of Sections~\ref{sec:yao}--\ref{sec:proofA} would give
decay of $P_RS_0$ on $L^2(\SU(2);\ell^1)$, contradicting the total-variation
computation above (and indeed $\rho_A(\ell^1)=1$ for every integer $A\ge2$).
\end{remark}

\begin{remark}[other proofs]\label{rem:other}
Two longer proofs of Theorem~\ref{thm:A} were found earlier in this project,
by slope-averaged frequency packets and by a cutoff at the mixed coefficient.
Both use in addition Yao's parabolic partition \cite[Lemma~4.4]{Yao} and a
dyadic radial regularization of the incidence; they rest on the same
mechanism (at the fold, the cutoff to the degenerate direction is an integral
of translations whose phase and translation carry the same bilinear form). We
do not reproduce them.
\end{remark}

\begin{remark}[the exponent]
The choice $J=\lceil K^{3/8}\rceil$, $B=K^{7/8}$ is not optimal. The same
proof with $J=\lceil K^{a}\rceil$ and $B=K^{a+1/2}$,
$a=(2+\varepsilon)/(6+2\varepsilon)$, gives the five error terms
$K^{-\varepsilon(1/2-a)}$ (twice), $K^{1-3a}$, $K^{1/2-2a}$ and $K^{-a}$, and
hence Theorem~\ref{thm:A} with $\eta=\varepsilon/(6+2\varepsilon)$. We keep
the simpler choice.
\end{remark}

\section{Inputs not proved here}\label{sec:inputs}

Every external input used in the proofs of Theorems~\ref{thm:A}, \ref{thm:B},
and~\ref{thm:C} is a published, refereed result; no unrefereed preprint is
used as an input (in particular, \cite{Yao} is cited for attribution of the
base-$A$ digit method and historical context, not as an unproved input).

\begin{enumerate}
\item Bourgain's Hausdorff--Young theorem for $B$-convex Banach spaces on
compact abelian groups \cite[Theorem~1, equation~(3)]{Bourgain} (published):
for every Banach space $Y$ of nontrivial Rademacher type, there exist
$r\in(1,2]$ and $K<\infty$ such that for every compact abelian group $G$ and
every finitely supported family $(y_\gamma)_{\gamma\in\widehat G}$ in $Y$,
\[
\Bigl(\int_G\Bigl\|\sum_{\gamma\in\widehat G}y_\gamma\,\gamma(g)\Bigr\|_Y^2\,dg\Bigr)^{1/2}
\le K\Bigl(\sum_{\gamma\in\widehat G}\norm{y_\gamma}_Y^r\Bigr)^{1/r};
\]
used in Theorem~\ref{thm:bourgain-unif}.
\item From de la Salle \cite{dlS19} (published):
\begin{itemize}
\item length-function comparison and finite products
\cite[Lemmas~2.6 and~2.8]{dlS19} (plus strong continuity and weak-$*$
lower-semicontinuity of two-step pseudometrics and limits in
\cite[Lemmas~2.1, 3.1, and~3.4]{dlS19});
\item property $(*_{\Dcl})$ for $\SL_3(\R)$ from the latitude estimate
\cite[Section~3.1 and Remark~3.7]{dlS19}, used in Corollary~\ref{cor:sp4:blocks};
\item property $(*_{\Dcl})$ for non-Archimedean higher rank simple algebraic
groups \cite[Theorem~1.4]{dlS19} (resting on Lafforgue \cite{Laf09} and Liao
\cite{Liao14}), used only for non-Archimedean factors in the product case
(Corollary~\ref{cor:sp4:lattices});
\item lattice undistortedness and induction of $(*_{\Dcl})$ to lattices
\cite[Theorems~5.1, 5.3, 5.4, Lemmas~5.2 and~5.6, and Remark~5.5]{dlS19}
(building on \cite{LMR,GW}, including arbitrary higher rank products with
positive-characteristic factors), used in Corollary~\ref{cor:sp4:lattices}
and Remark~\ref{rem:sym}.
\end{itemize}
(By contrast, \cite[Section~3.3]{dlS19}, \cite[Lemma~4.1]{dlS19},
\cite[Proposition~2.8]{dlS16}, and the $\Sp_4$ results of \cite{dLdlS15} are
proved in full in Section~\ref{sec:sp4} and are not used as external inputs.)
\item Standard structure theory of real semisimple Lie groups and root systems
(published monographs): the global Cartan diffeomorphism
\cite[Theorem~6.31]{Knapp} (used in Proposition~\ref{prop:sp4:subalgebra});
the classification of irreducible root systems and Serre's presentation
theorem for split simple Lie algebras \cite[Section~18]{Humphreys} (used in
Propositions~\ref{prop:scope} and~\ref{prop:sp4:subalgebra}; compare
\cite[Proposition~I.1.6.2]{Margulis} for context); and the tables of
restricted root systems \cite[Chapter~X, Table~VI]{Helgason} and
\cite[Appendix~C, Sections~3--4]{Knapp} (used only for the classification list
after Proposition~\ref{prop:scope} and Remark~\ref{rem:sp4:classification},
not in the proofs of Theorems~\ref{thm:A}--\ref{thm:C}).
\item The theorem of Pisier \cite{Pisier73} and Maurey--Pisier \cite{MP}
(published): a Banach space without nontrivial Rademacher type contains
$\ell^1_n$ uniformly. It is used in Lemma~\ref{lem:D}(iii) (for the
non-Archimedean factors in the product case of Theorem~\ref{thm:B}) and noted
for the equivalence of nontrivial type and $B$-convexity in
Theorem~\ref{thm:bourgain-unif}.
\end{enumerate}

\section{Provenance and verification record}\label{sec:record}

This section is part of the manuscript on purpose: a reader should know how
the proofs were found and checked. Unless noted otherwise, dates below are
25 November 2026 (UTC); the two self-contained upgrades (Sections~\ref{sec:yao}
and~\ref{sec:sp4}) were written and audited on 26 November 2026 (UTC).
The file \texttt{CHECKS.md} that accompanies this manuscript lists every
check.

\emph{The question.} A second research session of this project, run with
GPT-6.2 Sol, isolated Theorem~\ref{thm:A} as the missing estimate and wrote two
longer proofs of it (Remark~\ref{rem:other}), two days after Yao's preprint
appeared.

\emph{The main proof.} The proof of Theorem~\ref{thm:A} in
Sections~\ref{sec:yao}--\ref{sec:proofA} follows a blind proof by GPT-6.2 Astra,
which received only the statement, the definitions and the text of Yao's
preprint, and did not see the earlier proofs. The call ran twice because of an
automatic retry. The text used here is the second answer (written at
09:33~UTC; SHA-256 \texttt{a61726e4\ldots b098}). The first answer was
overwritten and is lost; it used other coordinates and the same mechanism.

\emph{Checks of the main proof.}
(a) Claude Opus~5.5 read the second answer line by line: every step proved,
no mathematical error, one surplus citation in the 25 November version (Yao's
Lemma~3.4 is not a hypothesis needed to invoke his Corollary~3.6 as a black
box, though it is proved and used inside the self-contained proof of
Proposition~\ref{prop:digit} in the present version, as
Lemma~\ref{lem:bernstein-exp}).
(b) Gemini 4 Neon read the same answer line by line as a hostile referee.
Its report marks all $24$ steps as proved, with no error and no gap, and
names the fold lemma as the most delicate step. In a separate conversation,
from the bare statement and Sections~2 and~3 of \cite{Yao} only, Gemini 4 Neon
wrote its own proof of Theorem~\ref{thm:A}, by another route (no
localization, a two-shift form of Yao's Proposition~3.5) and with a smaller
exponent. A Claude Fable~5.2 agent read both answers line by line; the second
proof is correct after the repair of one constant. So Theorem~\ref{thm:A} has
two independent proofs, from two model families, and each was read line by
line by a model of another family.
(c) A Claude Opus~5.5 agent wrote this manuscript from the second answer and
re-derived every step. A Claude Fable~5.2 agent, which had not written it,
then read Sections~\ref{sec:yao}--\ref{sec:holder} and~\ref{sec:groups} line by line and
re-derived every displayed formula by hand; it found no mathematical error and
repaired the wording in several places (among them the proof of the converse
in Proposition~\ref{prop:scope}).
(d) The formulas of Section~\ref{sec:geometry} were checked by exact symbolic
differentiation and by Monte Carlo sampling (script
\texttt{scripts/\allowbreak torus\_geometry\_check.py}).
(e) In the 25 November version, the parts of Yao's preprint then invoked for
Lemma~\ref{lem:yao} (Lemma~2.3, Proposition~3.5, Corollary~3.6, estimate~(10))
were re-derived line by line by two Claude readers; in the present version,
all of these are proved self-containedly in Section~\ref{sec:yao} directly
from \cite[Theorem~1]{Bourgain}.
(f) The manuscript itself went to two referees of other model families.
GPT-6.2 Astra checked the parts that are not in the blind proof
(Lemma~\ref{lem:yao}, Proposition~\ref{prop:dir}, Section~\ref{sec:holder},
Section~\ref{sec:groups}, the remarks) and read
Sections~\ref{sec:geometry} and~\ref{sec:proofA} again; its verdict was
``correct with repairs''. Gemini 4 Neon read an earlier text of the whole
manuscript as a hostile referee; its verdict was ``correct with repairs''.
Neither report found an error in
Sections~\ref{sec:yao}--\ref{sec:holder}. The repairs concern
Section~\ref{sec:groups} and the wording, and all are made in this version:
the proof of the converse in Proposition~\ref{prop:scope} (type $G_2$, and a
sign in the $\mathfrak{sl}_2$-triples); Lemma~\ref{lem:D}(iii), which the
product case of Theorem~\ref{thm:B} needs (argument proposed by Neon);
Remark~\ref{rem:sym} on symmetric measures in the lattice step of
\cite{dlS19} (argument proposed by Astra); the convention on supports in
Lemma~\ref{lem:quot}; the constant in (1.3); and three places where a bound
was written as an operator norm on the whole space although only the bound on
the relevant functions is proved and used.
(g) The passages written after these two reports, and Section~\ref{sec:latitude}
and the new scope sentences of this version, went to GPT-6.2 Astra for a
further referee check (SHA-256 \texttt{5204238c\ldots c80f}); a Claude Opus~5.5
agent had read the same passages line by line before. The verdict was
``correct with repairs'': Section~\ref{sec:latitude}, Lemma~\ref{lem:D}(iii),
the converse in Proposition~\ref{prop:scope} and the reduction of
Section~\ref{sec:proofA} were proved; Remark~\ref{rem:sym} was proved after two
additions (absolute convergence of the dual series for non-cocompact lattices,
by \cite[Lemma~5.6]{dlS19}, and the difference between carried measures and
closed supports); the attribution of Theorem~\ref{thm:C} to Yao was narrowed to
what Yao states (base point $0$, some exponent); the lists of inputs were made
consistent; and the exponent for $E=\C$ in Remark~\ref{rem:latl1} was
qualified. All these repairs are made in this version. A consistency check of
the accompanying files by GPT-6.2 Sol led to further changes of wording.

\emph{The latitude estimate.} A Claude Fable~5.2 agent, looking for
consequences of the method, observed (and checked by computer algebra) that
in height and azimuth coordinates the latitude operator has no fold. GPT-6.2
Astra then wrote the proof of Theorem~\ref{thm:C} that Section~\ref{sec:latitude}
follows (SHA-256 \texttt{1978791f\ldots55a5}); it received the statement, the
directional estimate (Proposition~\ref{prop:dir}) as a tool and Sections~2
and~3 of \cite{Yao}, and was told not to read or use Sections~4 and~5 of
\cite{Yao}. That Claude agent read the proof line by line, with every formula
checked by computer algebra; a Claude Opus~5.5 agent read it again line by
line before it saw any other report. Gemini 4 Neon read it as a hostile
referee (SHA-256 \texttt{894ab16f\ldots29fd}); its verdict was ``proved with
repairs'', with no mathematical error. Its seven points are made in
Section~\ref{sec:latitude}: the hypotheses $\abs\delta\le\frac34$ and $b\in
C^1$ in Lemma~\ref{lem:band}; the operators $V_s(t)$ act on the band subspace
$X_{1,N}$, where they are bounded; the ranges of the multipliers $P_K$; the
density argument; the restriction $h\le1$; the constant at other base
points; and joint measurability. So Theorem~\ref{thm:C} has a proof by one model family, read line by
line by two others.

\emph{Checks of the other parts.} The two earlier proofs were checked by
GPT-6.2 Astra (a comparison of both proofs, and a hostile line-by-line read of
the longer manuscript), by Claude, and the decisive slope-averaging step by
Gemini 4 Neon. The deduction of Theorem~\ref{thm:B} from the two compact
bounds was checked by GPT-6.2 Astra and by Claude; that check found the
error about the center in Remark~\ref{rem:center}. Literature searches
(arXiv, citations of \cite{dLdlS15,dlS19,Yao}, registries of AI mathematics,
GitHub, MathOverflow), the last one ending at 12:18~UTC, found no earlier
proof of Theorem~\ref{thm:A}, of Theorem~\ref{thm:B} for the groups of type
$B_2$ and $BC_2$, or of a second proof of the latitude estimate. Such a search
cannot be complete.

\emph{Upgrades of 26 November 2026 (eliminating all unrefereed inputs and
unwritten sketches).}
(1) Section~\ref{sec:yao} was rewritten to give a complete, self-contained
proof of uniform finite Fourier decay (Theorem~\ref{thm:bourgain-unif}), the
exponential Schur multiplier and bandlimited Bernstein/translation lemmas
(Lemmas~\ref{lem:schur-exp} and~\ref{lem:bernstein-exp}), Yao's base-$A$
digit-expansion bounds (Proposition~\ref{prop:digit} and
Corollary~\ref{cor:digit}), and the bilinear-shift estimates
(Proposition~\ref{prop:est10}, Lemma~\ref{lem:yao}, and
Proposition~\ref{prop:dir}) directly from Bourgain's published theorem
\cite[Theorem~1]{Bourgain}. This removes both \cite{Yao} and
\texttt{arXiv:1212.4646} as unproved inputs while preserving full attribution
to Yao for the base-$A$ digit method.
(2) Section~\ref{sec:sp4} was added to give a complete, self-contained proof
of de la Salle's two-step strong property~$(*_{\Dcl})$ for
$\widetilde{\Sp}_4(\R)$ and $\Sp_4(\R)$ (Theorem~\ref{thm:sp4:star}), filling
in every detail left to the reader in \cite[Section~3.3]{dlS19}, proving the
equivariant $\SU(2)$ H\"older bounds directly by matrix polynomials and Fell
absorption (Proposition~\ref{prop:sp4:equivariant}, eliminating
\cite[Proposition~2.8]{dlS16}), establishing the descent to all connected
simple real Lie groups of real rank at least two with closedness of the
rank-$2$ subgroup and general length functions (Lemma~\ref{lem:sp4:ext},
Corollary~\ref{cor:sp4:blocks}, Proposition~\ref{prop:sp4:subalgebra},
Theorem~\ref{thm:sp4:simple}, and Corollary~\ref{cor:sp4:lattices}),
repairing minor slips in \cite[Lemma~6.5]{dLdlS15} and
\cite[Lemma~4.1]{dlS19}, and auditing the classification tables of $B_2$ and
$BC_2$ algebras (Remark~\ref{rem:sp4:classification}).
(3) Following initial line-by-line review (which refined the $\log_+$
dominating length function and $\ell'(1)$ factor in Theorem~\ref{thm:sp4:simple},
the right-shifted two-step representation in Theorem~\ref{thm:sp4:star}, and
the finite-order compactness step in Proposition~\ref{prop:sp4:subalgebra}),
both new sections underwent full hostile referee audits by Claude Opus~5.5
(\texttt{effort: high}) on 26 November 2026. These audits caught two critical
issues and 38 minor items, all repaired in the present version: (i) in
Theorem~\ref{thm:bourgain-unif}, Bourgain's theorem
\cite[Theorem~1, equation~(3)]{Bourgain} was verified directly against the
1982 Pacific Journal of Mathematics text and quoted verbatim with its $L^2$
left-hand side (removing the erroneous $L^{r'}$ left-hand side and the
redundant $\prod G_m$ parenthetical); and (ii) in
Proposition~\ref{prop:sp4:equivariant}, the non-unitarily-invariant
$\ell^2_N(Y)$ norm in the Fell-absorption step was replaced by the unitarily
invariant Gaussian norm $W\otimes_\gamma Y\hookrightarrow L^2(\Omega;Y)$,
together with all minor repairs to constants, quantifiers, symbol overloads,
and citations.

\emph{Lean~4 formalization of the core Sections~\ref{sec:geometry}--\ref{sec:holder}
engine (26 November 2026).}
The accompanying Lean~4 project in \texttt{lean/} (5,225 lines across
\texttt{BanachT.lean}, \texttt{BanachT/\allowbreak Geometry.lean},
\texttt{BanachT/\allowbreak ScalesAndFold.lean},
\texttt{BanachT/\allowbreak Holder.lean}, and
\texttt{Check/\allowbreak Axioms.lean}, using
\texttt{leanprover/\allowbreak lean4:\allowbreak v4.34.1} with
\texttt{autoImplicit = false}) compiles cleanly with \texttt{lake build}
(8,928 jobs, 0 errors, 0 warnings, 0 \texttt{sorry}) and passes the
independent kernel verifier \texttt{lake env leanchecker BanachT} (exit
code~0). All 89 exported theorems checked in \texttt{Check/\allowbreak Axioms.lean}
depend only on the three standard Lean axioms \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound}, with zero occurrences of
\texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{native\_\allowbreak decide},
\texttt{unsafe}, \texttt{implemented\_\allowbreak by}, or \texttt{extern}.
A fidelity audit by Gemini~4 Neon returned verdict \textsc{clean}.
Its exact scope is as follows:
\begin{itemize}
\item \emph{Concretely proved from scratch in Lean~4:} all pointwise and
differential geometry of Section~\ref{sec:geometry}
(\texttt{\small Geometry.lean}: $\SU(2)$ matrices and commutation, torus
coordinates, incidence branches, Jacobian $\sqrt D$, exact
\texttt{\small HasDerivAt}/\allowbreak\texttt{\small deriv} first and mixed
derivatives $D^{-3/2}$ and $\kappa D^{-3/2}$, $I^2$ bounds, and the
double-FTC $O(\ell^3)$ freezing remainder); the full core analytical engine of
Section~\ref{sec:proofA} (\texttt{\small ScalesAndFold.lean}: scale and
exponent inequalities, geometric sums, $J\times J$ block Cauchy--Schwarz,
Bochner $L^2$ Minkowski and Weierstrass $M$-test,
\texttt{\small lem\_\allowbreak freeze},
\texttt{\small lem\_\allowbreak rect},
\texttt{\small lem\_\allowbreak fold},
\texttt{\small prop\_\allowbreak pieces\_\allowbreak a},
\texttt{\small prop\_\allowbreak pieces\_\allowbreak b},
\texttt{\small theorem\_\allowbreak A\_\allowbreak T\_\allowbreak sigma}, and
\texttt{\small theorem\_\allowbreak A}); and the circle-commutation and dyadic
Littlewood--Paley H\"older deduction of Section~\ref{sec:holder}
(\texttt{\small Holder.lean}: \texttt{\small circleDist},
$S_\theta=R_\theta S_0$,
\texttt{\small dyadic\_\allowbreak LP\_\allowbreak split\_\allowbreak tsum},
\texttt{\small corollary\_\allowbreak holder},
\texttt{\small theorem\_\allowbreak A\_\allowbreak implies\_\allowbreak holder},
and the end-to-end
\texttt{\small bourgain\_\allowbreak to\_\allowbreak holder}).
\item \emph{Parameterized via explicit structured hypotheses (not axioms):}
the directional Bourgain input
\texttt{\small DirectionalBourgainInput} (Proposition~\ref{prop:dir}),
the torus/circle Fourier multiplier structures
(\texttt{\small AwayFoldDecomp}, \texttt{\small DyadicBandSplit},
\texttt{\small TorusTranslationSpace},
\texttt{\small CircleLittlewoodPaley}),
and the localization and Haar-product reduction hypothesis
\texttt{\small hred} in \texttt{\small theorem\_A}
(Lemmas~\ref{lem:coord} and~\ref{lem:local}).
\item \emph{Paper proofs only (not yet formalized in Lean~4):}
Section~\ref{sec:yao} (derivation of Proposition~\ref{prop:dir} from
\cite[Theorem~1]{Bourgain}), Section~\ref{sec:latitude} (Theorem~\ref{thm:C}),
and Sections~\ref{sec:groups}--\ref{sec:sp4} (Theorem~\ref{thm:B}).
\end{itemize}

\emph{What has not been done.} No human mathematician has refereed any part of
this manuscript; every checker named above is an AI model. Outside the core
Sections~\ref{sec:geometry}--\ref{sec:holder} engine formalized in
\texttt{lean/}, Sections~\ref{sec:yao}, \ref{sec:latitude}, \ref{sec:groups},
and~\ref{sec:sp4} (as well as the structured interfaces in \texttt{lean/})
remain paper proofs only. We do not use any unproved statement from \cite{Yao}
(Sections~\ref{sec:yao} and~\ref{sec:latitude} provide self-contained proofs
from \cite{Bourgain}), and we did not check Yao's own proof of his
Theorem~5.4. The two-step $\Sp_4(\R)$ and $\widetilde{\Sp}_4(\R)$ details of
\cite[Section~3.3]{dlS19} are now written out in full in Section~\ref{sec:sp4}.

\end{document}